\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,mathrsfs}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,hyperfootnotes=false,pdfauthor={Michael Gofman},
  pdftitle={Six Standard Deviations Suffice for Matrix Spencer},
  pdfsubject={Discrepancy of signed sums of symmetric matrices}]{hyperref}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newcommand{\fc}{F_{\rm co}}
\newcommand{\zc}{Z_{\rm co}}
\newcommand{\fa}{\mathfrak a}
\newcommand{\rc}{\mathcal R}
\newcommand{\ha}{h_\tau}
\newcommand{\ga}{g_\tau}
\newcommand{\tv}{t_V}

\newcommand{\rr}{\mathsf r}
\newcommand{\DD}{\mathsf D}
\newcommand{\cc}{C_*}
\newcommand{\op}{\mathrm{op}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\I}{\mathcal I}

\newcommand{\wh}{\widehat\tau}
\newcommand{\Lg}{L_{\!g}}
\newcommand{\lu}{L_{\!U}}
\newcommand{\fq}{F_Q}
\newcommand{\ff}{F_f}
\newcommand{\fg}{F_g}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 1pt}
\begin{center}
{\LARGE\bfseries Six Standard Deviations Suffice for Matrix Spencer\par}
\vspace{9pt}
{\large Michael Gofman\par}
\smallskip
The Hebrew University of Jerusalem\\[5pt]
December 22, 2026, revised January 3, 2027
\end{center}
\begingroup
\renewcommand{\thefootnote}{}
\footnotetext{\textit{Email.} \href{mailto:gofman@mail.huji.ac.il}{\texttt{gofman@mail.huji.ac.il}}}
\footnotetext{\textbf{Acknowledgment.} The author pursued this problem for ten months with several
language models. ChatGPT (Astra 5.3, persistent mode) developed
the proof, produced the Lean formalization and wrote the
manuscript. Claude Opus 5.6 contributed ideas about spectral
curvature.}
\endgroup

\begin{abstract}
For $n$ real symmetric $n\times n$ matrices of operator norm at most
one, we give a deterministic polynomial-time algorithm that chooses
signs so that the signed sum has operator norm at most
$1+5.774403(\sqrt n-1)$. For $n\ge33$ the bound improves to
$5.774403\sqrt n-18$. For rational input the bit complexity is polynomial. The proof allows the scale of a spectral barrier to exceed the
number of unassigned signs. A first derivative in the scale and a
second derivative in the coefficients then test the same matrices.
This gives a descent step with a smaller cumulative cost. The leading
bound extends to rounding any fractional assignment. We also obtain
coefficients $5.1823$, $5.2889$ and $5.388$ when the sum of the matrix
squares is bounded above by $nI/2$, $11nI/20$ and $3nI/5$, respectively.
For common invariant blocks of order at most $4096$, we obtain
Spencer's original numerical coefficient $5.32$.
The proof uses exact scalar certificates.
\end{abstract}

\section{The bound and its context}\label{sec:intro}

Given $n$ real symmetric matrices $A_1,\ldots,A_n$ of order $n$, how small
can one make the largest absolute eigenvalue of their signed sum?
Write $\|\cdot\|_{\op}$ for the operator norm induced by the Euclidean
norm, and let
\[
 \operatorname{disc}(A_1,\ldots,A_n)=
 \min_{\varepsilon\in\{-1,1\}^n}
 \left\|\sum_{i=1}^n\varepsilon_i A_i\right\|_{\op}.
\]
The same signs must work for every unit vector $v$. Equivalently, they
must keep $\left|\sum_i\varepsilon_i v^\top A_i v\right|$ small
simultaneously in all directions.

\begin{theorem}\label{thm:main}
Let $A_1,\ldots,A_n$ be real symmetric contractions on $\R^n$,
$n\ge1$. Write $\cc=5.774403$. There is a deterministic algorithm
using polynomially many arithmetic operations and comparisons
that returns signs $\varepsilon_i$ with
\begin{equation}\label{eq:headline}
 \left\|\sum_i \varepsilon_i A_i\right\|_{\op}
              \le 1+\cc(\sqrt n-1).
\end{equation}
The same signs satisfy $\|\sum_i\varepsilon_i A_i\|_{\op}<\cc\sqrt n-b$
in every applicable column of the table.
\[
\begin{array}{lrrrrrr}
\toprule
 n\text{ at least}&4&12&18&25&29&33\\
 b&8&12&14&16&17&18\\
\bottomrule
\end{array}
\]
For rational matrices the bit complexity is polynomial in the
input length.
\end{theorem}

Equality in the first bound occurs for ${n=1}$ and $A_1=[1]$.
Thus for the given slope the constant term cannot be decreased
uniformly in $n$.
The bound also applies to $n$ matrices of common order $N\le n$
by adjoining zero rows and columns.

\newpage
\lead{Comparison with earlier constants}
Akbas and Sra~\cite{as} proved the Matrix Spencer conjecture.
The question here is quantitative. Song and Zhang~\cite[Theorems~8.1
and 13.1]{sz} give the following two explicit bounds for unrestricted
real symmetric contractions. We display the coefficient of $\sqrt n$.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
 & Existence & Algorithm\\
\midrule
Song and Zhang & $7.879493715947$ & $11.503394001765$\\
Theorem~\ref{thm:main} & $5.774403$ & $5.774403$\\
\bottomrule
\end{tabular}
\end{center}
The reductions in these coefficients are about $26.7\%$ and $49.8\%$.
The algorithms have different costs. For failure probability
$p\in(0,1/2)$, Song and Zhang use
$n^{3+o(1)}\operatorname{polylog}(1/p)$ real-arithmetic operations,
close to the number of entries in a dense input. Their bit model gives
a coefficient below $11.504$~\cite[Theorem~14.2 and Remark~14.33]{sz}.
Our construction improves the discrepancy guarantee at the cost
of a larger polynomial running time. Section~\ref{sec:algorithm}
gives the descent rule and Appendix~\ref{app:bits} gives its
bounded-precision implementation. Through $n=10\,500\,000$, the
simpler algorithm of Section~\ref{sec:finite} uses only polynomial
traces and needs no eigenvalue calculations.

If $C_{\rm MS}$ is the least universal coefficient, the examples
of Song and Zhang~\cite[Corollary~15.12]{sz} and
Theorem~\ref{thm:main} give
\[
                        2\le C_{\rm MS}\le 5.774403 .
\]

\lead{Fractional assignments}
A sign fixed early need never be revisited. This matters for long
families with many linear dependencies.
\begin{theorem}\label{thm:long}
Let $N$ real symmetric contractions $A_i$ of order $d$ span a space
of dimension $r$. For any $z^0\in[-1,1]^N$ one can compute signs
deterministically in polynomial time with
\[
       \left\|\sum_{i=1}^N(\varepsilon_i-z_i^0)A_i\right\|_{\op}
                   <5.774403\sqrt{\max\{d,r\}} .
\]
The reduction to the square problem needs at most $r+1$ matrices
at a time, in addition to linear algebra workspace and the output.
\end{theorem}

\lead{Two structural improvements}
Spencer's title in 1985 was \emph{Six standard deviations suffice}
\cite{spencer}. His calculation actually gave $5.32$ in the scalar
case~\cite[p.~2]{rs}. The following results identify two settings
in which that stronger benchmark can be attained or surpassed.
\begin{theorem}\label{thm:variance}
Under the hypotheses of Theorem~\ref{thm:main}, suppose in addition
that $\sum_i A_i^2\preceq UnI$. For the indicated values of $U$,
\[
\begin{array}{c|ccc}
 U&1/2&11/20&3/5\\\hline
 C_U&5.1823&5.2889&5.388
\end{array}
\qquad
\operatorname{disc}(A_1,\ldots,A_n)\le 1+C_U(\sqrt n-1).
\]
The discrepancy is strictly below $C_U\sqrt n-b$ for
$(n,b)$ satisfying $n\ge4$ and $b=7$, $n\ge5$ and $b=8$, or
$n\ge12$ and $b=12$.
\end{theorem}

\begin{theorem}\label{thm:blocks}
If the $A_i$ of Theorem~\ref{thm:main} have a common orthogonal
decomposition into invariant subspaces of dimensions $d_b\le4096$,
then $\operatorname{disc}(A_1,\ldots,A_n)<5.32\sqrt n$.
The same conclusion holds under the weaker condition
$\sum_b d_b[1+.78(d_b-1)]\le3200n$.
\end{theorem}

In each block the matrices may fail to commute. For example, the
restrictions of two summands to a two-dimensional block may be
$\left(\begin{smallmatrix}1&0\\0&-1\end{smallmatrix}\right)$ and
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
One signing works across all blocks. Theorems~\ref{thm:variance}
and~\ref{thm:blocks} are existence statements.

\subsection{Related work}

\lead{The commuting case}
Given $B\in[-1,1]^{n\times n}$ take
$A_j=\diag(B_{1j},\ldots,B_{nj})$. Then
\[
 \left\|\sum_j\varepsilon_j A_j\right\|_{\op}
 =\|B\varepsilon\|_\infty,\qquad
 D_n:=\max_B\frac{\min_{\varepsilon\in\{-1,1\}^n}
                     \|B\varepsilon\|_\infty}{\sqrt n},
 \qquad C_{10c}:=\sup_{n\ge1}D_n .
\]
Simultaneous diagonalization gives the converse for commuting real
symmetric contractions. Thus the scalar constant $C_{10c}$ in
Tao's collection~\cite{tao10} is precisely the constant for this
subclass, so $C_{10c}\le C_{\rm MS}$. Noncommutativity prevents reducing the general problem to this one.

\lead{Absolute and asymptotic bounds}
Belshaw~\cite[Theorem~5.1.3 and \S\S5.4, 5.6]{belshaw} obtained
$5.199$ for sufficiently large $n$ and reported an unpublished
calculation of K.-U.~Schmidt giving about $3.65$. The corrected
algorithmic bound of Pesenti and Vladu~\cite[Theorem~4.5]{pv} is
$4.1\sqrt n+O(1)$. The preprint of Reis and Song~\cite[Theorem~1.2]{rs}
gives $D_n\le\sqrt{3\operatorname{arsinh}(10)}+4/\sqrt n$.
The leading constant is below $2.9992$. Combining the bound for
$n\ge16$ with $D_n\le\sqrt n$ for $n\le15$ gives
$C_{10c}\le3.999112$.

\lead{Recent scalar certificates}
As of January~3, 2027, the collection~\cite{tao10} lists
$5/\sqrt8\le C_{10c}\le2.8925$ without an asterisk. The lower
example of Y.~H. uses the binary $[7,4]$ Hamming code at order eight. The
upper bound is Du's registered Lean result~\cite{du10}. The
collection uses an asterisk for entries with limited verification.
This classification is distinct from peer review.

Among the starred bounds for all $n$, Iqbal~\cite{iqbal10} reports
$2.899$ by reserving a margin for rounding. Eriksson~\cite{eriksson10}
reports $2.846$ by coupling the two signed constraints of each row.
Gu~\cite{gu10} reports $2.778$ using a weighted measure on the vertices.
Wright~\cite{wright10} refines the switch between potentials to give
$2.7776191$. Smith's Lean formalization~\cite{smith10}, also starred,
uses three empirical row moments and tilted vertex weights to obtain
$2.698642$.
Wright~\cite{wright10} and Tiruviluamala~\cite{tir10} report further
switch estimates of $2.698640087$ and $2.698619032$, respectively.
Both are starred numerical refinements of Smith's argument.
The collection~\cite{tao10} also lists starred refinements by Smith
and Coleman to $2.69668845$ and $2.69666009$, respectively.
Smith's separate lower bound~\cite{smithlow10} concerns
$\liminf D_n>\sqrt{81/50}$.

\lead{General matrices}
For independent signs, matrix concentration gives an upper bound
of order $\sqrt{n\log(2n)}$~\cite{tropp}.
Zouzias~\cite{zouzias} extended the hyperbolic cosine method to matrices.
Meka~\cite{meka} formulated the square matrix problem with the target
$O(\sqrt n)$.

\lead{Partial coloring}
A partial coloring sets some coordinates to signs and leaves the others
free in the cube. The challenge is to control the cumulative discrepancy
until all signs have been chosen. For scalar constraints, Bansal~\cite{ban}
used a walk guided by semidefinite programming, Lovett and Meka~\cite{lm}
developed the edge walk, and Rothvoss~\cite{rot} gave a method based on
projecting a Gaussian vector onto the intersection of the cube and a
convex body. Gaussian measure estimates in the matrix problem give a
way to apply this geometric approach.

\lead{Structural hypotheses}
Levy, Ramadas and Rothvoss~\cite{lrr} treated block diagonal matrices
by multiplicative weights. Dadush, Jiang and Reis~\cite{djr} developed
a mirror descent approach to partial coloring, with bounds depending on
block size or rank. Hopkins, Raghavendra and Shetty~\cite{hrs} used
quantum communication to reach the $\sqrt n$ scale under the condition
$\|A_i\|_F\le n^{1/4}$, where $\|\cdot\|_F$ denotes the Frobenius norm.
Bansal, Jiang and Meka~\cite{bjm} obtained the bound for ranks up to
$n/\log^3 n$. Wang, Lau and Zhou~\cite[Theorem~1.2]{wlz} gave a
deterministic algorithm in the regime $\|A_i\|_F^2=O(n/\log^3 n)$.
Akbas and Sra~\cite{algebra} proved the bound for contractions in a
finite-dimensional $C^*$-algebra of complex dimension $O(n)$.

\lead{Variance and rank}
Write $\nu=\|\sum_i A_i^2\|_{\op}\le n$ for the variance parameter.
For rank-one matrices the variance alone suffices. In the signing
case the bounds of Kyng, Luh and Song~\cite{kls}, Xie, Xu and
Zhu~\cite{xxz}, and Song and Yue~\cite[Theorem~3.1]{sy} give
$4\sqrt\nu$, $3\sqrt\nu$ and $2\sqrt\nu$, respectively.
For general contractions, Akbas and Sra~\cite[Theorem~A.1]{algebra}
disprove the analogous $O(\sqrt\nu)$ bound, even for diagonal matrices.
One can see the obstruction by taking $n=2^k$ and putting the $2^k$
possible sign patterns on the diagonals of the first $k$ matrices,
one pattern per coordinate. Fill the family with zeros. Every choice of the first $k$ signs
agrees with one pattern, giving discrepancy $k$ at variance $k$.

The matrix Rademacher inequality~\cite[Theorem~1.2]{tropp} gives
$\operatorname{disc}\le\sqrt{2\nu\log(2n)}$, which can be smaller in
finite dimensions or at low variance. At a fixed positive fraction
$\nu/n$ the latter estimate grows as $\sqrt{n\log n}$.

Even without a variance restriction, random signs give strong bounds
over a large finite range. For independent uniform signs let
$X=\sum_i\varepsilon_iA_i$. For any positive integer $k$,
\begin{equation}\label{eq:moment}
 \operatorname{disc}(A_1,\ldots,A_n)^{2k}
 \le \mathbb E\tr X^{2k}\le n^{k+1}(2k-1)!! .
\end{equation}
Indeed, $\|X\|_{\op}^{2k}\le\tr X^{2k}$. In the expansion of the
trace only words in which each index occurs an even number of times
survive averaging. Pair equal indices in such a word. There are
$(2k-1)!!$ pairings of the positions, at most $n^k$ assignments of
indices to pairs, and each trace has absolute value at most $n$.
For $k=18$ this gives discrepancy strictly below $6\sqrt n$ through
$n=46{,}536{,}188$, since $46{,}536{,}188\cdot35!!<36^{18}$.
Theorem~\ref{thm:main} keeps the leading coefficient strictly below
six uniformly in $n$.

\lead{Unrestricted matrices}
Akbas and Sra~\cite{as} proved the general square bound through a
hereditary small-ball estimate for Gaussian matrix series. Bansal and
Kook~\cite{bk} simplified this proof. Akbas and Sra~\cite{boolean}
also obtained a proof from a small-ball inequality for Boolean series.
Sra~\cite{sra} extends the Gaussian estimate to even log-concave functions.
Ercan~\cite{ercan} obtains bounds up to universal factors for rectangular
Schatten discrepancy across all pairs of exponents.
Kathuria~\cite{kathuria} used a random walk with a potential from free
probability, obtaining the bound $O(\sqrt{n\log(2N/n)})$ for $n$
matrices of order $N\ge n$ as well as $O(\sqrt n)$ for $N\le n$.

For matrices of order $N$, Bansal~\cite{banwalk} gives a walk on
fractional colorings that achieves discrepancy $O(\sqrt{n\log(2+N/n)})$
in polynomial time. We seek an explicit coefficient in the square case.

\lead{How the estimates differ}
Both Song and Zhang~\cite[\S8]{sz} and the present proof use spectral
barriers and computer-assisted estimates. Their existence proof converts
Gaussian small-ball bounds to partial signings. Here the sign comes
from descent on the coefficient cube, with the scale also free to move. In Kathuria's
walk~\cite{kathuria} the potential incorporates the remaining covariance.
In our proof an auxiliary matrix on coefficient space determines the
directions in which to test the second variation. A Schur complement
transfers its effect to the remaining indices.

\lead{Random inputs}
For random matrices, Kunisky and Zhang~\cite{kz} study typical
discrepancy, Maillard~\cite{maillard} studies satisfiability, and
K{\i}z{\i}lda\u{g} and Li~\cite{kl} study stability and online signing.
Theorem~\ref{thm:main} applies uniformly to the input family.

\subsection{How the proof chooses signs}

\lead{The obstacle}
Suppose the current coefficients $z_i$ lie in $[-1,1]$ and $m$
of them are still free. One would like to move until some $z_i$
reaches an endpoint. A function that penalizes a large eigenvalue
of $\sum_i z_i A_i$ can have a minimum in the interior. We subtract
a reward for making $|z_i|$ large. If the reward has enough curvature,
the difference cannot have an interior minimum.

\lead{The scale}
Charging separately for a move with $m$ free coefficients and for
passing to $m-1$ uses two worst cases. We keep a real variable $t\ge m$.
When a coefficient reaches an endpoint, we fix it without changing $t$.
The width decreases and the reward is unchanged. When $t>m$, we can
also decrease $t$. If a move in the coefficients and a decrease in
scale both fail, the same spectral data must explain both failures.
An inequality combining the two tests rules this out.

\lead{The metric}
An auxiliary positive matrix $Q$ on the free coordinates determines
which combinations of the $A_i$ cost the most curvature. We charge for
$Q^{-1}$, discounting each diagonal entry as its coefficient approaches
a sign. Differentiating that discount helps the reward overcome the
spectral curvature. The inverse charge also makes the minimization
over $Q$ well conditioned after a change of variable.
 
\lead{The scalar ideas}
The coordinate condition of Iqbal~\cite{iqbal10} and the equation of
Gu~\cite[\S1]{gu10} suggest using a function with
$f''\ge2/(1+ef)$. We use a rational function which also controls the
change in $f$ as $e$ varies. Eriksson's simultaneous treatment of the
two constraints on a row~\cite{eriksson10} has an analogue in the
initial assignment. The two slacks of a symmetric matrix share an
eigenbasis before a positive map is applied. We make the comparison
in that basis.

\lead{Organization}
Section~\ref{sec:finite} treats the finite range by a conditional
trace estimate. Section~\ref{sec:stages} gives the large-dimension
argument assuming three estimates, proved in the subsequent sections.
Section~\ref{sec:algorithm} gives the polynomial construction.
The appendices contain the scalar checks, the bit-complexity argument,
the proof for smaller square sums and the independent block proof.

\begingroup
\small
\tableofcontents
\endgroup

\section{A trace estimate and a finite signing rule}\label{sec:finite}

A simple comparison already gives a deterministic algorithm for all
the dimensions up to $10\,500\,000$ in Theorem~\ref{thm:main}.

\begin{lemma}\label{lem:wave}
Let $X$ and $A$ be real symmetric matrices of the same order,
$\|A\|_{\op}\le1$. If $f$ is twice continuously differentiable
with nonnegative convex second derivative, then
\[
 \tr f(X+A)+\tr f(X-A)\le\tr f(X+I)+\tr f(X-I).
\]
\end{lemma}
\begin{proof}
Write $G(t,x)=\tr f(X+xI+tA)$. Work in an orthonormal eigenbasis
of $X+xI+tA$, with eigenvalues $s_i$. For the divided difference
of $f'$ use its continuous extension at coincident arguments. Then
\[
 G_{tt}=\sum_{ij}f'[s_i,s_j]\,|A_{ij}|^2
    \le\sum_i f''(s_i)(A^2)_{ii}\le\sum_i f''(s_i)=G_{xx}.
\]
The identity follows for monomials by cycling the trace. For general
$f$, approximate $f''$ uniformly on a compact interval containing the
spectra by polynomials and integrate twice, matching $f$ and $f'$ at
one point. The divided differences converge uniformly since they
are interval averages of the second derivative. Convexity bounds such
an average by the mean at the two endpoints, giving the first
inequality. The second follows from $A^2\preceq I$.

Now $H(u,v)=G((u-v)/2,(u+v)/2)$ satisfies
$4H_{uv}=G_{xx}-G_{tt}\ge0$. Integrate over $[-1,1]^2$. The two
positive corners give the scalar shifts and the two negative corners
give the matrix shifts.
\end{proof}

\subsection{A rule using only matrix powers}\label{sec:finite-alg}

Let $f$ be an even polynomial with $f(0)=f''(0)=0$ and $f^{(4)}\ge0$.
Then $f''$ is convex and even, so $f''\ge0$ and $f$ increases
weakly on $[0,\infty)$. Write $Z_j$ for the sum of $j$ independent
uniform signs. With $j$ matrices still to sign, use the score
\[
     H_j(X)=\mathbb E\tr f(X+Z_j I).
\]
Given the next matrix $A$, take the sign giving the smaller of
$H_{j-1}(X+A)$ and $H_{j-1}(X-A)$, preferring $+$ in a tie.
By Lemma~\ref{lem:wave} their mean is at most $H_j(X)$.
Starting at zero, the final sum $X$ therefore satisfies
\[
   f(\|X\|_{\op})\le\tr f(X)\le n\,\mathbb E f(Z_n).
\]
In particular, to prove $\|X\|_{\op}<T$ it suffices to have
\begin{equation}\label{eq:poly-test}
           T>0,\qquad n\,\mathbb E f(Z_n)<f(T).
\end{equation}

For $37\le n\le10\,500\,000$ take $T=5.77\sqrt n-18$ and
$f(x)=x^p$ with the first applicable exponent below.
\[
 \begin{array}{c|rrrrr}
 n\le &54&165&6500&1\,000\,000&10\,500\,000\\\hline
 p&8&12&18&28&32
 \end{array}
\]
In the expansion of $\mathbb E Z_n^p$, only even multiplicities
survive. Pairing equal indices gives the upper bound
$(p-1)!!\,n^{p/2}$. Check
\[
       \sqrt n\,\big(5.77-[n(p-1)!!]^{1/p}\big)>18
\]
at the two endpoints of each interval. This suffices by concavity
in $\sqrt n$. One may use $\lfloor10^{10}\sqrt n\rfloor/10^{10}$
in the denominator of $5.77-18/\sqrt n$ before taking the $p$th
power. Through $n=3$ any signs suffice. For $4\le n\le36$ the
small polynomial tests of Appendix~\ref{app:powers} preserve all six
savings in Theorem~\ref{thm:main}.

\lead{Evaluation}
For a polynomial $P$ define
$\mathcal D P(x)=(P(x+1)+P(x-1))/2$. Then
$H_j(X)=\tr(\mathcal D^j f)(X)$, where the trace is applied
after evaluating the polynomial. On even coefficients the map is
\[
       b_i=\sum_{k\ge i}\binom{2k}{2i}a_k,\qquad
       P(x)=\sum_k a_k x^{2k}.
\]
It is triangular with diagonal entries one. Compute the coefficients
once for $j=n-1$ and undo one iteration after each choice.
Only matrix products, additions and scalar comparisons are needed.
The degree is at most $74$ and is at most $32$ for $n\ge37$.
This gives $O(n^4)$ arithmetic operations by ordinary matrix
multiplication, with $O(n^2)$ extra storage. One can reuse powers
by computing $\tr(X^aX^b)$ as the entrywise inner product of
the two symmetric matrices.

\lead{A second choice of score}
A lower-degree, piecewise polynomial alternative is
$f_s(x)=(|x|-s)_+^3$ with $s\ge0$. Its second derivative
$6(|x|-s)_+$ is convex. Two spectra per decision suffice, since
the shifted eigenvalues are obtained by scalar addition.
For $4\le n\le36$ take $s=.29n$ and $T=5.77\sqrt n-b$ with
the largest applicable saving $b$. In \eqref{eq:poly-test} use
$\mathbb E f_s(Z_n)=2^{-n}\sum_{k=0}^n\binom nk f_s(2k-n)$.
For $n\ge37$ in the table take $s=(1-3/p)T$. Weighted
arithmetic--geometric mean gives
$f_s(x)/(T-s)^3\le |x/T|^p$, so the same moment estimates apply.
This also explains how to obtain the polynomial comparison from
the cubic one, since any polynomial above is the integral of
$f_s(x)f^{(4)}(s)/6$ over $s\ge0$.

\section{Descent with a variable scale}\label{sec:stages}

Write $X(z)=\sum_i z_i A_i$ with $z\in[-1,1]^n$. Let $\I$ contain
the $m$ free indices. All entries outside $\I$ are fixed at signs.
We use $I$ for an identity matrix and write $D_1\preceq D_2$ when
$D_2-D_1$ is positive semidefinite.

Since $A_i^2\preceq I$,
\begin{equation}\label{eq:variance}
                         \sum_{i\in\I} A_i^2\preceq mI .
\end{equation}
Whenever $\sum_{i\in\I}A_i^2\preceq tI$, $0<t\le n$, the width
$V_t(z,\I)$ defined in Section~\ref{sec:potential} exceeds
$\|X(z)\|_{\op}$. We allow any $m\le t\le n$ and write $q=\sqrt{t/n}$.
Set $q_m=\sqrt{m/n}$. From here through Section~\ref{sec:end} assume
$n>10\,500\,000$, except where a different range is specified.

\lead{The reward}
Use $K=1.0005$ and set
\[
       a_0=1.2067405881,\qquad d=1.0920442538,\qquad\cc=5.774403 .
\]
All terminating decimals in the proof are exact rationals.

For $\epsilon\in[0,1]$ let
\[
 f_\epsilon(z)=z^2\fc(\epsilon z^2),\qquad
 \fc(t)=\frac{P_3(t)}{D_3(t)},\qquad \zc(t)=-\fc'(t)/\fc(t).
\]
The two cubics have constant term one. Their remaining coefficients,
in increasing order, are
\[
\begin{array}{lrrr}
\toprule
 &t&t^2&t^3\\
\midrule
 P_3&\frac{3405448387}{2244427890}&\frac{59473814393}{106984396090}&
 \frac{12206029809901}{404401017220200}\\[5pt]
 D_3&\frac{1889759851}{1122213945}&\frac{730610910967}{962859564810}&
 \frac{2563594327409}{33700084768350}\\
\bottomrule
\end{array}
\]
Clearing positive denominators gives, on $0\le t\le1$,
\[
 \fc'\le0,\qquad (t\zc)'\ge0,\qquad
 [\fc+5t\fc'+2t^2\fc''](1+t\fc)\ge1.
\]
For the first and third inequalities the numerators have nonnegative
power coefficients. For the middle one use the degree-eleven
Bernstein coefficients, all nonnegative. We recall the conversion
in Appendix~\ref{app:tests}. Consequently for $|z|\le1$, writing
$\fa=\fc(\epsilon)$,
\begin{equation}\label{eq:co}
 \fa z^2\le f_\epsilon(z)\le z^2,\qquad
 f_\epsilon''(z)\ge\frac{2}{1+\epsilon f_\epsilon(z)},\qquad
 -\zc(\epsilon)f_\epsilon(z)\le\partial_\epsilon f_\epsilon(z)\le0 .
\end{equation}
Indeed $-\partial_\epsilon f_\epsilon/f_\epsilon
=z^2\zc(\epsilon z^2)$ away from zero. At zero use continuity.
Evenness and convexity give $0\le f_\epsilon\le\fa$.

The reward uses a positive function $W(q)$ given in \eqref{eq:W}
and two continuous piecewise linear functions $\rr,\epsilon$ given in
Appendix~\ref{app:prices}. They satisfy $0\le\epsilon\le\rr\le1$ and
both vanish at one. The crucial convention is to add a mass $t-m$
at the endpoint $+1$ when taking the coordinate average. This gives
\begin{equation}\label{eq:objective}
 X_f=\frac{\sum_{i\in\I}f_\epsilon(z_i)+(t-m)\fa}{t},
 \qquad \rc_t=\frac{\sqrt t\,W}{2a_0}(X_f+\rr X_f^2/2).
\end{equation}
We use this extra mass only for the reward. In particular it creates
no new matrix directions. Fixing a coefficient $z_i=\pm1$ at
unchanged $t$ simply transfers its contribution to that mass.

\subsection{Paying for a change of scale}

Hold $m$ and the free coefficients fixed. In this calculation let
$s$ denote the variable scale $t$.
Evaluate all scalar functions at $q=\sqrt{s/n}$. Primes denote
derivatives in $q$ on a linearity interval. Define
\[
 \begin{aligned}
 D&=q(-\epsilon')_+\zc(\epsilon),&
 \gamma_0&=(W-qW')/W,\\
 c_1&=\rr\fa+(D-\gamma_0)/2,&
 c_2&=[\rr(2+\gamma_0-2D)-q\rr']/4 .
 \end{aligned}
\]
Using $s\,dq/ds=q/2$ and \eqref{eq:co} gives
\[
 s\frac{dX_f}{ds}=\fa-X_f+
  \frac{q\epsilon'}2\,\overline{\partial_\epsilon f_\epsilon}
   \le\fa-X_f+DX_f/2 .
\]
Here the mean includes the additional mass. Differentiating \eqref{eq:objective},
\[
 \begin{aligned}
 \frac{2a_0\sqrt s}{W}\frac{d\rc_s}{ds}
 &\le (1-\gamma_0/2)(X_f+\rr X_f^2/2)
     +(1+\rr X_f)(\fa-X_f+DX_f/2)+q\rr'X_f^2/4\\
 &=\fa+c_1X_f-c_2X_f^2 .
 \end{aligned}
\]
Thus a positive linear term is affordable if the quadratic term
offsets it. Put
\begin{equation}\label{eq:payment}
 \begin{aligned}
  \Pi_W&=W\left(\fa+\max_{0\le x\le\fa}(c_1x-c_2x^2)\right),\\
  C(q)&=\int_0^q\left(\frac{\Pi_W(v)}{a_0}+a_0 K_*(v)S(v)\right)\dd v .
 \end{aligned}
\end{equation}
Here $S$ is given in \eqref{eq:scale}. We take
\[
 K_*(q)=K+a_+(q)-\varepsilon_0(q).
\]
The nonnegative polynomial $a_+$ and the piecewise constant reduction
$\varepsilon_0$ are given in Appendix~\ref{app:data}. The latter is
supported on $[.30,.98]$. The first term in $C$ pays for the reward,
since $\partial_q\rc_t\le\sqrt n\,\Pi_W/a_0$. The second pays for
the width. All integrals are ordinary integrals of piecewise smooth
bounded functions. Use the derivative from the left at a knot.

\subsection{Three ingredients}

Write $\mathcal P_t(b,Q;z)$ for the expression minimized over the
width parameter $b$ and the positive metric $Q$ in \eqref{value}.
Work with the function
\begin{equation}\label{eq:full}
     \mathcal J_0=\mathcal P_t(b,Q;z)-\rc_t+\sqrt n\,C(q).
\end{equation}
It is continuous on its feasible set. The following statements refer
to pairs minimizing $\mathcal P_t$ at the current $q,z,\I$.

\begin{lemma}[A step]\label{lem:motion}
If $m>9$ and all free coefficients lie in $(-1,1)$, then
either the upper quadratic form for the second coefficient
variation of $\mathcal J_0$ in Section~\ref{sec:curvature} has a
negative direction, or $t>m$ and
$\partial_q^-\mathcal J_0\ge0$. The variations keep the inner
pair $(b,Q)$ fixed. At $m=9$ and $t>9$ the scale alternative
holds even on a face. At a face deleting a saturated coefficient
while keeping $t$ fixed cannot increase the minimized value.
\end{lemma}

\begin{lemma}[Starting cost]\label{lem:initial}
There is a $z$ in the cube for which at $t=m=n$
\[
 V_n-\rc_n\le2.296468875943\sqrt n,\qquad
                 2.296468875943+C(1)\le5.774402300224 .
\]
\end{lemma}

\begin{lemma}[Finishing cost]\label{lem:end}
At $t=m=9$ one of the $512$ completions gives a signed sum of norm
less than $V_9-\rc_9+\sqrt n\,C(q_9)-18$.
\end{lemma}

\begin{proof}[Proof of the existence assertion of Theorem~\ref{thm:main}]
Add $\beta\sqrt n\,q$ to \eqref{eq:full}, where $\beta>0$ is smaller
than $10^{-7}$. Minimize jointly over the free coefficients, the
inner pair, and $t\in[m,n]$. The compactness argument is given
below. At an interior coefficient minimum the quadratic
upper form has to be positive semidefinite. If $t>m$, the left
derivative of the perturbed objective has to be nonpositive.
Lemma~\ref{lem:motion} rules out both requirements holding together,
and at $t=m$ it rules out the first alone. Thus a sign can be fixed.

Delete one such index. The new minimum is no larger, by the last
assertion of the lemma. Repeat until $m=9$. There the same left
derivative test forces $t=9$. Lemmas~\ref{lem:initial}
and~\ref{lem:end} give a signing with norm smaller than
$(5.774402300224+\beta)\sqrt n-18$. This proves the bound in
large dimensions. Section~\ref{sec:algorithm} replaces joint
minimization by an explicit descent procedure.
\end{proof}

The rest of the proof derives the step lemma, then the starting
and finishing estimates. In particular, the large numerical
comparison concerns a single step, independent of the dimension.

\section{A width for the full signed sum}\label{sec:potential}

The width $b$ will have to dominate \emph{both} $X=X(z)$ and $-X$ in
semidefinite order. As an eigenvalue of $X$ approaches $b$ or $-b$, the
inverse of one of the two slack matrices becomes large. Its interaction
with the free matrices also matters. We measure that interaction with a
positive linear map $\Phi$ whose coefficients we choose at each stage.

We apply scalar functions to real symmetric matrices by spectral calculus,
use unnormalized traces, and put $x_+=\max(x,0)$. All logarithms
are natural. Let $m=|\I|$, $0<t\le n$, $\sum_{i\in\I}A_i^2\preceq tI$, and $q=\sqrt{t/n}$.

\lead{The scale}
The coefficients $A,\mu,\tau,\alpha,\eta,c,\lambda$ are polynomials in $q$
listed in Appendix~\ref{app:data}. Their values are fixed when we vary
a coefficient, the width or the metric. Only when changing $t$ will we
differentiate them. With $H=0.3182931502$ and $d=1.0920442538$ define
\begin{equation}\label{eq:scale}
 \begin{aligned}
 a&=a_0 A,\qquad S=A-qA',\qquad
 \sigma(q)=H^{-1}+\int_q^1\mu(v)S(v)\dd v,\\
 \ga&=A/\sigma,\quad \ha=q\ga,\qquad
 B=1+\texttt{apart}(q),\quad g=B\ga,\quad h=qg .
 \end{aligned}
\end{equation}
Both $\ga=\ha/q$ and $g=h/q$ extend to zero. The polynomial $A$ sets the overall
scale. The choice of $\sigma$ gives a convenient derivative of the
two cutoffs $\ha$ and $h$ in Section~\ref{sec:scale}. Appendix~\ref{app:tests} verifies
$A,S,\sigma,\tau,\alpha,\eta>0$, $-1<\mu$ and $0<\ha<h<c<.65$ for $q>0$.
We have $A(1)=1$ and $\ha(1)=H$.

For a real symmetric $0\prec Q\preceq I$ on the free indices define
\begin{align*}
 B_i&=A_i/\sqrt t,\qquad J=Q^{1/2},\qquad C_i=\sum_j J_{ji}B_j,\\
 \Phi(D)&=\sum_i C_i D C_i=\sum_{ij} Q_{ij}B_i D B_j .
\end{align*}
Thus $\Phi$ is self-adjoint for the trace pairing. It preserves positivity and increases with $Q$ on positive semidefinite inputs, by factoring a positive semidefinite difference of metrics. Here and below, indices of free matrices range over $\I$. In particular,
\[
          \Phi(I)\preceq \sum_i B_i^2
             =\frac{1}{t}\sum_{i\in\I} A_i^2\preceq I .
\]

For each $s\in\{-1,1\}$ require
\[
 T_s=\frac{bI-sX}{a\sqrt t}\succ0,\qquad R_s=T_s^{-1},\qquad Y_s=\Phi(R_s)\prec I.
\]
\lead{Two inverse terms}
For $x>0$ define $g_h(x)=\tau(1-\ha x)_+^2/x+\alpha d_h(1/x)$, where
\[
 d_h(r)=
 \begin{cases}
 r-h^2/r-2h\log(r/h),&r>h,\\
 0,&0<r\le h .
 \end{cases}
\]
Since $d_h'(r)=(1-h/r)_+^2$, this additional term is nonnegative.
Its purpose is visible in the width derivative. Writing $r=1/x$,
\[
 -g_h'(x)=w_g(r):=\tau(r^2-\ha^2)_++\alpha(r-h)_+^2.
\]
The first term turns on before the second. In the interval
$\ha<r\le h$ the first one contributes to the width derivative
while the curvature of the second still vanishes. We use this
surplus in Section~\ref{sec:shared}.

\lead{Penalizing the image and the metric}
We write $f=f_c$ to record the cutoff. For $y\le c$ put
$f(y)=u(y)=0$, and for $c<y<1$ put
\[
 f(y)=\eta\left[c\log\frac{c}{y}+(1-c)\log\frac{1-c}{1-y}\right],
 \qquad u(y)=f'(y)=\eta\frac{y-c}{y(1-y)} .
\]
The penalties $g_h$ and $f$ are nonnegative and continuously
differentiable. A smaller $Q$ reduces $Y_s$ but also shortens
the directions $Jv$ available for the second variation. Our
counterweight to this effect depends on the individual coefficients.
Put
\[
 \delta=0.999,\qquad D_z=\diag(1-\delta z_i^2)_{i\in\I},\qquad
 \fq=\lambda^2\tr\big(D_z(Q^{-1}-I)\big) .
\]
Here $\lambda=\lambda(q)>0$ is a polynomial from
Appendix~\ref{app:data}. The cost of compression is largest near
$z_i=0$, where a coordinate has the most room to move.
The minimum below ranges over the feasible pairs $(b,Q)$ defined
above.
\begin{align}
 \fg&=\sum_s\tr g_h(T_s),\qquad \ff=\sum_s\tr f(Y_s),\qquad
 F=\fq+\fg+\ff,\notag\\
 V_t(z,\I)&=\min_{b,Q}\mathcal P_t(b,Q;z),\qquad
 \mathcal P_t=b+\frac{a}{d\sqrt t}F .\label{value}
\end{align}
The dependence on $z$ in $\fq$ matters even when two coefficient
vectors give exactly the same matrix $X$.

\lead{Attainment}
Take $Q=I$ and $b$ sufficiently large. Both spectra then lie in
the zero regions of the penalties, so $F=0$. Since $Q^{-1}\succeq I$,
\[
 \fq\ge (1-\delta)\lambda^2\tr(Q^{-1}-I)\ge0 .
\]
On a sublevel of $\mathcal P_t$, the bounds $b>\|X\|_{\op}$ and
$F\ge0$ bound $b$ and $F$ from above. The displayed inequality
keeps $Q$ uniformly positive definite. The divergence of $g_h$ at
zero and of $f$ at one keeps $T_s$ and $I-Y_s$ uniformly positive
definite as well. Compactness gives attainment. The same argument
works for joint minimization over a compact set of $(t,z)$ with
$0<t\le n$ and $z$ in the cube, including a continuous additive
term in $(t,z)$.

\subsection{What optimality of the width and the metric gives}\label{sec:first}

Fix $z,\I,t$ and take a minimizing pair $(b,Q)$. We need one equality
from varying $b$ and two inequalities from varying $Q$.
\lead{Width derivative}
Suppress $s$ for a single sign. Put $U=u(Y)$, $V=\Phi(U)$ and
\[
 \Lg=\sum_s\tr w_g(R_s),\qquad
 \lu=\sum_s\tr(R_s V_s R_s),\qquad L=\Lg+\lu .
\]
The identities $g_h'(T)=-w_g(R)$ and $\mathrm d R=-R(\mathrm d T)R$ give $\partial_b F=-L/(a\sqrt t)$. At every minimizing pair the width varies freely, so
\begin{equation}
 \partial_b\mathcal P_t=1-L/(dt)=0,\qquad \boxed{L=dt}.\label{station}
\end{equation}

\lead{Metric derivative}
For a symmetric family $E_i$ and $D,N\succeq0$, write $G_E(D,N)_{ij}=\tr(N E_i D E_j)$. This is the Frobenius Gram matrix of $N^{1/2}E_i D^{1/2}$. Define
\[
 G=\sum_s G_B(R_s,U_s),\qquad P=\tr(GQ)=\sum_s\tr(U_sY_s),
 \qquad Z=\sum_s\tr U_s .
\]
For symmetric $\Delta$ with $Q+\Delta\preceq I$, the segment
$Q+x\Delta$ is feasible for sufficiently small $x>0$.
The image derivative is $\sum_{ij}\Delta_{ij}B_iR_sB_j$. Using
$\mathrm d(Q^{-1})=-Q^{-1}(\mathrm dQ)Q^{-1}$ therefore gives
\[
 \lambda^2\tr(Q^{-1}D_z Q^{-1}\Delta)\le\tr(G\Delta).
\]
Take $\Delta=-vv^\top$, conjugate the resulting order inequality
by $J$ and use $D_z\preceq I$. This yields
\begin{equation}
 0\preceq\sum_s G_C(R_s,U_s)=JGJ
 \preceq\lambda^2 Q^{-1}.\label{gram}
\end{equation}

\lead{A second feasible direction}
Take $\Delta=Q-Q^2$, which is feasible since
$I-Q-\Delta=(I-Q)^2\succeq0$. Cyclic permutation under the trace
gives
\begin{equation}\label{diag}
 \fq\le\tr\big(G(Q-Q^2)\big)
   =\sum_i p_i(1-p_i)\widetilde G_{ii}
   \le\sum_i p_i(-\log p_i)\widetilde G_{ii}.
\end{equation}
Here $p_i$ are the eigenvalues of $Q$ and $\widetilde G$ represents
$G$ in the same eigenbasis. Only the traces on the right use this
change of basis. The coefficient discount $D_z$ is defined in the
original coordinates and need not commute with $Q$.
When we express $\Phi$ in the eigenbasis, writing $\widetilde B_i$
for the orthogonally transformed family, we have
\[
 \Phi(D)=\sum_i p_i\widetilde B_iD\widetilde B_i,
 \qquad\sum_i\widetilde B_i^2=\sum_i B_i^2\preceq I .
\]
Both identities follow by expansion, without commuting the factors.

\subsection{Trace comparison}\label{sec:trace}
For any convex $\varphi$ on $[0,\infty)$ with $\varphi(0)=0$ and $\varphi\ge0$, we have $\tr\varphi(Y)\le\tr\varphi(R)$. In eigenbases $(v_i)$ of $Y$ and $(w_j)$ of $R$, the weights $\sum_k|\langle v_i,C_k w_j\rangle|^2$ have all row and column sums at most one by $\Phi(I)\preceq I$. Each eigenvalue of $Y$ is the corresponding weighted sum of the eigenvalues of $R$. Complete each row with mass at zero and apply Jensen's inequality. We will apply this result to a convex majorant in Section~\ref{sec:metric}.

\section{What positive curvature would require}\label{sec:curvature}

At a fixed feasible $(z,t)$ take a minimizing pair $(b,Q)$.
Test the lines $z+\xi Jv$ at that pair, with $v\in\R^m$. Since
$J=Q^{1/2}$ is invertible they cover every coefficient direction.
We derive a necessary inequality if the upper form for the second
variation is positive semidefinite. No stationarity of the
coefficients will be used.

\subsection{Second derivatives at the cutoffs}
\lead{Trace calculus}
For a $C^2$ scalar function $p$ and a $C^2$ curve of symmetric matrices $D(\xi)$ with eigenvalues $d_i$ at zero, in an eigenbasis at zero the second trace derivative is
\[
 \tr(p'(D)D'')+\sum_{ij}p'[d_i,d_j](D'_{ij})^2,
\]
where brackets denote the divided difference with diagonal value $p''(d_i)$. For polynomials this follows by differentiating products under the trace. Uniformly approximate $p''$ on a compact spectral interval by polynomials, then integrate twice matching initial values. The formula passes to the limit since the divided differences converge uniformly by the mean value theorem. The same argument with one derivative gives the $C^1$ trace rule used above.

Keep the $C^2$ term $\alpha d_h(1/x)$ unchanged. For the first
part of $g_h$ write
\[
 g_0(x)=\tau(1-\ha x)_+^2/x=\tau/x+E_0(x),\qquad
 E_0'(x)=\tau\min(\ha^2,x^{-2}).
\]
Thus $E_0$ is concave and continuously differentiable.
Replace its trace by its affine tangent in $T$.
The trace tangent inequality follows by summing the scalar tangent
inequality with squared eigenbasis overlaps. 

For $f$ use a local $C^2$ upper bound matching its values and first derivatives at all eigenvalues of $Y$. Below $c$, add the smooth continuation of the positive branch times a smooth nonnegative cutoff equal to one near $c$ and zero near every eigenvalue below $c$ and near zero. The continuation is nonnegative with minimum at $c$. At a repeated cutoff eigenvalue we thus use $u'(c+)$.

\lead{A spectral cutoff for the image}
The penalty has zero curvature below $c$. A pair of eigenvalues
straddling $c$ still matters, even when one lies far below it.
We will only charge the lower eigenvalue once it reaches $c_-$,
defined by
\[
 \begin{gathered}
 u_*=(1-c)^{-1},\qquad l=\sqrt{2(1+u_*)},\qquad
 L_c=(1+l)^2,\qquad K_c=c/L_c,\qquad c_-=c-K_c,\\
 \gamma_m=.333-.213q^8,\qquad
 t_y=\min\{1,(y-c_-)_+/K_c\},\qquad
 \omega(y)=t_y(1-\gamma_m+\gamma_m t_y).
 \end{gathered}
\]
The profile satisfies $h<c_-<c<.65$.
With the diagonal convention just described, for $0<y,z<1$ we claim
\begin{equation}\label{pair}
 (1-c)yz\,u[y,z]\le
 \tfrac{\eta}{2}\big(y\omega(y)+z\omega(z)\big)
 +c\big(yu(y)+zu(z)\big)+yz\,u(y)u(z)/\eta .
\end{equation}
For $y,z\ge c$ the left side equals the right side with its first
term replaced by $\eta c$, by substitution. For $y,z\le c$ the
left side vanishes except at $y=z=c$, covered by the previous case.

By symmetry it remains to treat $y>c>z$. Subtract the middle
term on the right and simplify. The required bound is
\[
       \frac{2(y-c)(z-cy)}{(1-y)(y-z)}\le y+z\omega(z).
\]
The left side increases with $z$, so for $z\le c_-$ it suffices
to check $z=c_-$. Put
$d'=c-z$, $v=d'/K_c\in(0,1]$, $p=(y-z)/d'$ and $L=L_c$.
Then $\omega(z)=(1-v)(1-\gamma_m v)$.
Subtract the left side from the right and multiply by $p/d'$.
The difference is
\[
 p[p-2-L+v-\gamma_m(L-v)(1-v)]
          +2\frac{y(1-c)}{d'(1-y)} .
\]
The last fraction is at least $L/v+u_*(p-1)$, because
$y(1-c)/(1-y)=c+(y-c)/(1-y)$.
Set $b=(1+L/3)/2$ and $a=l+2+b(1-v)$.
Since $\gamma_m\le1/3$ and $l^2=2(1+u_*)$, our difference
is bounded below by
\[
              (p-a)^2+2(L/v-u_*)-a^2 .
\]
For $2\le l\le2.8$ we have $b^2\le 2L$ and $b(l+2)\le L$.
For the latter, $6L-(L+3)(l+2)=6-4(l-2)^2-(l-2)^3>0$.
Consequently, using $(l+2)^2=2(L-u_*)$,
\[
 a^2\le 2(L-u_*)+2L[(1-v)+(1-v)^2]\le2(L/v-u_*).
\]
This proves \eqref{pair}.

\lead{Compression}
Put $D_v=\sum_i v_i C_i$, $N=\Phi(RD_vR)$ and $E=RD_vRD_vR\succeq0$. Let $\mathcal T$ be the block column with blocks $R^{1/2}C_i$ and $\mathcal S$ block diagonal with blocks $R^{1/2}D_vR^{1/2}$. Then $Y=\mathcal T^\top\mathcal T$, $N=\mathcal T^\top\mathcal S\mathcal T$ and
\begin{equation}
 NY^\dagger N\preceq\mathcal T^\top\mathcal S^2\mathcal T=\Phi(E),\label{projection}
\end{equation}
since $\mathcal T Y^\dagger\mathcal T^\top$ is an orthogonal projection. The dagger denotes the inverse on the range and zero on the kernel. The rows and columns of $N$ on $\ker Y$ vanish.
Consequently we can apply \eqref{pair} on the positive eigenspace of
$Y$ and omit all terms involving its nullspace.

\subsection{A factorization of the upper bound}

The variation $z+\xi Jv$ changes $X$ by $\xi\sqrt t D_v$. Therefore $T'=-sD_v/a$, $R'=sRD_vR/a$, $R''=2E/a^2$ and $Y'=sN/a$. First omit the $\alpha$ term. The second derivative of the smooth upper bound for one sign, multiplied by $a^2$, is
\[
 2\tr((\tau I+V)E)+\sum_{ij} u[y_i,y_j]N_{ij}^2 .
\]
Here the $y_i$ are eigenvalues of $Y$. The affine tangent for the first part of $g_h$ has zero second derivative along this straight line. Using symmetry of $N$, \eqref{pair} bounds the sum by
\[
 \frac{1}{1-c}\left[\tr\big((\eta\omega(Y)+2cU)NY^\dagger N\big)
             +\frac{\|U^{1/2}NU^{1/2}\|_F^2}{\eta}\right].
\]
Use \eqref{projection} and self-adjointness of $\Phi$. Keeping
$\Phi(\omega(Y))$ inside the trace bounds the total by
\[
 \ell\tr\left(\left[M-\tfrac{\eta}{2}
       (I-\Phi(\omega(Y)))\right]E\right)
       +\frac{\|U^{1/2}NU^{1/2}\|_F^2}{\eta(1-c)},
\]
where
\[
 M=\wh I+V,\qquad \ell=\frac2{1-c},\qquad \wh=(1-c)\tau+\eta/2 .
\]
\lead{Additional curvature}
The divided difference of the derivative of $d_h(1/x)$ at $1/r,1/z$ is
\[
 rz\frac{(r-h)_+^2-(z-h)_+^2}{r-z}\le rz[(r-h)_++(z-h)_+].
\]
There is equality when both are active. If $z\le h<r$ use $r-z\ge r-h$. Take diagonal values by continuity. In an eigenbasis of $R$, summing against $(D_v)_{ij}^2$ adds at most $2\alpha\tr((I-hR^{-1})_+E)$. Thus replace $M$ in the upper bound by
\[
 M_1=M+\kappa(I-hR^{-1})_+,\qquad \kappa=\alpha(1-c).
\]

\lead{A shifted factorization}
We bound two linear maps separately. Enlarging the norm on their
intermediate space can make the second map cheaper, even after the
cost of the change to the first map has been paid. We use two
adjustments. One affects just a part of the radial spectrum. The
other rescales the entire contribution of the image.

Write $p_0=\texttt{rDel}(q)$ and $s_0=\texttt{sDel}(q)$. Set
\[
 \Delta=\kappa(1-h)p_0,\quad p_*=\frac{p_0(1-h)}{1-s_0h},\quad
 h_2=\frac h{1-p_*},\quad
 \nu_0(r)=(1-h/r)_+,\quad T_2=\wh+\Delta .
\]
The profile satisfies $s_0>0,\ s_0\max(c,h_2)<1,\ 0<p_*<1$
and $h_2<1$. Put $\nu_0(0)=0$.
Set $\Delta_0=(1-\texttt{apart}(q)\,\texttt{upl}(q))\Delta$
and $s_*=(\Delta-\Delta_0)/(h-\ha)$. Then
$0<\Delta_0\le\Delta$. Use the continuous shift
\begin{equation}\label{eq:shift}
 L_0(r)=
 \begin{cases}
 \Delta_0,&0\le r\le\ha,\\
 \Delta_0+s_*(r-\ha),&\ha\le r\le h,\\
 \kappa(1-s_0r)(p_*-\nu_0(r)),&h\le r\le h_2,\\
 0,&r\ge h_2 .
 \end{cases}
\end{equation}
Thus $0\le L_0\le\Delta$. The function
$\DD(r)=\wh+\kappa\nu_0(r)+L_0(r)$ is nondecreasing,
equals $T_2$ at $h$ and has slope $\kappa s_0(1-p_*)$ from
$h$ to $h_2$.
With $\tv=\texttt{vmult}(q)>0$ take
\[
 M_2=\DD(R)+\tv V=M_1+L_0(R)+(\tv-1)V,\qquad
 N_2=R^{1/2}M_2R^{1/2}.
\]
The role of $\tv$ is to change the relative weights of the two
terms in $M_2$. It need not exceed one.

Equip the space of symmetric matrices with the norm
$\|S\|_{N_2}^2=\tr(SN_2S)$ and the associated inner product. Put
\begin{equation}\label{eq:maps}
 \A_s v=R^{1/2}D_vR^{1/2},\qquad
 \B_s S=\frac{U^{1/2}\Phi(R^{1/2} S R^{1/2})U^{1/2}}
                      {\sqrt{\eta(1-c)}} .
\end{equation}
The range of $\B_s$ carries the Frobenius norm.
With $N=\Phi(RD_vR)$ as in \eqref{projection}, we have
\[
    \|\A_s v\|_{N_2}^2=\tr(M_2 E),\qquad
    \B_s\A_s v=U^{1/2}NU^{1/2}/\sqrt{\eta(1-c)}.
\]
Stack the $\A_s$ into $\A$ and take the block diagonal sum $\B$ of
the $\B_s$. The curvature bound summed over the signs becomes
\[
 \ell\big(\|\A v\|^2-\mathcal E(v)\big)+\|\B\A v\|^2 ,
\]
where, writing $E_s(v)=R_sD_vR_sD_vR_s$,
\begin{equation}\label{eq:discount}
\begin{aligned}
 \mathcal E_A(v)&=\sum_s\tr(L_0(R_s)E_s(v)),\\
 \mathcal E_D(v)&=\tfrac\eta2\sum_s\tr((I-\Phi(\omega(Y_s)))E_s(v)),\\
 \mathcal E(v)&=\mathcal E_A(v)+\mathcal E_D(v)
                   +(\tv-1)\sum_s\tr(V_s E_s(v)).
\end{aligned}
\end{equation}
The first two terms are nonnegative since
$0\preceq\Phi(\omega(Y_s))\preceq I$. We account for the sign of
the last term when summing over directions.

\subsection{The inverse metric and the coordinate correction}\label{sec:inverse}

We first bound the metric cost at a minimizer. Write
$d_i=(Q^{-1})_{ii}\ge1$ and $u_i=z_i^2$ in the original coefficient basis. Then
\begin{equation}\label{eq:metriccost}
 4\fq\le L=dt,\qquad
 \sum_i(1-u_i)(d_i-1)\le t C_\lambda,\qquad C_\lambda=\frac d{4\lambda^2}.
\end{equation}
For the first inequality, use the eigenbasis of $Q$ in
\eqref{diag}. For an eigenpair $(y,v_y)$ of $Y$ and eigenpairs
$(r_j,v_j)$ of $R$, let
\[
 b_{ij}=|\langle v_y,\widetilde B_i v_j\rangle|^2,\qquad
 y=\sum_{ij}b_{ij}p_i r_j,\qquad E_y=\sum_{ij}b_{ij}p_i r_j^2.
\]
For fixed $y$ the weights sum to at most one. For fixed $j$ the sum
over $y,i$ is at most one as well. For $0\le p,y\le1$ and $r\ge0$,
\[
 4p(1-p)r\le pr^2+(1-y)r-2ypr+2y^2 .
\]
Indeed $pr^2+2y^2\ge2\sqrt{2p}\,ry$ and
$(1-2p)^2\ge y(1-\sqrt{2p})^2$.
Multiply by $b_{ij}$ and sum to obtain
\[
 4\sum_{ij} b_{ij}p_i(1-p_i)r_j
           \le E_y+(1-y)\sum_{ij}b_{ij}r_j .
\]
Moreover $w_g(r)\ge\eta(r-c)$ by completing the square in
$r-h$ for $r>h$ and using
$4(\tau+\alpha)[\eta(c-h)+\tau(h^2-\ha^2)]>(\eta-2\tau h)_+^2$.
Thus for $y>c$, since $\sum b_{ij}r_j\ge y$,
\[
 u(y)(1-y)\sum b_{ij}r_j
 \le\eta\big(\sum b_{ij}r_j-c\big)\le\sum b_{ij}w_g(r_j).
\]
The bound by $\sum b_{ij}w_g(r_j)$ also holds for $y\le c$
because $u(y)=0$. Multiply the preceding estimate of the weighted sum by
$u(y)$ and sum over both signs and image eigenvectors. By
\eqref{diag} this gives $4\fq\le\lu+\Lg$, proving
\eqref{eq:metriccost} since $\delta<1$.

\lead{Curvature from the reward}
In all averages below include the mass $t-m$ at
$u_i=1$, $d_i=1$, $f_\epsilon(z_i)=\fa$. Then $X_f=\overline{f_\epsilon(z_i)}$ from \eqref{eq:objective}.
For this calculation put
\[
 s_i=d_i-1,\quad x=\rr X_f,\quad y_i=\epsilon f_\epsilon(z_i),\quad
 v_*=\epsilon\fa,\quad
 \Lambda=\frac{2\delta a_0^2 A\lambda^2}{dW},\quad L_*=\Lambda-1 .
\]
Here $\Lambda>1$ by the price checks. The Hessian of $\rc_t$
in the free coefficients, divided by $W/(a_0\sqrt t)$, is the
diagonal with entries $(1+x)f_\epsilon''(z_i)/2$ plus a positive
semidefinite outer product. The second derivative of $\fq$ along
$z+\xi Jv$ is $-2\delta\lambda^2\sum_i s_i(Jv)_i^2$. Add the preceding upper bound on spectral curvature,
including both signs, to the exact second derivatives of the metric
cost and negative reward in \eqref{eq:full}. This is our upper form.
If it is positive semidefinite, multiplication by $ad\sqrt t$ and
\eqref{eq:co} give
\begin{equation}\label{curv}
 \begin{aligned}
 dAW\langle v,H_Qv\rangle
       &\le\ell(\|\A v\|^2-\mathcal E(v))+\|\B\A v\|^2,\\
 H_Q&=J\diag\left(\frac{1+x}{1+y_i}+\Lambda s_i\right)J .
 \end{aligned}
\end{equation}

\lead{The inverse trace}
The central estimate for this reward is
\begin{equation}\label{eq:trace-inverse}
 H_Q\succ0,\qquad \frac1m\tr H_Q^{-1}
       =\frac1m\sum_{i\in\I}{\frac{1+s_i}{(1+x)/(1+y_i)+\Lambda s_i}}\le1 .
\end{equation}
The equality follows by cyclic permutation. Positivity is immediate.
When $x<v_*$ each added term equals $(1+v_*)/(1+x)>1$. Thus it
suffices in that case to bound the mean over all mass by one.
The bound holds termwise if $\epsilon=0$, $X_f=0$ or $x\ge v_*$.
Otherwise $0<x<v_*$ and $0<\epsilon\le\rr$. Put $T=x-L_*$.
Subtract the contribution at $s_i=0$ in each summand and multiply
by $1+x$. Since $\bar y=(\epsilon/\rr)x$, we need
\begin{equation}\label{eq:inverse-reduced}
 \overline{\frac{s_i(1+y_i)(T-\Lambda y_i)}
                    {1+x+\Lambda(1+y_i)s_i}}\le x(1-\epsilon/\rr).
\end{equation}
This holds for $T\le0$. In the remaining cases put $C=C_\lambda$,
$M=\overline{1-u_i}$. For $w>0$, Jensen's inequality with weights
proportional to $1-u_i$ and \eqref{eq:metriccost} give
\[
 \overline{\frac{(1-u_i)s_i}{w+\Lambda s_i}}
              \le\frac{MC}{wM+\Lambda C},
\]
since $s/(w+\Lambda s)$ is concave and increasing. This also holds
when $M=0$.

If $0<T\le\Lambda v_* /(1+v_*)$, then
$\Lambda-T\ge T/v_*$ and $y_i\ge v_*u_i$. Thus
\[
 (1+y_i)(T-\Lambda y_i)
       =T-(\Lambda-T)y_i-\Lambda y_i^2\le T(1-u_i).
\]
Jensen's bound with $w=1+x$ and $M\le1$ shows that the left side
of \eqref{eq:inverse-reduced}, divided by $x$, is at most
\[
 \frac{C(1-L_*/x)}{1+x+\Lambda C}
 \le \frac{C}{(\sqrt{L_*}+\sqrt{\Lambda(1+C)})^2}.
\]
The last comparison follows by expanding
$(T+L_*)(T+\Lambda(1+C))/T$ and applying the arithmetic-geometric
mean inequality. It suffices to impose
\begin{equation}\label{eq:smallx}
       \epsilon/\rr+
       \frac{C}{(\sqrt{L_*}+\sqrt{\Lambda(1+C)})^2}\le1 .
\end{equation}

If $T>\Lambda v_* /(1+v_*)$, a positive numerator requires
$y_i<T/\Lambda\le x$ and satisfies $T-\Lambda y_i\le T(1-u_i)$.
Divide the fraction in \eqref{eq:inverse-reduced} by $1+y_i$
in numerator and denominator. It is at most
$T(1-u_i)s_i/(1+\Lambda s_i)$, also when its numerator is
nonpositive. Here Jensen's bound with $w=1$ applies. Since
$f_\epsilon(z_i)\le u_i$,
\[
 M\le1-X_f=1-x/\rr\le
 M_0:=\left(1-\frac{L_*}{\rr}
                  -\frac{\Lambda(\epsilon/\rr)\fa}{1+v_*}\right)_+ .
\]
With $T/x\le(1-L_*/v_*)_+$ a sufficient test is
\begin{equation}\label{eq:largex}
 \frac{\epsilon}{\rr}+
    \left(1-\frac{L_*}{v_*}\right)_+
                   \frac{M_0 C}{M_0+\Lambda C}\le1 .
\end{equation}
Appendix~\ref{app:tests} checks \eqref{eq:smallx} and \eqref{eq:largex}
where $\epsilon,\rr>0$. This proves
\eqref{eq:trace-inverse}.

\subsection{Summing over directions}

For a linear map $\mathcal T$ between finite-dimensional inner-product
spaces, write $\|\mathcal T\|_{\HS}^2=\sum_j\|\mathcal T e_j\|^2$ for
an orthonormal basis of its domain. Put
\[
 \begin{gathered}
  \vartheta=\texttt{gain}(q),\quad
  u_0=(\eta/2+\Delta)/T_2<1,\quad j_0=2\rho-\rho^2,\\
  F_1(x)=1-(1-\rho x/3)^3.
 \end{gathered}
\]
The polynomials $\vartheta,\rho$ take values in $(0,1)$ and satisfy
\begin{equation}\label{eq:gain}
 0<\rho<1,\qquad
 \vartheta\le\rho\left[1-\rho u_0/3+(\rho u_0)^2/27\right].
\end{equation}
To charge the two terms in \eqref{eq:discount} separately, put
\[
 X_0=\frac{\Delta}{T_2},\quad Y_0=\frac{\eta}{2T_2},\qquad
 \omega_0=\frac{\vartheta u_0}{F_1(u_0)}\in(0,1],\qquad
 X_0+Y_0=u_0 .
\]
Use the slopes
\[
 \vartheta_A=\omega_0\frac{F_1(X_0)}{X_0},\qquad
 \vartheta_D=\omega_0\frac{F_1(u_0)-F_1(X_0)}{Y_0},\qquad
 e=\vartheta_D\eta/2.
\]
Both slopes lie in $(0,1)$ and $\vartheta_D\le\vartheta_A$.
Define
\[
 T_1=\wh-e+(1-\vartheta_A)\Delta_0
 =\wh-\vartheta\eta/2+(1-\vartheta)\Delta
                 -(1-\vartheta_A)(\Delta-\Delta_0).
\]
The following comparison uses two chords of a concave cubic.
\begin{equation}\label{eq:corner}
  \vartheta_A x+\vartheta_D y\le F_1(x+y)
  \qquad (x,y\ge0,\ x\le X_0,\ x+y\le u_0).
\end{equation}
At fixed $x+y$, filling $x$ first maximizes the left side. The
resulting two line segments interpolate $\omega_0 F_1$ at
$0,X_0,u_0$. This proves \eqref{eq:corner}.

\lead{Combining the directional inequalities}
Let
\[
 p_V=\tv\big(1-\rho/3+\rho/(3\tv)\big)^3 .
\]
We will prove
\begin{equation}\label{dirs}
 dAW\left[mj_0-\frac{\rho^2}{\ell}\|\B\|_{\HS}^2\right]
 \le\ell\mathcal C ,
\end{equation}
where $\mathcal C$ is given in \eqref{eq:retained} below.
Equation \eqref{curv} forces $\A$ to be injective. Choose an
orthonormal basis $v_i$ diagonalizing $\A^*\A$ and put
\[
 a_D=\sum_s\tr(\DD(R_s)E_s(v_i)),\qquad
 a_V=\sum_s\tr(V_sE_s(v_i)),\qquad a_i=a_D+\tv a_V=\|\A v_i\|^2 .
\]
Here $a_D,a_V$ depend on $i$. Since $\DD\ge\wh>0$, vanishing of
$a_D$ would force $a_i=0$. Set
\[
 x=\mathcal E_A(v_i)/a_D,\quad y=\mathcal E_D(v_i)/a_D,\quad
 \xi_i=\frac{a_D}{a_i}(x+y)+\frac{\tv a_V}{a_i}(1-1/\tv).
\]
The ratios $L_0/(\wh+L_0)$ and $(L_0+\eta/2)/(\wh+L_0)$
increase with $L_0\in[0,\Delta]$. Since $\DD\ge\wh+L_0$, this
gives $x\le X_0$ and $x+y\le u_0$, including directions supported
below $h$. The number $\xi_i$ may be negative.
Concavity of $F_1$ on $(-\infty,1]$ gives
\[
 0<a_i(1-F_1(\xi_i))
 \le a_D(1-\vartheta_Ax-\vartheta_D y)+p_Va_V .
\]
Define $t_i$ by writing the right side as $t_i a_i$. Set
$b_i=\|\B\A v_i\|^2/(\ell a_i)$ and
$\tilde d_i=\langle v_i,H_Qv_i\rangle$.
The vectors $\A v_i/\sqrt{a_i}$ are orthonormal, so
$\sum_i b_i\le\|\B\|_{\HS}^2/\ell$. Cauchy--Schwarz gives
$\tilde d_i^{-1}\le\langle v_i,H_Q^{-1}v_i\rangle$, whose sum is
at most $m$ by \eqref{eq:trace-inverse}. By \eqref{curv},
\[
             0<dAW \tilde d_i\le\ell a_i(1+b_i-\xi_i).
\]
The arithmetic-geometric mean inequality gives
\[
 \frac{t_i \tilde d_i}{1+b_i-\xi_i}+
 \rho^2(1+b_i-\xi_i)+\frac{\rho}{\tilde d_i}
 \ge 3\rho t_i^{1/3}\ge3\rho-\rho^2\xi_i .
\]
Thus the sum of the first fractions is at least
$mj_0-\rho^2\|\B\|_{\HS}^2/\ell$. Multiplying the directional
inequalities by $t_i/(1+b_i-\xi_i)$ and summing proves \eqref{dirs}
with $\mathcal C=\sum_i t_i a_i$.
Finally $\sum_i E_s(v_i)=R_sY_sR_s$ by orthonormality, giving
\begin{equation}\label{eq:retained}
 \mathcal C=\sum_s\tr\big(
 [\DD(R_s)-\vartheta_A L_0(R_s)-eI+e\Phi(\omega(Y_s))+p_VV_s]
                    R_sY_sR_s\big).
\end{equation}

\section{An upper bound for the second map}\label{sec:shared}

We now estimate the two maps in \eqref{dirs}. To keep track of the
two normalizations put
\begin{equation}\label{eq:W}
 \begin{gathered}
 R_0=2T_1 q\ga^3/d,\quad J_0=j_0-dk,\quad
 f_*=\frac{J_0}{d(p_V+R_0)},\qquad k'=k+f_*(p_V-1),\\
 W=\frac{2(p_V+R_0)}{A(1-c)J_0},\qquad
 \mathcal Y=\rho^2\|\B\|_{\HS}^2/\ell,\qquad b_0'=1-m/t .
 \end{gathered}
\end{equation}
The parameters $k,\chi$ of Appendix~\ref{app:data} have
$k>\chi/4>0$ and $J_0,k'>0$. We have $dAW=\ell/f_*$, so
\eqref{dirs} becomes
\begin{equation}\label{eq:need}
                       mj_0\le f_*\mathcal C+\mathcal Y .
\end{equation}
We will need a family of estimates for $\mathcal Y$. They all
compare the contribution in each row to a multiple of a diagonal
entry of $V$ plus an additive term. These two quantities can be
traded against one another.

\subsection{The exchange term for symmetric perturbations}\label{sec:exchange}

Fix one sign. Let
\[
 V_B=\sum_iB_i U B_i,\quad V'=R^{1/2}VR^{1/2},\quad
 V_B'=R^{1/2}V_BR^{1/2},\quad X_i=U^{1/2}C_iR^{1/2}.
\]
We have $V_B\succeq V$ because $Q\preceq I$, and
$\tr V_B\le(1-b_0')\tr U$ by $\sum B_i^2\preceq (m/t)I$.
The unscaled second map of \eqref{eq:maps} is
$\mathcal T S=\sum_i X_i S X_i^\top$. Its input space consists
only of symmetric matrices, with the norm determined by $N_2$.
In an eigenbasis for $N_2$ with eigenvalues $s_j>0$, let
$x_{ij}$ be column $j$ of $X_i$ and $Z_{jk}=\sum_i x_{ij}x_{ik}^\top$.
An orthonormal basis of the input space consists of
$E_{jj}/\sqrt{s_j}$ and $(E_{jk}+E_{kj})/\sqrt{s_j+s_k}$ for $j<k$,
where $E_{jk}$ are matrix units. Hence
\[
 \|\mathcal T\|_{\HS}^2
   =\sum_{j,k}\frac2{s_j+s_k}\|\operatorname{sym} Z_{jk}\|_F^2 ,
 \qquad \operatorname{sym}Z=(Z+Z^\top)/2 .
\]
\lead{A clipped inverse}
Set $b_c=.6+1.4\,\texttt{w2}(q)$, with $.6<b_c<2$, and
\[
 d_c(x)=\min(x^{-1/2},\sqrt{b_c}/x),\qquad
 a_c(x)=x^{-1}-d_c(x)^2/2,\qquad \zeta_0=\frac{\rho^2\lambda^2}{4\eta}.
\]
The clipping makes $x d_c(x)$ constant at large $x$. This will
bound the additive cost of an eigenvalue even when $R$ becomes
large. The functions $d_c$ and $a_c$ use the cutoff $b_c$, unrelated
to the image cutoff $c$.
For $x,y>0$ and any square real matrix $Z$,
\begin{equation}\label{eq:exchange}
 \frac2{x+y}\|\operatorname{sym}Z\|_F^2
 \le\frac{a_c(x)+a_c(y)}2\|Z\|_F^2+
                  \frac{d_c(x)d_c(y)}2\tr(Z^2).
\end{equation}
Indeed $a_c(x)+a_c(y)\ge1/\sqrt{xy}\ge d_c(x)d_c(y)$,
which settles the skew part. For $x\le y$, $d_c$ is decreasing
and $x d_c(x)$ is nondecreasing. Consequently
\[
 [d_c(x)-d_c(y)]^2\le(1-x/y)^2/x
                   \le2(x-y)^2/[xy(x+y)] .
\]
The second bound is exactly what is needed for the symmetric part.
The two parts are orthogonal and their squared norms enter
$\tr(Z^2)$ with opposite signs.

For the next computation normalize by setting
\[
 H_*=\frac{R\DD(R)}{\tv\lambda^2},\qquad
 S_*=\frac{V'}{\lambda^2},\qquad F_*=\frac{V_B'}{\lambda^2},
 \qquad N_*=H_*+S_*=\frac{N_2}{\tv\lambda^2}.
\]
We claim
\begin{equation}\label{bmap}
 \frac{\rho^2}{2\eta}\|\mathcal T\|_{\HS}^2
 \le \frac{\zeta_0}{\tv}
   \left[2\tr(a_c(N_*)F_*)+\tr(d_c(N_*)S_*d_c(N_*)S_*)\right].
\end{equation}
Apply \eqref{eq:exchange} at $x_j=s_j/(\tv\lambda^2)$ and $x_k$,
with the overall factor $1/(\tv\lambda^2)$. For $H'\succeq0$ put
$G(H')_{il}=\tr(X_iH'X_l^\top)$.
By \eqref{gram}, $G(I)\preceq\lambda^2Q^{-1}$. On expanding,
\[
 \sum_{j,k}a_c(x_j)\|Z_{jk}\|_F^2
 =\tr\big(G(a_c(N_*))G(I)\big)
 \le\lambda^2\tr(a_c(N_*)V_B'),
\]
where $JQ^{-1}J=I$ in the last step. The trace of a square in
\eqref{eq:exchange} interchanges two column indices. With $D_*=d_c(N_*)$,
expansion and regrouping give
\begin{align*}
 \sum_{j,k}d_c(x_j)d_c(x_k)\tr(Z_{jk}^2)
 &=\sum_{i,l}\tr[(X_iD_*X_l^\top)^2]\\
 &\le\sum_{i,l}\|X_iD_*X_l^\top\|_F^2=\tr(D_*V'D_*V').
\end{align*}
Together these give \eqref{bmap}.

\lead{The part containing $V_B-V$}
Split $F_*$ into $F_*-S_*$ and $S_*$. For any $\alpha_b>1$ choose
$P_b=b_c(2\alpha_b-1+2\sqrt{\alpha_b(\alpha_b-1)})$. Then
\[
 2a_c(x)=\frac1x+\frac{(x-b_c)_+}{x^2}
       \le\frac1x+\frac{\alpha_b}{x+P_b}.
\]
Indeed $\max_{x>b_c}(x-b_c)(x+P_b)/x^2
=(b_c+P_b)^2/(4b_cP_b)=\alpha_b$.
Apply the inequality at $N_*$ and use $N_*\succeq H_*$ to increase
both inverses. Thus in the eigenbasis of $R$, the coefficient of
the diagonal entry of $V_B-V$ at radius $r$ is bounded by
\begin{equation}\label{eq:ab}
 A_B(r)=\zeta_0\left[\frac1{\DD(r)}+
                 \frac{\alpha_b}{\DD(r)+P_b\tv\lambda^2/r}\right]\le\chi .
\end{equation}
For the last inequality take $r_0$ from the data, with
$\max(c,h_2)<r_0<1$, and
$\alpha_b=.99(\chi/\zeta_0-1/\DD(r_0))(\wh+\kappa)>1$.
The scalar tests cover the interval through $r_0$.
For $r\ge r_0$ use
$\DD(r)=\wh+\kappa-\kappa h/r$. The bracket in \eqref{eq:ab}
is a convex function of $1/r$. The endpoint $1/r=0$ follows by
the choice of $\alpha_b$ and the endpoint $1/r=1/r_0$ by the test.

\lead{A family of scalar comparisons for $V$}
The remaining terms involve $S_*$. Use $S_*=N_*-H_*$ once
in the second trace. To keep part of the negative contribution,
let $Z$ be any real diagonal matrix in the eigenbasis of $R$.
Expanding $\|H_*^{1/2}(D_*-Z)S_*^{1/2}\|_F^2\ge0$ gives
\[
 \tr D_*H_*D_*S_*
      \ge2\tr D_*H_*ZS_*-\tr Z^2H_*S_* ,
\]
using transposition and $ZH_*=H_*Z$. Consequently
\[
 2\tr(a_c(N_*)S_*)+\tr(D_*S_*D_*S_*)
 \le\tr\big[(2a_c(N_*)+N_*D_*^2-2D_*H_*Z+Z^2H_*)S_*\big].
\]
In a row with eigenvalue $r$ of $R$ write $y=r\DD(r)/(\tv\lambda^2)$
and $w=\sqrt y\,Z_{rr}$, using the row index as a subscript.
For an eigenvalue $x$ of $N_*$ put $A_*=w\sqrt{b_cy}$ and
\begin{equation}\label{eq:Ly}
\begin{aligned}
 L_y(x)&=2a_c(x)+xd_c(x)^2-2\sqrt y\,w d_c(x)+w^2\\
 &=\begin{cases}
 1/x+1+w^2-2w\sqrt{y/x},&x\le b_c,\\
 w^2+(2+b_c-2A_*)/x-b_c/x^2,&x\ge b_c .
 \end{cases}
\end{aligned}
\end{equation}
Writing the last $S_*$ in the trace as $N_*-H_*$ expresses the
right side exactly as the sum of $(x-y)L_y(x)$ weighted by squared
overlaps of the two eigenbases. In particular, if
\begin{equation}\label{eq:line-bound}
         (x-y)(L_y(x)-M_y)\le B_y\qquad (x>0),
\end{equation}
the row contributes at most $M_y(S_*)_{rr}+B_y$.
Indeed the weights sum to one in each row, and the weighted
sum of $x-y$ is $(S_*)_{rr}$. We may choose $w$ separately in
each row. Since $(S_*)_{rr}\ge0$, we can also increase the slope
\emph{after} this averaging step.

\lead{Rows with no additive cost}
For $y\le b_c$ put $u=\sqrt{b_c/y}\ge1$, $v=u-1$, $k_b=2-b_c/2$ and
\[
 \omega_b=\min\{k_b,\sqrt{2+(2-b_c)/v}-1\},\qquad
 A_*=\min\{b_c/u,b_c/2+\omega_b v\},\quad w=A_*/\sqrt{b_c y}.
\]
Use $\omega_b=k_b$ at $v=0$. Then $A_*\le u$, by the second
entry when $v\le1$ and the first otherwise. The derivative of $L_y$
up to $b_c$ has the sign of $A_*\sqrt{x/b_c}-1$. Thus $L_y$
decreases through $y$ and has its maximum on $[y,b_c]$ at an endpoint.
For $x\ge b_c$ the quadratic in $1/x$ is at most
$w^2+(2+b_c-2A_*)^2/(4b_c)$. Subtracting this number from $L_y(y)$
and multiplying by $b_c$ gives
\[
           (u-1)(2u-b_c)-(A_*-1-b_c/2+u)^2\ge0 .
\]
Indeed $A_*-1-b_c/2+u$ is nonnegative by considering $u\le2$
and $u\ge2$ separately, and is at most
$\sqrt{(u-1)(2u-b_c)}$ by the choice of $\omega_b$.

For $y\ge b_c$ choose instead
\[
 A_*=\min\{1,b_c,(1+b_c-b_c/y)/2\},\qquad w=A_*/\sqrt{b_c y}.
\]
Now $L_y$ decreases up to $b_c$. On $[b_c,\infty)$ it increases
and then decreases, allowing an empty increasing part. Since
$2+b_c-2A_*\ge1+b_c/y$, it is nonincreasing after $y$ and
$L_y(b_c)\ge L_y(y)$ by subtraction. In either case $L_y(x)\ge L_y(y)$
for $x\le y$ and the opposite inequality holds for $x\ge y$.

We have therefore proved \eqref{eq:line-bound} with $B_y=0$ and
$M_y=L_y(y)=G_0(y)/y$, where
\begin{equation}\label{eq:Gclip}
 G_0(y)=\begin{cases}
 1+[\sqrt y-\sqrt{b_c}/2-\omega_b(1/\sqrt y-1/\sqrt{b_c})]_+^2,
       &y\le b_c,\\
 2+b_c-2A_*-b_c/y+A_*^2/b_c,&y\ge b_c .
 \end{cases}
\end{equation}
Both formulas give $1+b_c/4$ at $b_c$. The coefficient of $V$
after restoring the factor in \eqref{bmap} is bounded by
\[
                 A_V(r)=\zeta_0G_0(y)/\DD(r).
\]
For later checks, $G_0$ is nondecreasing and $G_0(y)/y$ is nonincreasing.
On the low branch $\omega_b v$ is the minimum of $k_b v$ and
$\sqrt{2v^2+(2-b_c)v}-v$, both increasing and concave. Its
derivative lies in $[0,k_b]$ where it exists. Thus, when the
positive part is active, $G_0=1+(b_c/u-A_*)^2/b_c$ increases with
$y$. Differentiating $A_*$ in $u$ gives
\[
 yG_0'(y)-G_0(y)=(1/u-A_*/b_c)(A_*+uA_*')-1
       \le(1/u-1/2)(b_c/2+uk_b)-1\le0 .
\]
In the first inequality replace $A_*'$ by $k_b$ and use monotonicity
of the resulting product in $A_*\ge b_c/2$. The last product decreases
from one at $u=1$. If the positive part vanishes then $G_0=1$.
On the upper branch $yG_0'$ equals $b_c/y$ for constant $A_*$ and
$A_*/y$ otherwise, both in $[0,1]$. These arguments apply at all
joins by continuity.

\subsection{Changing the slope in one row}\label{sec:slope}

We give three choices of additive term at a prescribed slope
$s\ge0$ for $V_{rr}$. In \eqref{eq:line-bound} this means slope
$M_y=p^2/y$ with $p=\sqrt{s\DD(r)/\zeta_0}$.
The desired inequality is on the \emph{averaged} row. If a smaller
slope already works with no additive cost it can always be used.
In particular the cost is zero if $s\ge A_V(r)$.

\lead{A square completion}
For
\[
 0\le A_*\le\overline A:=\min\{1,(1+b_c-b_c/\max(y,b_c))/2\}
\]
the function $L_y$ is at least $L_y(y)$ to the left of $y$ and
at most $L_y(y)$ to its right. For $y\le b_c$ this follows from
$A_*\le b_c/2$. For $y>b_c$ the derivative changes sign at most once
above $b_c$, from positive to negative, and
\[
 L_y(b_c)-L_y(y)=(1/b_c-1/y)(1+b_c-2A_*-b_c/y)\ge0 ,
 \qquad (2+b_c-2A_*)y\ge2b_c.
\]
If $M_y\ge L_y(y)$ this suffices. Otherwise \eqref{eq:line-bound}
holds for $x\le y$ with any nonnegative cost. For $x\ge y$ let
$X_*\ge0$, $S_*=A_*+b_c X_*\le(1+b_c)/2$, temporarily using
$S_*$ for a scalar. Then
\[
       x(L_y(x)-w^2-b_c X_*^2)\le2+b_c-2S_* .
\]
Above $b_c$ this follows from $b_c(1/x-2X_*+xX_*^2)\ge0$.
Below $b_c$ the left side is convex, and the endpoint at zero
uses $2+b_c-2S_*\ge1$. If $\Delta'=M_y-w^2-b_cX_*^2\ge0$,
maximizing $(x-y)((2+b_c-2S_*)/x-\Delta')$ over $x\ge y$ gives
$[\sqrt{2+b_c-2S_*}-\sqrt{y\Delta'}]_+^2$.

At fixed $S_*$, the expression $yw^2+b_c yX_*^2$ is minimized at
$A_*=yS_* /(1+y)$, $X_*=S_* /(b_c(1+y))$. The minimum is
$S_*^2/K_b$ with $K_b=b_c(1+1/y)$. Thus write
\[
 \begin{aligned}
 P_0&=p\sqrt{K_b},&
 S_{\max}&=\min\{(1+b_c)/2,\overline A(1+1/y)\},\\
 S_0&=\min\{S_{\max},.66P_0\},&
 \gamma_s&=\min\left\{\sqrt{\frac{K_b}{2+b_c+K_b-2S_0}},
                  \frac{S_{\max}}{\max(P_0,.1)}\right\}.
 \end{aligned}
\]
Then $\gamma_s<1$ and $S_*=\gamma_s P_0\le S_{\max}$, including
$p=0$. Restoring the factor of \eqref{bmap}, one valid cost is
\begin{equation}\label{eq:pricey}
 Z_r(s)=\frac{\zeta_0}{\tv}
       \left[\sqrt{2+b_c-2\gamma_sP_0}-p\sqrt{1-\gamma_s^2}\right]_+^2 .
\end{equation}

\lead{Interpolation}
For $s<A_V(r)$ and $0<\theta<1$, another admissible cost is
\begin{equation}\label{eq:mix}
     \frac{A_V(r)-s}{A_V(r)-\theta s} Z_r(\theta s).
\end{equation}
Indeed the convex combination of the zero-cost bound at $A_V(r)$
and the bound at $\theta s$ with this weight on the latter has
slope $s$. For simultaneous use on all rows, choose each diagonal
entry in the square completion to give the smaller \emph{actual}
bound for its row before taking the sum. This is at most the
stated convex combination. The diagonal entries are independent in
the expansion, even at repeated eigenvalues.

\lead{A local estimate}
Suppose $1\le b_c<2$, $y\le.60$, and $p^2\ge.93$. Write
$\theta=\min(1,p^2)$. With $w=1$ one has
\begin{equation}\label{eq:local}
  (x-y)(L_y(x)-\theta/y)\le
           \frac{(1-\theta)^2}{4(\theta-1.066 y)} \qquad(x>0).
\end{equation}
Indeed $L_y$ decreases through $y$ with $L_y(y)=1/y$.
For $x\ge b_c$ the quadratic in $1/x$ gives
\[
 yL_y(x)\le y\left[1+
       \left((1+b_c/2)/\sqrt{b_c}-\sqrt y\right)^2\right]
       \le y[1+(1.5-\sqrt y)^2]<.93 .
\]
The last expression increases up to $.60$. For $y\le x\le b_c$ put
$U(x)=x(L_y(x)-\theta/y)=1+(2-\theta/y)x-2\sqrt{xy}$.
This is convex with
$U(1.3y)\le1-1.3(.93)+.60(2.6-2\sqrt{1.3})<0$, hence it is
nonpositive from $1.3y$ to $b_c$. On $[y,1.3y]$ use the secant
\[
 U(x)\le1-\phi-(\theta-\phi)x/y,\qquad
       \phi=\frac{2y\sqrt{1.3}}{1+\sqrt{1.3}}<1.066y .
\]
Multiplying by $1-y/x$ and maximizing gives
$(\sqrt{1-\phi}-\sqrt{\theta-\phi})^2$, which proves
\eqref{eq:local}. The row cost is the right side of
\eqref{eq:local} times $\zeta_0/\tv$.

\subsection{The cost used at full price}

Take $s=\chi(1-r/2)_+^2$ and put
\[
 \varepsilon_r=\texttt{rPay}(q)(b_c-1)_+,\qquad
 B_0=.88\,\zeta_0 q^2\varepsilon_r^2/\tv,\qquad
 \Theta=s\DD(r)/\zeta_0.
\]
These expressions are independent of the sign of the slack.
The tests in Appendix~\ref{app:tests} give $q\varepsilon_r<.07$,
$y(h)<.52$ for $y(r)=r\DD(r)/(\tv\lambda^2)$ and
\begin{equation}\label{eq:low-r}
\Theta\ge G_0(y)-
 \begin{cases}
 0,&0<r\le\ha,\\
 q\varepsilon_r(r-\ha)/(h-\ha),&\ha<r\le h,\\
 q\varepsilon_r\min(1,25(.60-y)_+),&h<r\le c.
 \end{cases}
\end{equation}
Whenever $\Theta<G_0(y)$ here, $b_c>1$, $y\le.60$ and
$\Theta>.93$. Since $G_0(y)\ge1$, \eqref{eq:local} costs at most
$B_0$, with the extra factor $((r-\ha)/(h-\ha))^2$ in the middle
interval. Thus the following costs $\mathcal Z(r)$ suffice.
\begin{itemize}
\item Use zero through $\ha$, $B_0((r-\ha)/(h-\ha))^2$ through
$h$, and $B_0$ through $c$.
\item For $c<r\le2$ use the minimum of \eqref{eq:pricey}
and \eqref{eq:mix} at $\theta=.77$, using zero if $s\ge A_V(r)$.
\item Above two take $\zeta_0(2+b_c)/\tv$, by \eqref{eq:pricey}
at zero slope.
\end{itemize}
Since $s\le\chi(1-r)+kr^2$ for all $r>0$, adding
$\chi\tr(V_B-V)$ from \eqref{eq:ab} and using $\tr(RV)=\tr(YU)$
gives
\begin{equation}\label{eq:second-bound}
 \mathcal Y\le k\lu+\chi(Z-P)-b_0'\chi Z+\sum_{s,r}\mathcal Z(r) .
\end{equation}
In sums $\sum_{s,r}$ the index $s$ again denotes the sign of the
slack and $r$ ranges over the spectrum of $R_s$ with multiplicity.
Here we used $\rho^2\|\B_s\|_{\HS}^2/\ell
=\rho^2\|\mathcal T\|_{\HS}^2/(2\eta)$.

\section{The first map and the common estimate}\label{sec:first-map}

\subsection{A cap for the first map}\label{sec:cap}

We now bound $\mathcal C$ in \eqref{eq:retained}. For each sign put
$P_R=RYR$. Retain the difference
$S_Y=\tr(VR(I-Y)R)\ge0$ between $\tr(RVR)$ and
$\tr(VP_R)$. The other two terms are
\[
  \tr(f_1(R)Y)+e\tr(\Phi(\omega(Y))P_R),
\]
where
\[
 \begin{gathered}
 \delta_r=(r-h)_+,\qquad a_g(r)=\wh r^2+\kappa r\delta_r,\quad f_2(r)=r^2,\\
 f_1(r)=a_g(r)-e f_2(r)+(1-\vartheta_A)L_0(r)r^2 .
 \end{gathered}
\]
For $r>0$, the quotient $f_1(r)/r^2$ equals
$\vartheta_A[\wh+\kappa\nu_0(r)]+(1-\vartheta_A)\DD(r)-e$,
positive and nondecreasing. Thus $f_1,f_2$ are strictly increasing.
We use the same transition point for both estimates.

\lead{Comparing partial sums}
Let $r_i,y_i$ be the eigenvalues of $R,Y$ in decreasing order.
The weights of Section~\ref{sec:trace} give
$\sum_{i\le k} y_i\le\sum_{i\le k}r_i$ for every $k$. Indeed the
left side takes at most one unit of mass from each $r_i$, with total
mass at most $k$. For a nonnegative nondecreasing function $p$
and a number $M'>0$ put
\[
  B_{p,M'}(r)=\min(p(r),M')r+(p(r)-M')_+.
\]
Summation by parts applies the partial sum inequality to the
decreasing weights $\min(p(r_i),M')$ for $i\le k$, zero afterwards.
Bounding $y_i$ by one on the excess gives
\begin{equation}\label{eq:prefix}
                   \sum_{i\le k}p(r_i)y_i
                       \le\sum_{i\le k}B_{p,M'}(r_i).
\end{equation}

Let $\Pi$ project onto the eigenspaces of $P_R$ above $c_-^3$ and
write $k=\operatorname{rank}\Pi$. Then
\[
 \tr(\Pi P_R)=\tr(YR\Pi R)\le\sum_{i\le k} y_i r_i^2 .
\]
Indeed $R\Pi R$ has rank at most $k$ and $R\Pi R\preceq R^2$.
The trace of a product of two positive semidefinite matrices is
bounded by the sum of the products of their ordered eigenvalues.
This follows by rearrangement, since the squared eigenbasis
overlaps have row and column sums one. Subtract $k c_-^3$ and use
\eqref{eq:prefix} with $p=f_2$. For any $M'_2>c_-^2$ we obtain
\[
 \tr(P_R-c_-^3 I)_+\le\sum_i[B_{f_2,M'_2}(r_i)-c_-^3]_+ .
\]
Because $\Phi(\omega(Y))\preceq I$ and
$\tr\Phi(\omega(Y))=\tr(\omega(Y)\Phi(I))\le\tr\omega(Y)$, it follows that
\begin{equation}\label{eq:maskcost}
 \tr(\Phi(\omega(Y))P_R)
 \le \sum_i[B_{f_2,M'_2}(r_i)-c_-^3]_+
              +c_-^3\tr\omega(Y).
\end{equation}
Taking the projection at $c_-^3$ lets us exploit the same cutoff
that enters $\omega$.

\lead{Matching the two caps}
\[
 M_*=\wh h^2+m_*,\qquad a_g(r_*)=M_* ,
\]
where $m_*$ is specified in Appendix~\ref{app:data}.
The function $a_g$ is strictly increasing and
$a_g(\max(c,h_2))<M_*<a_g(1)$ by Appendix~\ref{app:tests}.
Hence the point $r_*\in(\max(c,h_2),1)$ exists and is unique.

Set $M'_i=f_i(r_*)$ for $i=1,2$, so $M'_2>c_-^2$. The two transitions
occur at $r_*$, where $L_0(r_*)=0$. Hence
\[
 B_{f_1,M'_1}(r)+eB_{f_2,M'_2}(r)
               =B_{a_g,M_*}(r)+(1-\vartheta_A)L_0(r)r^3 .
\]
In particular $B_{f_2,M'_2}(r)=r^3$ up to $r_*$.
For $r\ge0$ set
\[
 B_{\rm cap}(r)=
 \begin{cases}
 T_1\ha^3,&r\le\ha,\\
 [T_1+(1-\vartheta_A)s_*(r-\ha)]r^3,&\ha<r\le h,\\
 a_g(r)r+(1-\vartheta_A)L_0(r)r^3-e\min(r^3,c_-^3),&h<r\le r_*,\\
 a_g(r)+M_*(r-1)-e c_-^3,&r>r_* .
 \end{cases}
\]
The two caps combine as follows, by considering the intervals cut by
$\ha,h,c_-,r_*$.
\begin{equation}\label{eq:capid}
 B_{f_1,M'_1}(r)+e[B_{f_2,M'_2}(r)-c_-^3]_+
              =B_{\rm cap}(r)-T_1(\ha^3-r^3)_+ .
\end{equation}

Summing the two caps and dropping the nonnegative final correction
in \eqref{eq:capid} gives
\begin{equation}\label{amap}
 \mathcal C\le p_V\lu+\sum_{s,r}B_{\rm cap}(r)
      +e c_-^3\sum_s\tr\omega(Y_s)-p_V\sum_s S_{Y_s}.
\end{equation}
We will use this inequality twice, with two different estimates
for the last term.

\subsection{Recovering a loss in the image}\label{sec:loss}

For one sign let $F_0=f_*p_V$, $A_0=F_0\eta$ and
\[
 \zeta=\texttt{zeta}(q),\quad y_*=\frac{c}{1-\zeta}<.62,\quad
 a_R=1-\frac{27}{32}(1-y_*),\quad
 e_R(y)=\min\{1,\sqrt{(1-y)/(1-a_R)}\}.
\]
Choose any $c<z\le y_*$ and put
$m_y=\min(y,z)$, $G=A_0(z-c)$. Define
\begin{equation}\label{eq:retain}
 J_z(y)=A_0(m_y-c)_+
  \left(2y-\frac{m_y(1-m_y)}{\max(1-y,1-a_R)}\right)
                   -4G(1-e_R(y)).
\end{equation}
We claim
\begin{equation}\label{eq:loss}
 F_0 S_Y\ge\sum_y J_z(y)-2G\sum_r(r-2)_+ .
\end{equation}

To see this put $U_0=u(\min(Y,zI))$ using spectral calculus.
Then $0\preceq U_0\preceq U$. In an eigenbasis of $Y$ let
\[
 B(y)=m_y(1-m_y)\sqrt{u(m_y)},\qquad
 H(y)=F_0 B(y)\sqrt{u(m_y)}=A_0(m_y-c)_+\le G .
\]
Apply $\|P\|^2\ge2\langle P,Q\rangle-\|Q\|^2$ in the direct sum of
Frobenius spaces to the arrays
\[
 P_i=(I-Y)^{1/2} R C_i U_0^{1/2},\qquad
 Q_i=(I-Y)^{-1/2}e_R(Y) C_i B(Y).
\]
Here $\sum_i\|P_i\|_F^2\le S_Y$. By cyclicity and self-adjointness
of $\Phi$, the cross term is
\[
 2F_0\sum_i\langle P_i,Q_i\rangle=
 2\tr(YH(Y))-2\tr\big((I-e_R(Y))\Phi(H(Y))R\big).
\]
The product $(I-e_R(Y))\Phi(H(Y))/G$ has operator norm at most one
and nuclear norm at most $\tr(I-e_R(Y))$, since $0\preceq\Phi(H)\preceq GI$.
The absolute diagonal entries in the eigenbasis of $R$ therefore
are at most one and sum to at most this trace. Splitting $r$ into
$\min(r,2)+(r-2)_+$ gives the two subtractions in
\eqref{eq:retain} and \eqref{eq:loss}.

Finally $h_R(y)=1/\max(1-y,1-a_R)$ and
$B(y)^2=\eta m_y(m_y-c)_+(1-m_y)$ are nondecreasing.
For the latter, between $c$ and $z$ its derivative divided by
$\eta$ is $y(2-3y)-c(1-2y)$, positive on both sides of $1/2$
since $z<.62$. Hence
\[
   \sum_i\|Q_i\|_F^2=\tr(h_R(Y)\Phi(B(Y)^2))
                     \le\sum_y h_R(y)B(y)^2 .
\]
Indeed the matrix of weights $\sum_i(C_i)_{jk}^2$ has row and column
sums at most one. Write each nondecreasing sequence as a positive
combination of indicators of final segments. Between two such
segments the total weight cannot exceed the smaller cardinality,
which equals the cardinality of their intersection.
This proves \eqref{eq:loss}.

The first term in \eqref{eq:retain} is at least
$A_0m_y(m_y-c)_+$. For $y\le z$ this is equality. For
$z<y\le a_R$ subtract $Gz$ to get $G(y-z)(2-z/(1-y))\ge0$,
since $z<.62<2(1-a_R)$. Above $a_R$ the term is increasing.

\subsection{A common convex majorant}\label{sec:metric}

For $y\ge c$, $\chi(1-y)u(y)=\eta\chi(1-c/y)$. The tangent at
$y_*$ is $L_*(y)=\lambda_*y-\eta\chi(1-2\zeta)$ with
$\lambda_*=\eta\chi(1-\zeta)^2/c$. Its error equals
$\lambda_*(y-y_*)^2/y$. We improve its intercept using the loss.
Choose
\[
 \begin{aligned}
 t'&=\max\{c,y_*/\sqrt{1+A_0c/\lambda_*}\},\quad
 v'=A_0t'/(\lambda_*+A_0c),\quad x'=(t'+v'c)/(1+v'),\\
 p'&=\min\{A_0(2x'-c),\,\eta\chi\zeta(2-\zeta)/c\},\\
 D_*&=p'\left(\frac{2y_*}{1+\sqrt{1+p'/\lambda_*}}-c\right)
                                               -A_0(x'-c)^2 .
 \end{aligned}
\]
The profile checks give $0<D_*/c<\lambda_*(1-y_*)^2/4$.
Choose $z$ by $A_0z(z-c)=D_*$ on $z>c$. Then $z\le y_*$ since
\[
 D_*\le p'(y_*-c)-A_0(x'-c)^2
       \le A_0y_*(y_*-c)-A_0(x'-y_*)^2 .
\]
Thus $G=D_*/z\le D_*/c$. We have, for $c\le y<1$,
\begin{equation}\label{eq:intercept}
        \chi(1-y)u(y)-J_z(y)\le L_*(y)-D_* .
\end{equation}
Up to $z$ use the two inequalities
\[
 A_0 y(y-c)\ge p'(y-c)-A_0(x'-c)^2,\qquad
 \lambda_*(y-y_*)^2/y+p'y\ge\frac{2p'y_*}{1+\sqrt{1+p'/\lambda_*}},
\]
obtained by a square and the arithmetic-geometric mean inequality.
Above $z$ the first term of \eqref{eq:retain} already covers $D_*$.
For $y>a_R$ the tangent error pays $4G(1-e_R(y))$, since for
$x=e_R(y)$
\[
 \left(\frac{y-y_*}{1-y_*}\right)^2-(1-x)
       =(1-27x^2/32)^2-(1-x)=x(1-9x/8)^2(1+9x/16)\ge0 .
\]

Write $A_*=f_*e c_-^3$, $A_h=f_*e h^3$ and
$\delta_*=\eta\chi(1-2\zeta)-\lambda_*h+D_*$. Put $D(y)$ equal to
the maximum of the affine function $A_*+\lambda_*(y-h)-\delta_*$
and the convex function below.
\[
 H_m(y)=\begin{cases}
              A_*\omega(y),&y\le c,\\
              A_*\big(1+(1+\gamma_m)(y-c)/(c-c_-)\big),&y>c.
         \end{cases}
\]
Here and below use only nonnegative inputs. The affine function is
at least $A_*$ at $c$ by \eqref{eq:intercept}. Its slope is
larger than that of the extension by the scalar checks, and
$\delta_*>A_*$, so $D(y)=0$ for $0\le y\le h$.
We conclude from \eqref{eq:intercept} and Section~\ref{sec:trace}
that
\begin{equation}\label{eq:majorant}
 \sum_{s,y}\left[A_*\omega(y)+\chi(1-y)u(y)-J_z(y)\right]
                 \le\sum_{s,r}D(r).
\end{equation}

\subsection{The radial comparison}\label{sec:radial-check}

For each radius put
\[
 N_*(r)=(k'+f_*)w_g(r)
       -f_*[B_{\rm cap}(r)-T_1\ha^3]-\mathcal Z(r) .
\]
The remaining comparison is
\begin{equation}\label{image}
   N_*(r)\ge D(r)+2G(r-2)_+,\qquad\text{strictly for }r>\ha .
\end{equation}
Both sides vanish up to $\ha$. Up to $h$ write
$T(r)=T_1+(1-\vartheta_A)s_*(r-\ha)$ and put
\[
 N_0(r)=(k'+f_*)\tau(r^2-\ha^2)
                  -f_*[T(r)r^3-T_1\ha^3].
\]
On $\ha<r\le h$ the quotient $N_0(r)/(r^2-\ha^2)$ decreases
because both $r+\ha^2/(r+\ha)$ and $r^3/(r+\ha)$ increase.
The scalar checks give
\[
 q^2\overline C=N_0(h)-B_0>0 .
\]
Since $(r^2-\ha^2)/(h^2-\ha^2)\ge((r-\ha)/(h-\ha))^2$,
this proves \eqref{image} through $h$. Above $h$ keep the deduction
$B_0$ even where \eqref{eq:pricey} or \eqref{eq:mix} is used.

For $r>h$ put $x=r-h$, $G_*(r)=\min(r^3,c_-^3)-h^3$ and
$N(r)=N_*(r)-f_*eG_*(r)$. Use $Z'(r)=0$ through $c$
and $Z'(r)=\mathcal Z(r)$ above $c$. Define
\[
 J_c=f_*(1-\vartheta_A),\qquad H_0=q^2\overline C+J_c\Delta h^3,\qquad
 P_0(r)=\kappa r^2(1-s_0r)_+[h-(1-p_*)r].
\]
The shift obeys $r^3L_0(r)=[P_0(r)]_+$.
For $h<r\le r_*$ we have
$N(r)\ge N_c(x)+H_0-J_c[P_0(r)]_+-Z'(r)$.
For $r>r_*$, $N(r)\ge N_a(x)-Z'(r)$. Expanding gives
\begin{align*}
 N_c(x)&=q n_0 x+n_1x^2-f_*(\wh+\kappa)x^3,\\
 n_0&=2(k'+f_*)\tau g-f_*(3\wh+\kappa)hg,\\
 n_1&=(k'+f_*)(\tau+\alpha)-f_*(3\wh+2\kappa)h,\\
 N_a(x)&=A_2x^2+B_1x+C_0,\\
 A_2&=(k'+f_*)(\tau+\alpha)-f_*(\wh+\kappa),\\
 B_1&=2(k'+f_*)\tau h-f_*[(2\wh+\kappa)h+M_*],\\
 C_0&=f_*m_*(1-h)+H_0 .
\end{align*}

Here are the scalar comparisons used below, all verified in
Appendix~\ref{app:tests}. Write $N_b(x)$ for \emph{either} of
$N_c(x)+H_0$ and $N_c(x)+H_0-J_cP_0(h+x)$,
and put $B_*(x)=\lambda_*x-\delta_*+A_h$ locally. Then
\begin{align}
 A_2&>0,\qquad 4A_2(C_0+\delta_*-A_h)>(\lambda_*-B_1)_+^2,
                         \label{eq:quadratic}\\
 2A_2(2-h)+B_1&>\lambda_*+2D_*/c.\label{eq:tail}
\end{align}
The comparisons on intervals are
\begin{align}
 N_b(x)&>B_*(x) &&(h\le r\le1),\label{eq:cubic}\\
 N_b(x)+A_*-A_h&>H_m(r) &&(c_-\le r\le c),\label{eq:line}\\
 N_b(x)+f_*e(r^3-h^3)&>A_*+\lambda_*x-\delta_* &&(h\le r\le c_-),\label{eq:lift}\\
 N_b(x)-Z'(r)&>B_*(x) &&(c\le r\le1),\label{eq:netcubic}\\
 N_a(x)-Z'(r)&>B_*(x) &&(c\le r\le2).\label{eq:netquadratic}
\end{align}

\lead{Below the image cutoff}
For $h<r\le c_-$ put $b'=c_--h$ and let $P_i(x)$, $i=0,1$,
be the two expressions for $N_b(x)+f_*e[(h+x)^3-h^3]$, in
the order just stated. On this interval $1-s_0r>0$, so both
are polynomials. On this interval $N_*(r)$ is their minimum.
Both are positive at $x=b'$ by \eqref{eq:line}. Write
\[
 P_i(x)=q^2c_i'+q l_i x+x^2Q_i(x).
\]
Their coefficients are
\[
\begin{aligned}
 c'_0&=\overline C+J_c\Delta q g^3,\qquad c'_1=\overline C,\\
 l_0&=n_0+3f_*e h g,\qquad E=J_c\kappa,\\
 l_1&=l_0-Ehg[(3-4s_0h)p_*-(1-s_0h)],\\
 Q_0(x)&=n_1+3f_*e h-f_*(\wh+\kappa-e)x,\\
 Q_1(x)&=Q_0(x)-Eh[(3-6s_0h)p_*-(2-3s_0h)]\\
       &\qquad+E[(1-p_*)(1-4s_0h)+s_0h]x-Es_0(1-p_*)x^2.
\end{aligned}
\]
Both $Q_i$ decrease for $x\ge0$. Indeed the bracket in the extra
linear term of $Q_1$ is at most $1-3s_0h$ if $s_0h\le1/4$ and at
most $s_0h<1$ otherwise. Also $E<f_*\kappa$ and $\wh>e$.
We use the two checks
\begin{equation}\label{eq:linear}
                    \max\{l_i,4c'_i Q_i(b')-l_i^2\}>0.
\end{equation}
If $l_i>0$, then $P_i(x)\ge(x/b')^2P_i(b')>0$ for $0<x\le b'$.
Otherwise the quadratic $q^2c_i'+q l_i x+x^2Q_i(b')$ is positive
by its discriminant and bounds $P_i$ from below.
Hence $N_*(r)>0=H_m(r)$ there, and \eqref{eq:lift} covers the
affine part of $D$. For $c_-\le r\le c$ use
$f_*eG_*(r)=A_*-A_h$ in \eqref{eq:line} and \eqref{eq:cubic}.
For $r\ge c$ the affine part dominates. Use \eqref{eq:netcubic}
through $r_*$ and \eqref{eq:netquadratic} from $r_*$ through $2$.
Above $2$ the cost $\mathcal Z$ is constant. The positive leading
coefficient in \eqref{eq:quadratic} and the derivative condition
\eqref{eq:tail} pay for $2G(r-2)$, since $G\le D_*/c$.
This proves \eqref{image}.

At least one eigenvalue exceeds $\ha$, since otherwise
$Y_s\preceq\ha I\prec cI$ for both signs and $L=0$, contradicting
\eqref{station}. Combining \eqref{amap}, \eqref{eq:loss},
\eqref{eq:majorant}, \eqref{image} and \eqref{eq:second-bound}
therefore gives
\[
 f_*\mathcal C+\mathcal Y<
     (k+f_*p_V)\lu+(k'+f_*)\Lg+2nf_*T_1\ha^3-b_0'\chi Z .
\]
Since $2nT_1\ha^3=LR_0$ and $L=dt$, this reads
\begin{equation}\label{combined}
     \boxed{f_*\mathcal C+\mathcal Y<t j_0-b_0'\chi Z .}
\end{equation}
For $t=m$ this contradicts \eqref{eq:need}, as required in
Lemma~\ref{lem:motion}. We next treat $t>m$.

\section{Changing the scale}\label{sec:scale}

We finish the proof of Lemma~\ref{lem:motion}.
Throughout this section $z$ and hence $X$ are fixed.

\lead{Deleting a free index}
Fix $i\in\I$ and write $\I'=\I\setminus\{i\}$. At a minimizing pair for $V_t(z,\I)$ take the Schur complement $Q'$ of the pivot $Q_{ii}$. Extending it by zero to the old space gives
\[
 Q-\widehat Q'=(Qe_i)(Qe_i)^\top/Q_{ii}\succeq0 .
\]
Here $0\prec Q'\preceq I$ and $(Q')^{-1}$ is the principal submatrix
of $Q^{-1}$ on $\I'$. Thus the decrease in $\fq$ is exactly
\[
 \lambda^2(1-\delta z_i^2)\big((Q^{-1})_{ii}-1\big)\ge0 .
\]
Both images decrease in semidefinite order, so their ordered
eigenvalues decrease. By monotonicity of $f$ the two image penalties
cannot increase. Hence $V_t(z,\I')\le V_t(z,\I)$.

If $|z_i|=1$, then \eqref{eq:objective} is unchanged. This proves
the deletion assertion.

\subsection{The derivative of the width}
Keep $z,\I$ fixed and let $m<t\le n$. Primes now denote
derivatives with respect to $q$ at fixed $b,Q$. Put
\[
 \beta=S/A=1-qA'/A,\qquad \xi=q/\beta .
\]
Since $t=nq^2$, $R_s$ scales as $qA$ and $\Phi$ as $q^{-2}$.
Together with $\sigma'=-\mu S$, this gives
\[
 \begin{aligned}
 qR_s'&=(2-\beta)R_s,\quad qY_s'=-\beta Y_s,\quad
 \mu_\alpha=\mu/B+\sigma B'/(SB^2),\\
 q\ha'&=(2-\beta)\ha+\mu\beta\ha^2,\quad
 qh'=(2-\beta)h+\mu_\alpha\beta h^2 .
 \end{aligned}
\]
Differentiating the prefactor in \eqref{value} yields
\begin{equation}\label{deriv}
 \mathcal P_t'=-\frac{a_0 S}{d\sqrt n\,q^2}(F-\xi F').
\end{equation}
For fixed $z,Q$, only the factor $\lambda^2$ varies in the
inverse metric penalty. By Appendix~\ref{app:tests},
\[
 \fq-\xi\fq'=(1-2\xi\lambda'/\lambda)\fq\le\fq .
\]
The other terms depend on moving spectra.

\lead{The image penalty}
Put $b_f=(\eta-\xi\eta')c-\xi\eta c'$ and set $\bar f(y)=0$ for
$y\le c$. For $y>c$ set
\[
 \bar f(y)=b_f\log(c/y)+(\eta-\xi\eta'-b_f)\log\frac{1-c}{1-y} .
\]
Differentiating $f_c$ first at fixed $y$ gives
$\partial_q f_c=(\eta'/\eta)f_c+\eta c'\log[c(1-y)/(y(1-c))]$
on the active interval. Including the motion of $Y_s$ gives
\[
 \ff-\xi\ff'=P+\bar F_f,\qquad \bar F_f=\sum_s\tr\bar f(Y_s).
\]

\lead{The two inverse terms}

Write
\[
 G_\tau=(r-\ha)_+^2/r,\quad G_\alpha=d_h(r),\quad
 G=\tau G_\tau+\alpha G_\alpha=g_h(1/r) .
\]
With the weights fixed, $G_\tau$ and $G_\alpha$ are homogeneous
of degree one in $r$ and their respective cutoff. Hence, with
$d_\tau=(2A'\tau+A\tau')/S$ and $d_\alpha=(2A'\alpha+A\alpha')/S$,
\[
 \fg-\xi\fg'
 =-\sum_{s,r}\big[q d_\tau G_\tau+q d_\alpha G_\alpha
        +\mu\ha^2\tau\partial_{\ha}G_\tau
        +\mu_\alpha h^2\alpha\partial_hG_\alpha\big].
\]
Indeed the joint dilation contributes
$1-(2-\beta)/\beta=-2qA'/S$. The remaining changes in the two
cutoffs give the last two terms, with
$\partial_{\ha}G_\tau=-2(1-\ha/r)$ for $r>\ha$ and
$\partial_h G_\alpha=-2(\log(r/h)+h/r-1)$ for $r>h$.
These derivatives vanish below the corresponding cutoffs.
By \eqref{eq:payment} and \eqref{deriv}, if the left derivative
of $\mathcal J_0$ is negative, then
\begin{equation}\label{eq:scale-fails}
                    F-\xi F'>K_*L .
\end{equation}
This implication uses $L=dnq^2$, $S>0$ and the left values of the
schedule at each knot. Write $B_g(r)$ for the contribution per
eigenvalue to $\fg-\xi\fg'$. Introduce
\begin{equation}\label{eq:psi}
 \psi(r)=K w_g(r)+q d_\tau G_\tau+q d_\alpha G_\alpha+
  \mu\ha^2\tau\partial_{\ha}G_\tau+
  \mu_\alpha h^2\alpha\partial_hG_\alpha .
\end{equation}
Thus $\psi=K w_g-B_g$.

\subsection{The derivative alone outside the reduced intervals}

We show at all minimizing pairs that
\begin{equation}\label{target}
               F-\xi F'\le (K+a_+)L .
\end{equation}
The function $\psi$ vanishes up to $\ha$ and has right derivative
$2\tau\ha(K-\mu)$ there. This can be negative. For $\ha<r<h$,
\[
 \tfrac12\psi''(r)=K\tau+(\ha/r)^3(d_\tau/\ga+2\mu\tau)>0
\]
by checking the two endpoints of the affine expression in
$(\ha/r)^3$ on $[0,1]$. The first derivatives agree across $h$.
For $r>h$ put $v=h/r$. Then
\begin{equation}\label{eq:convex}
\begin{aligned}
 \tfrac12\psi''(r)
 &=K(\tau+\alpha)+(v/B)^3(d_\tau/\ga+2\mu\tau)\\
 &\qquad+v^2[d_\alpha(1-v)/g+\mu_\alpha\alpha(1-2v)]>0 .
\end{aligned}
\end{equation}
For $\ha\le r\le h$ put $x=r/\ha-1$. Direct substitution gives
\[
 \psi(r)=\frac{\ha^2 x}{1+x}
 \left[\tau K x^2+(3\tau K+d_\tau/\ga)x+2\tau(K-\mu)\right].
\]
The scalar tests give $\psi'(h)>0$ and
$\psi(r)\ge-\epsilon_0$ on this middle interval with
$\epsilon_0=q^2d\,a_+(q)/2$. Hence a minimum on $[\ha,\infty)$
occurs at $r_m\in[\ha,h]$. The function
\[
        P_+(r)=\psi(\max\{r,r_m\})+\epsilon_0
\]
is convex, nonnegative and nondecreasing on $[0,\infty)$,
with $P_+(r)\le\psi(r)+\epsilon_0$. For $c\le y<1$ the checks give
\begin{equation}\label{sc}
 P_+'(y)=\psi'(y)\ge(1-Ky)u(y),\qquad
 P_+(y)\ge \bar f(y)+y(1-Ky)u(y).
\end{equation}

\lead{Spectral weights}
For either sign use an eigenbasis of $Q$ as in \eqref{diag}.
For a unit eigenvector $v$ of $Y$ with eigenvalue $y$ and an
orthonormal eigenbasis $w_j$ of $R$, write
$a_{ij}=|\langle v,\widetilde B_iw_j\rangle|^2$.
Abbreviate $a_{ij},p_i,r_j$ by $a,p,r$ in sums over $i,j$. Put
\[
 x=\sum ar,\quad y=\sum apr,\quad E=\sum apr^2,\quad H_v=\sum ap(1-p)r .
\]
The weights $a$ sum to at most $m/t$ for each fixed $v$ and also for
each fixed $j$ after summing over $v,i$. By \eqref{diag},
$\sum_{s,y}u(y)H_v\ge\fq$, while $\sum_{s,y}u(y)E=\lu$.

For later use, let $\alpha_0\in[m/t,1]$. For $y>0$ put
$T_0=y/\alpha_0$ and $T_y=\min(E/y,x/\alpha_0)\ge T_0$.
Indeed $E\ge y^2/\alpha_0$ and $x\ge y$. Then
\begin{equation}\label{eq:moment-row}
 H_v\le y(1-T_0/T_y),\qquad
 \sum ap(r-1)_+^2\le E-\nu(y),\qquad
 \nu(y)=\frac{y^2-(y-\alpha_0)_+^2}{\alpha_0}.
\end{equation}
The first bound follows from Cauchy--Schwarz and H\"older,
\[
 \sum ap^2r\ge y^2/x,\qquad
 y^3\le\left(\sum a\right)\left(\sum ap^2r\right)E .
\]
For the other apply Jensen to $r^2-(r-1)_+^2$ with weights $ap$,
inserting mass at zero up to $\alpha_0$. Use $T_y=0$ at zero.
For every convex nondecreasing $P$ with $P(0)=0$ we also have
\begin{equation}\label{eq:row-jensen}
                     \sum_y P(T_y)\le\sum_r P(r).
\end{equation}
Indeed $T_y\le x/\alpha_0$ so Jensen applies with weights $a/\alpha_0$
and the column sums are at most one. Subtracting $P(0)$ proves
the same comparison when $P(0)\ne0$, since the dimensions agree.

Use $\alpha_0=1$. For $y>c$, $H_v\le T_y-y$ and $E\ge yT_y$ give
\[
 \begin{aligned}
 u(y)H_v&\le Ku(y)(E-y^2)+(1-Ky)_+u(y)(T_y-y)\\
        &\le Ku(y)(E-y^2)+P_+(T_y)-P_+(y) .
 \end{aligned}
\]
The second inequality follows by convexity and \eqref{sc}. Therefore
$u(y)(H_v+y)+\bar f(y)\le Ku(y)E+P_+(T_y)$, also true for $y\le c$.
Sum over both signs using \eqref{eq:row-jensen} and
$2n\epsilon_0=a_+L$ to get
\[
  \fq+P+\bar F_f\le K\lu+\sum_{s,r}\psi(r)+a_+L .
\]
Together with $\fq-\xi\fq'\le\fq$ this proves \eqref{target}.
Thus \eqref{eq:scale-fails} is impossible off the intervals on which
$\varepsilon_0$ is positive.

\subsection{The joint comparison on a reduced interval}\label{sec:delay}

Fix the left interval of the scale schedule at $q$. Write
$b'=1-m/t>0$ and
$G_0=mj_0-f_*\mathcal C-\mathcal Y$. If the two alternatives of
Lemma~\ref{lem:motion} both fail, then $G_0\le0$ by \eqref{eq:need}
and $K_*L-F+\xi F'<0$ by \eqref{eq:scale-fails}. We will combine
these inequalities before bounding the spectral terms.

Each reduced interval has four rows of data in Appendix~\ref{app:bands}.
Choose one with $b'\in[b_l,B_l]$ and use the spectral weights above
with $\alpha_0=1-b_l$. For this paragraph and the next two let
$B'=B_l<1$, which describes the first three rows. They give
$\Lambda_l,z_l>0$ and $\sigma_l\ge0$. Take
\[
 \begin{aligned}
   k_1&=\chi/4-z_l B'>0,\\
   c_1&=\max\left\{\chi+z_l B'\frac{(h+.014)^2}{1-h-.014},
                    \frac{A_V(h)-k_1h^2}{1-h}+.00005\right\},\\
   g_1&=c_1(c_1/4-k_1)/k_1,\quad
   s_1(r)=c_1(1-r)+k_1r^2+g_1(r-1)_+^2.
 \end{aligned}
\]
The slope $s_1$ is nonnegative. Above one it is
$(g_1+k_1)(r-1-2k_1/(c_1-2k_1))^2$. Through $h$ it is at least
$\chi(1-r/2)^2$ by monotonicity of $r^2/(1-r)$, so the same
costs as before apply. For $h<r\le2$ use any of the valid row
costs of Section~\ref{sec:slope} at $s_1(r)$. For $r>2$ use the
zero-slope cost. Write $Z_1(r)$ for the cost chosen in this way.

\lead{A second estimate for the same maps}
We may use $c_1\ge\chi$ on $V_B-V$. For $V$ use the new slope
and \eqref{eq:moment-row}. Since its diagonal entry at radius $r$
sums weights $ap u(y)$ over $i,y$, we obtain
\begin{equation}\label{eq:second-again}
 \mathcal Y\le\sum_{s,r}Z_1(r)+
 \sum_{s,y}u(y)\big[c_1(1-b'-y)+(k_1+g_1)E-g_1\nu(y)\big] .
\end{equation}
For the first map use \eqref{amap} and \eqref{eq:loss} with $z=y_*$.
Thus $G=A_0(y_*-c)$ and $J=J_{y_*}$ in \eqref{eq:retain}. Let
$D_r=w_g(r)-B_{\rm cap}(r)+T_1\ha^3$. We get
\begin{equation}\label{eq:first-again}
\begin{aligned}
 f_*\mathcal C\le{}&
     (j_0/d-k)\lu+(j_0/d-k')\Lg
     -f_*\sum_{s,r}D_r\\
 & +\sum_{s,y}(A_*\omega(y)-J(y))+\sum_{s,r}2G(r-2)_+ .
\end{aligned}
\end{equation}
This uses $f_*(p_V+R_0)=j_0/d-k$ and
$f_*(1+R_0)=j_0/d-k'$.

\lead{Combining the tests}
Set $U_0=B'\Lambda_l$. The quantity
\begin{equation}\label{eq:joint}
       (B'/b')G_0+U_0(K_*L-F+\xi F')-10^{-5}B'L
\end{equation}
must be negative. Bound the first copy of $G_0$ by
\eqref{eq:second-again} and \eqref{eq:first-again}.
For the remaining multiplier $B'/b'-1$ use \eqref{combined}, i.e.
$G_0\ge-b'j_0L/d+b'\chi Z$. The two contributions to the
coefficient of $Z$ total $b'c_1+(B'-b')\chi\ge B'\chi$.
For the scale part use
\[
 F-\xi F'\le
 \sum_{s,r} B_g(r)+\sum_{s,y}[\bar f(y)+(y+l_1H_v)u(y)],
                 \quad l_1=(1-2\xi\lambda'/\lambda)_+ .
\]
Add $2n\sigma_l'-2\sigma_l'L/(dq^2)=0$ where
$\sigma_l'=\sigma_l+U_0dq^2a_+/2$. This cancels the contribution
$U_0 a_+$ in $U_0 K_*$. Define
\[
 \begin{aligned}
 P_0&=U_0(K-\varepsilon_0)-2\sigma_l/(dq^2)-B'(j_0/d+10^{-5}),\\
 K_L&=P_0+k-k_1-g_1,\qquad K_g=P_0+k',\\
 N(r)&=K_g w_g(r)+f_*D_r-U_0 B_g(r)-Z_1(r)-2G(r-2)_++\sigma_l'.
 \end{aligned}
\]
Use $K_L>0$ from the scalar tests, $E\ge yT_y$ and
\eqref{eq:moment-row}. Collecting terms gives the lower bound
\begin{equation}\label{eq:dual}
\begin{aligned}
 &\sum_{s,r}N(r)-\sum_{s,y}\mathcal I(y,T_y),\\
 \mathcal I(y,T)={}&A_*\omega(y)-J(y)+U_0\bar f(y)
          +[c_1(1-y)-B'\chi-g_1\nu(y)]u(y)\\
 &+[U_0(1+l_1(1-T_0/T))-K_LT]yu(y).
\end{aligned}
\end{equation}
The last line is zero at $y=0$.

\lead{The last row}
For $B_l=1$ use only $K_*L-F+\xi F'$. The lower bound
\eqref{eq:dual} is unchanged when we put
\[
 U_0=1,\qquad K_L=K_g=K-\varepsilon_0-2\sigma_l/(dq^2),\qquad
 N(r)=K_g w_g(r)-B_g(r)+\sigma_l' .
\]
Omit $A_*,J,c_1,B'\chi,g_1$ in $\mathcal I$. This row uses no
assumption about the coefficient curvature.

\lead{The scalar certificate}
For each row the exact check in Appendix~\ref{app:bands} gives a
convex nondecreasing function $\Psi$ with $\Psi(0)=0$ and
\begin{equation}\label{eq:dual-check}
       \Psi(r)\le N(r)\quad(r\ge0),\qquad
       \mathcal I(y,T)\le\Psi(T)\quad(0\le y<1,\ T\ge T_0).
\end{equation}
The whole expression in \eqref{eq:dual} is therefore nonnegative
by \eqref{eq:row-jensen}. This contradicts the proposed negative
quantity and proves the alternative. At $m=9$ and $t>9$, failure
of the scale test alone forces $q\ge.30$ by \eqref{target}. Then
$b'>.9$, in the last row of every interval, which gives the same
contradiction even on a face. This completes the proof of
Lemma~\ref{lem:motion}.\hfill$\square$

\section{A starting point on a sphere}\label{sec:sphere}

We prove Lemma~\ref{lem:initial}, with a construction also valid for
Theorem~\ref{thm:long}. In this section $n\ge3\,000\,000$.
Allow a fractional vector $z^0\in[-1,1]^n$ and set
\[
                 X(z)=\sum_i (z_i-z^0_i) A_i .
\]
The ordinary problem has $z^0=0$. If $\|z^0\|_2^2\ge .01n$, begin
at $z^0$ itself. The zero-matrix trial with $Q=I$ and $b=1.644296928\,a_0\sqrt n$ costs at most
$1.913382987804\,a_0\sqrt n$. At $q=1$ the reward is
$p\|z^0\|^2/\sqrt n$ with $p=W(1)/(2a_0)>1.98$. Thus the net cost is below
$2.296468875943\sqrt n$.

Otherwise set $\delta_0=.02812664$, $D_0=\delta_0 n-\|z^0\|^2$ and use
\[
     z=z^0+u,\qquad u\perp z^0,\quad \|u\|^2=D_0,\qquad
     Z=\frac{\sum_i u_i A_i}{\sqrt{D_0}}.
\]
An initial feasible $u$ is easy to find. Starting from $u=0$,
move orthogonally to $z^0$ on the unfixed coordinates until either
the target radius is reached or another coordinate of $z$ reaches
a face. The straight segment hits the radius by a quadratic equation
if its endpoint lies outside. While at least two coordinates are
unfixed there is a nonzero direction. With all but one fixed,
$\|z\|^2\ge n-1>\delta_0 n$, so we must reach the radius.

We seek one vector with
\begin{equation}\label{eq:joint-start}
          \|Z\|_{\op}<C_a=4.925,\qquad
       T=\frac1n\tr G(Z/C_a)\le M=.0273450190 .
\end{equation}
Here $G$ has powers $2,4,\ldots,16$ with respective coefficients
\[
 \begin{array}{rrrr}
 .5953940562&.1426602919&.2343754061&.4019210004\\
 .6148585414&1.0614515982&.3760567154&3.3726460599 .
 \end{array}
\]
The advantage of the sphere is that its acceleration gives a
term of the correct sign for both tests.

\subsection{A fixed-scale width}

Use the following parameters only for the starting construction.
\[
 \begin{gathered}
 \mu_a=.822,\quad c=.21,\quad h=\ha=.1586,\quad\tau=22.1,
      \quad\nu=.279,\quad\Lambda=.2945,\quad\gamma=.906,\\
 \alpha=0,\qquad\eta=\nu\tau,\quad\lambda_1=\Lambda\tau,\qquad
 \omega_1=1-c+\nu/2,\quad\ell=2/(1-c).
 \end{gathered}
\]
Include all $n$ matrices $B_i=A_i/\sqrt n$ and use $J,\Phi$ as
in Section~\ref{sec:potential}. For $x>\|Z\|_{\op}/\mu_a$ put
$R_\pm=(xI\mp Z/\mu_a)^{-1}$ and $Y_\pm=\Phi(R_\pm)\prec I$.
Take
\begin{equation}\label{eq:aux}
 \mathscr V=x+\frac1n
 \left[\lambda_1\tr(Q^{-1}-I)+
       \sum_{\pm}\tr(g_h(R_\pm^{-1})+f(Y_\pm))\right].
\end{equation}
\lead{Consequences of minimization}
Given $z$, minimize \eqref{eq:aux} over the admissible $x,Q$.
By Section~\ref{sec:first},
\[
 \Lg+\lu=n,\quad \Lg=\tau\sum_{\pm}\tr(R_\pm^2-h^2I)_+,\qquad
 G_B^{\rm tot}:=\sum_{\pm}G_B(R_\pm,U_\pm)\preceq\lambda_1Q^{-2}.
\]
In an eigenbasis of $Q$, with eigenvalues $p_i$, the diagonal
entries of $G_B^{\rm tot}$ equal $\lambda_1/p_i^2$ whenever $p_i<1$,
because both signs of an infinitesimal variation along that eigenline
are feasible.

\lead{Curvature bounds}
We need a simpler pair of maps than in Section~\ref{sec:curvature}.
Suppress one sign and put $M=\tau\omega_1 I+V$. With $D_v$ as
before, define
\[
 \A_\pm v=M^{1/2}R D_v R^{1/2},\qquad
 \B_\pm L=\frac{U^{1/2}\Phi(M^{-1/2}L R^{1/2})U^{1/2}}
                         {\sqrt{\eta(1-c)}} ,
\]
using all real matrices with the Frobenius norm as the intermediate
space. Form $\A,\B$ by stacking and block diagonal summation as in
\eqref{eq:maps}. Along the displacement $z+\xi Jv$ at fixed $x,Q$,
the touching upper bound from \eqref{pair} and \eqref{projection}
has second derivative at most
\begin{equation}\label{eq:auxcurv}
 \frac{\ell\|\A v\|_F^2+\|\B\A v\|_F^2}{\mu_a^2D_0}.
\end{equation}
Indeed we may replace $\omega(Y)$ by $I$, then use
$\Phi(I)\preceq I$. The coefficient of $I$ in $M$ is
$(1-c)\tau+\eta/2$, and the term involving $V$ has coefficient one.

The factor $1/(\mu_a^2D_0)$ includes the $1/n$ in
\eqref{eq:aux} and the square of $\sqrt{n/D_0}/\mu_a$ from the
displacement. We will use
\begin{equation}\label{eq:auxtwo}
 \|\A\|_{\HS}^2=\sum_\pm\tr(RMR Y),\qquad
 \tr(I-Q)+\|\B\|_{\HS}^2/\ell\le\gamma n/\tau .
\end{equation}
The first identity follows by summing over the standard basis.

\lead{A joint loss bound}
Expanding on matrix units gives
\[
 \eta(1-c)\|\B_\pm\|_{\HS}^2=
       \tr\big[G_C(M^{-1},U)G_C(R,U)\big].
\]
By $G_C(R,U)\preceq JG_B^{\rm tot}J\preceq\lambda_1Q^{-1}$
and $JQ^{-1}J=I$, this is at most
$\lambda_1\tr(M^{-1}\sum_i B_iUB_i)\le
\lambda_1\tr U/(\tau\omega_1)$. Hence
\[
 \frac{\|\B\|_{\HS}^2}{\ell}\le
          \frac{\lambda_1}{2\eta\tau\omega_1}\sum_{\pm}\tr U .
\]
To combine this loss with $\tr(I-Q)$, work in the eigenbasis
of $Q$. For each eigenpair $(y,v_y)$ of $Y$ and eigenpair
$(r_j,v_j)$ of $R$ give $(p,r)=(p_i,r_j)$ mass
$|\langle v_y,\widetilde B_i v_j\rangle|^2$, and put any missing mass
at $(0,0)$. The transformed matrices are those of
Section~\ref{sec:first}. Write $\mathbb E_y$ for this expectation.
The row and column bounds of Section~\ref{sec:trace} hold with
$\widetilde B_i$ in place of $C_i$. Thus
\[
 \mathbb E_y[pr]=y,\quad
 \lu=\sum_{\pm,y}u(y)\mathbb E_y[pr^2],\quad
 \Lg\ge\tau\sum_{\pm,y}\mathbb E_y[(r^2-h^2)_+].
\]
Using the diagonal equality at $p_i<1$, we obtain
\[
 \tr(I-Q)=\frac1{\lambda_1}\sum_{\pm,y}u(y)
                         \mathbb E_y[p^2(1-p)r] .
\]
Indeed each diagonal equality is multiplied by $p_i^2(1-p_i)$,
so the missing cases $p_i=1$ contribute zero on both sides.

It suffices to prove for $y>c$, with $w=u(y)/\tau=\nu(y-c)/(y(1-y))$,
\begin{equation}\label{eq:auxloss}
 \frac w\Lambda\mathbb E_y[p^2(1-p)r]+\frac{\Lambda w}{2\nu\omega_1}
 \le\gamma\mathbb E_y[(r^2-h^2)_++wpr^2].
\end{equation}
A supporting line gives a short proof for arbitrary mixtures. Put
\[
 \rho=y(1-y),\quad v=\nu(y-c),\quad s=2\gamma(\rho+v)y,\quad
 a=\gamma h^2\rho+\frac{\Lambda v}{2\nu\omega_1}.
\]
The only polynomial test needed here is
\begin{equation}\label{eq:auxpoly}
    4\gamma(\rho+vp)(sy-a)
    \ \ge\ p^2\big[s+(v/\Lambda)p(1-p)\big]^2
\end{equation}
on $c\le y\le1$, $1/2\le p\le1$. See Appendix~\ref{app:tests}.
The right side is the square of the linear coefficient in the
following quadratic comparison. Completing the square gives
\[
 \gamma(\rho+vp)r^2 \ge
   (v/\Lambda)p^2(1-p)r+a+s(pr-y).
\]
For $0\le p<1/2$, apply this with $(1/2,2pr)$ in place of $(p,r)$.
The product $pr$ stays fixed, the left side can only decrease
and the first term on the right can only increase.
Take expectations, use $\mathbb E_y[pr]=y$, divide by $\rho$
and move $\gamma h^2$ to the left. Replacing $r^2-h^2$ by its
positive part yields \eqref{eq:auxloss}.
Summing and using $\Lg+\lu=n$
gives the second assertion in \eqref{eq:auxtwo}.

\subsection{Tangent directions for both tests}\label{sec:angular}

At the current point restrict the tangent directions $w$ by
\[
    w\perp z^0,\qquad w\perp u,\qquad
    \mathrm dT[w]=0,\qquad \mathrm d\mathscr V[w]=0 .
\]
For the last equation use the derivative at the computed inner
pair. Also require $w_i=0$ wherever $|z_i|\ge.99$. This excludes a
fraction $f\le\delta_0/.99^2<.03113$. The update is
\[
       u(s)=\sqrt{D_0}\,\frac{u+sw}{\|u+sw\|}.
\]
For unit $w$ and $0\le s\le .005$ it stays in the cube. On an
excluded coordinate the new value of $z_i$ lies between $z_i^0$
and $z_i$. On every other coordinate it is a convex combination
of $z_i^0$ and $z_i+sw_i$. The acceleration at zero is
$-\|w\|^2u/D_0$ for an arbitrary tangent vector.

Work first at the exact inner minimum. The argument tolerates any
choice of the last linear equation. In the subspace of $v$ such
that $Jv$ satisfies the restrictions, choose an orthonormal basis
$v_i$ diagonalizing the restriction of $\A^*\A$. Put
\[
 b_i=\frac{\|\B\A v_i\|_F^2}{\ell\|\A v_i\|_F^2},\qquad
 w_i=\frac{Jv_i}{\sqrt{1+b_i}},
\]
with $b_i=0$ for a zero denominator. The nonzero normalized
$\A v_i$ are orthonormal, so $\sum b_i\le\|\B\|_{\HS}^2/\ell$.
The covariance $\sum w_iw_i^\top$ is bounded by the projection
onto the nonexcluded coordinates. Since
$\|Jv_i\|^2/(1+b_i)\ge1-\langle v_i,(I-Q)v_i\rangle-b_i$,
\eqref{eq:auxtwo} gives
\begin{equation}\label{eq:pf}
 L_w:=\sum_i\|w_i\|^2\ge np_f,\qquad
 p_f=1-f-.906/22.1-4/n.
\end{equation}
In particular $L_w\le n$ and
\[
 r_0-(1-f)/p_f>.00081,\qquad
 \ell/(\mu_a^2p_f)<\chi,\qquad r_0=1.045,\quad\chi=4.05 .
\]

\lead{The width test}
Write $w(r)=\tau(r^2-h^2)_+$. Differentiating in the radial
direction $Z$ and using $\Lg+\lu=n$ gives
\[
 \mathrm d_Z\mathscr V[Z]
 =x-\frac1n\left(\sum_{\pm,r}w(r)/r+\sum_{\pm,y}yu(y)\right).
\]
Indeed $R_\pm(\pm Z/\mu_a)R_\pm=xR_\pm^2-R_\pm$.
The arc with velocity $w_i$ contributes $-\|w_i\|^2/D_0$
times this derivative in addition to the straight-line variation.
In \eqref{eq:auxcurv} the factor $1+b_i$ cancels. Thus the
sum of upper second variations on the arcs is at most
\begin{equation}\label{eq:arc-width}
 \frac{L_w}{D_0}\left[-x+\frac1n\left(
 \sum_{\pm,r}\frac{w(r)}r+\sum_{\pm,y}yu(y)
   +\chi\sum_\pm\tr(RMR Y)\right)\right].
\end{equation}

Put $m_a=.605^2$, $B_a=1+\chi$ and
$B_2(r)=\min(r^2,m_a)r+(r^2-m_a)_+$. By
Section~\ref{sec:cap}, $\tr(R^2Y)\le\sum_r B_2(r)$,
and $Y\preceq I$ gives $\tr(RVR Y)\le\tr(RVR)$.
Since $\Phi(R^2)\succeq Y^2$, trace comparison gives
\[
 \sum_{\pm,y}y u(y)-\lu\le\eta\sum_{\pm,y}(y-c)_+
                     \le\eta\sum_{\pm,r}(r-c)_+ .
\]
It follows that the expression in square brackets in
\eqref{eq:arc-width} is bounded by
\[
 -x+B_a+\frac1n\sum_{\pm,r}W_a(r),\quad
 W_a(r)=w(r)(1/r-B_a)+\chi\tau\omega_1 B_2(r)+\eta(r-c)_+.
\]

Suppose $\|Z\|_{\op}\ge C_a$, so $x>x_a=C_a/\mu_a$. For
each eigenvalue $z'$ of $Z$ put $v=|z'|/\mu_a$ and $v_0=\min(v,x_a)$.
The two inverse slacks $x\mp v$ are at least $x_a\mp v_0$,
respectively. Let $S_a(t)=\sup_{s\ge t,\,s>0}W_a(1/s)$.
Subdividing $[0,x_a]$ into hundredths for $v_0$ and applying
the scalar test in Appendix~\ref{app:tests} gives
\[
 \mu_a\left(B_a+\max_{0\le j<100}
      \left[S_a((99-j)x_a/100)+S_a((100+j)x_a/100)\right]\right)
                  \le4.91421 .
\]
Thus the sum in \eqref{eq:arc-width} is at most
$(L_w/D_0)(4.91421/\mu_a-x)$, strictly negative with a uniform margin.

\lead{The trace test}
Write $H_a=Z/C_a$ and $N_w=\sum_i w_i B_i$ for a single vector
$w=(w_i)$. The trace formula and convexity of $G''$ give, along its arc,
\[
 T''\le\frac{\tr(G''(H_a)N_w^2)}{D_0 C_a^2}
       -\frac{\|w\|^2}{nD_0}\tr(H_aG'(H_a)).
\]
Indeed each divided difference of $G'$ is at most the average of
$G''$ at its two endpoints. For the family in \eqref{eq:pf},
$\sum_i N_{w_i}^2\preceq(1-f)I$ by testing the covariance inequality
on the vectors $B_jv$ for each fixed $v$.
The scalar test for $\ell_0=1.876126$ is
\[
 yG'(y)-r_0G''(y)/C_a^2>\ell_0(G(y)-M)\qquad(y\in\R).
\]
As $G''\ge 2(.5953940562)$, the sum of the trace variations is at most
\[
 -\frac{L_w}{D_0}\left(\ell_0(T-M)
          +\frac{.00081}{C_a^2}\,2(.5953940562)\right).
\]
For $T\ge M'=M-10^{-5}$ this is less than $-.000018n/D_0$.

\lead{Combining the two tests}
For $T_a=\tau\omega_1$ the sum of the upper variations of
$\mathscr V$ over the arcs is at most $20n/D_0$ at every point.
For this it suffices to bound $\sum\tr R^2$ by $n(2h^2+1/\tau)$,
the sum of $\tr(RVR)$ by $n$, and the negative part of the radial
derivative by $1/h$, using $y u(y)\le y^2u(y)/c$ and $h<c$. Indeed
\[
   \frac{2}{.822^2(1-c)}
          \big[T_a(2h^2+1/\tau)+1\big]+1/h<20 .
\]
Here the auxiliary objective is normalized with leading term $x$.

Use the single function
\[
                        \mathscr V+10^{16}(T-M')_+^3 .
\]
On the tangent subspace the extra upper second variation is exactly
$3\cdot10^{16}(T-M')_+^2$ times that of $T$. If $T\ge M$, its sum is
at most $-54n/D_0$. For $M'\le T<M$ it has nonpositive sum, and for
$T<M'$ it vanishes. Thus whenever either required test fails, the
combined upper form has a negative eigenvalue of inverse-polynomial
magnitude on the specified subspace. Here we use that the sum of
squared lengths of the family is at most $n$.
A minimum of this single function over the sphere in the cube
and the inner pairs exists by compactness of bounded sublevels.
A strictly negative upper second variation along a feasible arc
would contradict minimality. This proves \eqref{eq:joint-start}.
Section~\ref{sec:find-start} gives the constructive version.

\subsection{Returning to the main width}

Use the parameters of \eqref{value} at $q=1$ and put
\[
 \phi(y)=g_h(y)+f(1/y),\qquad
 x_*=1.684505,\qquad T_0=.684465,\qquad p=W(1)/(2a_0).
\]
Here $y>1$. We have $C_a\sqrt{\delta_0}/a_0\le T_0<x_*-1$.
The last scalar comparison for the initial point is
\begin{equation}\label{eq:envelope}
 \phi(x_*+T_0 v)+\phi(x_*-T_0 v)-2\phi(x_*)\le a_0d G(v)
                       \qquad (0\le v\le1).
\end{equation}
Take $Q=I$ and $b=a_0 x_*\sqrt n$. All the image constraints
hold since $T_s\succ I$ and hence $R_s\prec I$. By Section~\ref{sec:trace},
$\tr f(Y)\le\tr f(R)$. Apply \eqref{eq:envelope} to each eigenvalue
$z'$ of $Z$ with $v=|z'|/C_a$. The actual perturbation is
$|z'|\sqrt{D_0/n}/a_0\le T_0v$, so we may apply the
bound at the actual perturbation and use that $G$ is increasing on
$[0,1]$. Since $\|z\|^2=\delta_0 n$,
\[
 \frac{V_n-\rc_n}{\sqrt n}\le
 a_0\left(x_*+\frac{2\phi(x_*)}d\right)+a_0^2 M-p\delta_0
 \le2.296468875943.
\]
The earlier zero-matrix trial uses the same formula with
$x_*$ replaced by $1.644296928$, no angular term and the actual
reward. Adding the integral estimate of Appendix~\ref{app:prices}
proves Lemma~\ref{lem:initial}.

\section{Rounding the last nine coefficients}\label{sec:end}

We prove Lemma~\ref{lem:end}. The radial penalty makes a second
nearly extremal eigenvalue expensive. We first quantify the resulting
gap and then use a one-dimensional choice of signs in the remaining
extremal direction.

\lead{Two spectral inequalities}
Let $M=X(z)$ for $m=t=9$, $V=V_9$, and let $R_1\ge R_2$ be the two
largest absolute eigenvalues of $M$, counted with multiplicity.
We claim, with $b=V-13.804$, that
\begin{equation}\label{eq:two-gaps}
               R_1\le b,\qquad (R_1+R_2)/2\le b-5.65 .
\end{equation}
Indeed $q_9=3/\sqrt n<.00094$. On $0<q\le.00094$ the parameters
satisfy
\[
 \begin{gathered}
 a\ge.9294,\quad \alpha\ge61.1,\quad h\le H_0=.00035,\\
 2.642\le W\le2.65,\quad S\ge.77,\quad
 .610\le\epsilon\le.618,\quad\rr\le.66.
 \end{gathered}
\]
Keeping only the $\alpha$ term in \eqref{value} at the minimizing
width $\beta$ gives
\[
 V\ge\beta+W_*\sum_{i,\pm}d_h(3a/(\beta\pm\lambda_i(M))),
                  \qquad W_*=\frac{a\alpha}{3d}\ge17.33.
\]
For $r>h$ split $\log(r/h)$ into the logarithms of
$.45/H_0,r/.45,H_0/h$. The first is at most $7.5$, since
$2.7^7(1+.5)>.45/H_0$. Use $\log x\le x-1$ for the others.
This gives $h\log(r/h)\le H_0(6.5+r/.45)$, and hence
$d_h(r)\ge .9984r-.0049$ since $h^2/r\le h$. The bound holds
also for $0<r\le h$. For $x>0$ and $j=1,2$, nonnegativity and
the arithmetic--geometric mean inequality give
\[
 \begin{aligned}
 x+jW_* d_h(3a/x)
 &\ge x+\frac{j(17.33)(.9984)(2.788)}x-j(17.33)(.0049)\\
 &\ge\begin{cases}13.804&j=1,\\19.46&j=2.\end{cases}
 \end{aligned}
\]
Use $x=\beta-R_1$ for the first bound and average the second at
$x=\beta-R_1,\beta-R_2$. This proves \eqref{eq:two-gaps}.

\lead{A batch of signs}
Choose a unit eigenvector $a'$ and a sign $s$ with $sMa'=R_1a'$.
Write $e=b-R_1$ and $L=b-11.3+e$. Then $sM\preceq LI$ on
$(a')^\perp$, and $-sM\preceq LI$ everywhere.
For a set $S'$ of $k$ free indices put
\[
 y_i=|z_i|,\qquad u=k-\sum_{i\in S'}y_i,\quad H'=2k-u,\qquad
 v=\sum_{i\in S'}(1-z_i^2)\le 2u .
\]
For $p>0$ assume
\[
                 11.3-2k+2p\ge2,\qquad v\le p(11.3+p-H').
\]
We can round $S'$ at cost at most $\min(p,u)$ above $b$.
If $u\le e+p$, nearest signs work. Otherwise
$t'=11.3+p-H'-e\ge2$ and $(e+p)t'\ge v$. For the latter,
the left side is concave in $e$ on $[0,u-p]$. At the left
endpoint use the second assumption and at the right use $2u\ge v$.

Starting from $B'=0$, at each update
$B'\gets B'+(\varepsilon_i-z_i)A_i$ choose the sign giving the smaller
value of
\[
          Q_*(B')=t's\langle a',B'a'\rangle+\|B'a'\|^2 ,
\]
preserving any already integral coefficient. Weighting the two new
scores by $(1\pm z_i)/2$ gives mean
$Q_*(B')+(1-z_i^2)\|A_i a'\|^2$ in terms of the old $B'$.
Thus at the end $Q_*(B')\le v$ and $\|B'\|_{\op}\le H'$.
For $x=ca'+y$, $y\perp a'$, bound the mixed term in
$s\langle x,B'x\rangle$ by $c^2\|B'a'\|^2/t'+t'\|y\|^2$. It follows that
\[
 s\langle x,(M+B')x\rangle\le
 (R_1+Q_*(B')/t')c^2+(L+H'+t')\|y\|^2\le(b+p)\|x\|^2 .
\]
The opposite sign costs at most $L+H'$ on unit vectors.

\lead{The reward and the remaining integral}
On $0\le t'\le.618$,
$\fc(t')\ge.9185$ and $\fc(.610)<.92$, by monotonicity and
substitution. The chord from zero to one and \eqref{eq:co} now
give $f_\epsilon(y)\le y\min(y,.92)$ on $[0,1]$. Hence
\[
 \rc_9\le .48\sum_{i\in\I}y_i\min(y_i,.92),\qquad
 \sqrt n\,C(q_9)\ge3(2.94) .
\]
For the first inequality use
$2.65(1+.66\cdot.92/2)/(6a_0)<.48$. For the second, the integrand
is at least $2.642(.9185)/a_0+.77a_0K>2.94$ over this interval.

\lead{Choosing the batch}
Sort $y_1\le\cdots\le y_9$ and put $w=y_6$.
If $w<.25$ take the first six with $p=1.37$. We have
$H'\le7.5$ and $v\le6$, so the batch assumptions hold.
Nearest signs for the others give total cost including reward
at most $1.37+6(.48)(.25)^2+3<4.62$ above $b$.

Otherwise take the first five with $p=.825$. The second batch
assumption follows by summing $1-y_i^2+py_i\le1+p^2/4$.
Writing $m'=\sum_{i\le5}y_i$, these five cost at most
$\min(p,5-m')+.48m'\min(w,.92)$ including reward.
Over $0\le m'\le5w$ the maximum is at $\min(5-p,5w)$.
Since $1-y+.48y^2$ decreases on $[0,1]$, rounding the other four
to nearest signs gives a total cost of at most
\[
 p+.48\min(5-p,5w)\min(w,.92)+4(1-w+.48w^2).
\]
This expression is convex on each piece. At the four endpoints
$.25,.835,.92,1$ the respective values are $4.095$, $4.497012$,
$4.613768$ and $4.58868$. Each is below $4.62$.
Thus the saving is greater than
$13.804+3(2.94)-4.62=18.004$, proving Lemma~\ref{lem:end}.
\hfill$\square$

\section{Computing the signs}\label{sec:algorithm}

For the first description use arithmetic, comparisons, square roots,
logarithms and spectral
decompositions of real symmetric matrices. A spectral decomposition
of order $N$ is charged polynomial cost in $N$. The algorithm is
deterministic. Its polynomial bounds are uniform in the real input
entries. Appendix~\ref{app:bits} implements the tests using rational
arithmetic, with the same discrepancy bound.

\lead{The point of the construction}
Only the width $b$ and the metric $Q$ have to be optimized to high
accuracy. With these held fixed, we either decrease the scale or
follow a direction of negative curvature in the coefficient cube.
We can take both steps with inverse-polynomial precision. The integrals
in the proof bound the answer and the number of steps. The algorithm
never evaluates them.

In the finite range use Section~\ref{sec:finite-alg}. We treat the
remaining dimensions below. All constants in the schedules and their
numbers of pieces are independent of $n$.

\subsection{The convex problem at fixed coefficients}\label{sec:inner}

Here a polynomial bound means $C n^C$ for an absolute constant $C$.
The estimates apply to the main width and to the auxiliary width used
for the initial assignment. A rescaling of the variables by fixed
powers of $n$ has no effect on these assertions.

Write $D=\diag(1-.999z_i^2)$ on the free set and use $D=I$ for the
initial assignment. In both cases $.001 I\preceq D\preceq I$.
The charge for the metric, omitting a positive prefactor, is
$\lambda^2\tr(D(Q^{-1}-I))$. Make the change of variable
\begin{equation}\label{eq:inner-root}
     Q=D^{1/2}J^2D^{1/2},\qquad J\succ0,\qquad J^2\preceq D^{-1}.
\end{equation}
Here $J$ is the square root in \eqref{eq:inner-root}. Elsewhere the
positive square root of $Q$ may equally be used to factor the covariance.
The constraint is convex, since $J\mapsto J^2$ is operator convex.
The metric term becomes $\lambda^2(\tr J^{-2}-\tr D)$.
It is strongly convex in the Frobenius norm with inverse-polynomial
modulus, since $J\preceq\sqrt{1000}\,I$ and $(x^{-2})''=6x^{-4}$.
To see this, subtract a sufficiently small positive multiple of $x^2$
and apply trace convexity.

For fixed $z,q$ each image is a sum of terms $C T^{-1}C$, with $C$
linear in $J$ and $T$ affine in $b$. The inequality $B\succeq CT^{-1}C$
is equivalent to positive semidefiniteness of the block matrix with
diagonal blocks $B,T$ and off-diagonal blocks $C$. Thus the image is
jointly convex in the semidefinite order. The constraint that its
spectrum lie below one is convex. The trace of its convex nondecreasing
penalty is convex, by eigenvalue monotonicity followed by trace
convexity. The radial part is convex in $b$ by its derivative formula.
The coefficient dependence of $D$ causes no difficulty, since $z$ is
fixed during this minimization.

\lead{Distance to the singularities}
At a minimizing pair, write $L=\sum\tr w_g(R)+\sum\tr(RVR)=dt$
with the normalization of the relevant width. The first term bounds
each $r^2$ by $h_\tau^2+dt/\tau$. The second bounds each $u(y)y^2$
by $dt$ since $Y^2\preceq\Phi(R^2)$. Thus $1-y$ is bounded below
by an inverse polynomial, using
$u(y)y^2=\eta y(y-c)/(1-y)$ for $y>c$ and considering separately
$y\le(1+c)/2$. The same argument applies in the auxiliary problem.
Taking $Q=I$ and choosing $b$ large enough to turn off both penalties
gives a polynomial upper bound on the value, since $\|X\|_{\op}\le 2n$
for the shifted cube and all positive cutoffs are at least inverse
polynomial on the scales used. Nonnegativity bounds $b$ and
$\tr J^{-2}$ polynomially.

\lead{Accuracy in the two variables}
If the value is within $\epsilon$ of its minimum, the error in $J$
is at most a polynomial times $\sqrt\epsilon$. The same estimate
holds for $b$ when $\epsilon$ is inverse-polynomially small.
At a minimizer either the radial contribution $L_g$ equals $dt$,
or some $y>c$ forces some $r>c$, so
$L_g\ge\tau(c^2-h_\tau^2)$. This is an inverse-polynomial lower
bound by the separation of the cutoffs in the parameter tests.
On an inverse-polynomial interval about the minimizing $b$ the
radial contribution remains at least half this large. Indeed its
derivative away from the finitely many joins is polynomially bounded
by the bound on $r$, and it is continuous. In this interval the second
derivative of the radial trace in $b$ is bounded below, away from the
joins, by $2(\min r)L_g/(a^2t)$, by differentiating the positive parts
in $w_g$. The bound extends to strong convexity across the joins by
continuity of the first derivative. Since $\min r$ is inverse
polynomial, the full objective has an inverse-polynomial modulus in
both variables there. A point outside the interval can be excluded
by intersecting its segment to the minimum with the nearer endpoint
and using convexity. This also proves uniqueness.

\lead{How to solve the convex problem}
Use the preceding bounds with a factor of two of slack to impose closed
spectral margins on $T$, $I-Y$ and $J$, and a polynomial upper bound on
$b$. Increase the upper bound on $b$ if necessary to include a ball
of inverse-polynomial radius about a point with $J=I/2$ and both
resolvents well below the cutoffs. The resulting convex body
contains the minimizer and lies in a polynomially bounded ball.
At a failed matrix inequality a violating eigenvector gives a scalar
constraint. For the nonlinear constraints use the tangent of that
convex scalar constraint. Test the lower bounds on $T,J$ first so
that each subsequent inverse is defined. This supplies a separation
oracle. Function values and gradients are given by the trace derivative
formulas. The objective is polynomially bounded on this body. The
ellipsoid method \cite[Theorem~2.4]{bubeck} thus needs polynomially
many operations in $n$ and $\log(1/\epsilon)$.

\lead{Uniformity of the local tests}
On half the preceding spectral margins every inverse has polynomial
norm. Use $\|B\|_F\le\sqrt n\|B\|_{\op}$, the product rule,
$B^{-1}-C^{-1}=B^{-1}(C-B)C^{-1}$ and the scalar derivative bounds
on each smooth piece of the specified functions. A scalar
$L$-Lipschitz function is $L$-Lipschitz for the Frobenius norm on
symmetric matrices, as is seen by using the two eigenbases and
squaring entries. This applies in particular to positive parts,
the image ramp and the derivative of the image penalty at its cutoff.
Consequently the width, its first derivatives and the quadratic
upper bound for coefficient curvature in Section~\ref{sec:curvature}
are polynomially bounded and Lipschitz, on each schedule interval for
the scale derivative. In that quadratic form use the expression
after removing the pseudoinverse by the projection inequality, before
any factorization for estimating traces. The entries of this expression
in the original coefficient coordinates use fixed $Q$ and vary
continuously even at repeated eigenvalues. The reward has the same
bounds by its rational formula. A maximum over $0\le u\le1$ of the
quadratic in the scale price after setting $X=\fa u$ preserves a
uniform Lipschitz bound. This avoids division by a small coefficient
of the quadratic.

On an interval where the quadratic upper bound on a line is at most
$-c_0$, the change in the objective is at most the linear term minus
$c_0$ times half the squared length. Indeed the line has locally
Lipschitz first derivative, and at every point of twice
differentiability its second derivative is at most the stated
upper bound by the touching comparison.

\subsection{A descent rule that permits a moving scale}\label{sec:walk}

Let $\mathcal J_0$ denote the total objective of
Section~\ref{sec:stages}, including the remaining integral, without
the arbitrarily small positive perturbation. Use
\begin{equation}\label{eq:extra}
       \mathcal J_*=\mathcal J_0+\xi\sqrt n\,q
                       -\frac{\xi}{\sqrt n}\sum_{i=1}^n z_i^2,
       \qquad \xi=10^{-7}.
\end{equation}
The last sum includes every frozen coordinate. Deletion at unchanged
$q$ still costs nothing. The total change in the final bound due to
both perturbations is at most $2\xi\sqrt n$.

At the exact inner minimum, let $C_0$ be the upper quadratic form
for the second coefficient variation of $\mathcal J_0$ holding the
pair fixed, in the original free coordinates. The proof of the
scale comparison gives the following alternative away from a face:
\[
 \lambda_{\min}(C_0)\le0
 \quad\text{or}\quad
 t>m\quad\text{and}\quad \partial_q^-\mathcal J_0\ge0.
\]
Indeed at $t=m$ a positive semidefinite upper form would contradict
the full motion inequality. At $t>m$ a negative left derivative gives
the strict scale inequality used in the joint comparison, which then
excludes a positive semidefinite upper form. These arguments use only
optimality of the inner pair. In particular stationarity in $z$ is
unnecessary. Congruence by the positive square root of $Q$ preserves
positive semidefiniteness. At the last stage $m=9$, $t>9$, the scale
alternative holds even on a face by the scale-only comparison.

Thus at an approximate pair of sufficiently high accuracy one of the
following two tests succeeds for $\mathcal J_*$:
\begin{enumerate}
\item If $t>m$ and the left derivative at fixed $b,Q,z$ is at least
$\xi\sqrt n/2$, move $q$ to the left, stopping at the first schedule
knot or $q_m=\sqrt{m/n}$ if reached earlier.
\item Otherwise the upper form has an eigenvalue at most
$-\xi/\sqrt n$. Choose a unit eigenvector and orient it to have
nonpositive first derivative at fixed $b,Q,q$. Move along this vector
up to the first face.
\end{enumerate}
In both rules truncate the displacement at a common trial length
$\ell>0$. Once $m=9$, use only the scale rule and stop at $t=9$.
At earlier stages freeze any coordinate already on a face before
applying the rules.

Here are precision details that also give a terminating implementation.
Try $\ell=2^{-j}$ with inner error
$\epsilon=\xi\ell^4/(100n)$, starting at $j=1$.
If neither test succeeds or the proposed segment cannot be certified,
increase $j$ and keep the point. A segment can be certified by
retaining half the spectral margins and bounding the change of the
relevant derivative or quadratic form by half its tested margin.
Use the product and inverse estimates above, with the spectral margins
at the beginning of the segment halved. The scale derivative uses
the schedule to the left when starting at a knot. By the inner
accuracy and uniformity estimates, all these tests succeed for
$j=O(1+\log n)$, uniformly over the visited points. The upper
bounds needed for the tests involve only fixed scalar formulas and
polynomially many matrix entries. For definiteness, propagate an
upper norm bound and a Lipschitz bound through each product by
$(M,L)(N,K)=(MN,MK+LN)$, add the pairs for sums, and use
$(1/h,L/h^2)$ for an inverse with lower singular value $h$.
The scale test evaluates the derivative of the remaining integral
from its integrand alone.

Keeping the same $b,Q$ on the segment and minimizing again gives a
decrease of at least $\xi\ell^2/(8\sqrt n)$ on every full step.
A truncated step can increase the objective by at most $\epsilon$.
There are at most $n$ face steps and at most $n$ stops at the moving
lower endpoint $q_m$. Each fixed schedule knot can be reached from
above at most once, since $q$ never increases. We may additionally
require $\epsilon\le \xi/(100(n+K_0))$, where $K_0$ is the number of
fixed knots. The total possible increase is then at most $\xi/100$.
The objective has polynomial range on the optimized pairs by the
bounds above. Since each full step decreases it by an inverse
polynomial, the total number of steps is polynomial. Finally try the
$2^9$ completions and take a smallest norm. The slack is sufficient:
\[
 5.774402300224+2\xi+\xi/100<5.774403 .
\]

\subsection{Finding the initial point}\label{sec:find-start}

For the starting sphere of Section~\ref{sec:angular}, use the upper
form of $\mathscr V+10^{16}(T-M')_+^3$ with the four stated linear
constraints. While one of the tests in \eqref{eq:joint-start} fails,
the form has an eigenvector with eigenvalue at most $-10^{-4}/D_0$
at the exact pair.
Compute this eigenvector at the approximate inner pair, orient it
downhill and take a short normalized step. The negative margin
persists by the accuracy estimates of Section~\ref{sec:inner},
since the estimates are uniform in the last equation, with the
other three restrictions fixed. The normalization and the cubic penalty have polynomially
bounded derivatives through order two with Lipschitz second derivatives
on these arcs, using $D_0>.018n$. The same line argument and halving
rule as before therefore give polynomially many steps. 
We stop when $\|Z\|_{\op}<4.925$ and $T\le M$.
Since $D_0\le\delta_0 n$ and $\|z\|^2=\delta_0 n$, the starting comparison
applies without an increase in cost.

For a shifted starting point only the residual sum $X(z)$ enters any
later spectral calculation. All coefficient movements still take
place in the original cube. This proves the same large-dimension
estimate for the shifted problem.

\subsection{Fractional inputs and long families}\label{sec:long}

We first finish the shifted problem, for which we need only the
leading coefficient. For $n>6\,000\,000$ continue the preceding
algorithm to $m=3$. The scale-only test again forces $t=3$ at
termination, since otherwise $q\ge.30$ and $1-3/t>.9$.
Now $q_3<.00071$. The same terminal estimates give
\[
  \mathscr R_3\le
   \frac{2.65(1+.66/2)}{2a_0\sqrt3}\sum_{i\ \mathrm{free}}z_i^2
        \le\sum_{i\ \mathrm{free}}z_i^2 .
\]
Rounding to nearest signs costs at most
$3-\sum_{i\ \mathrm{free}}z_i^2$, whereas the remaining integral
pays at least $2.8\sqrt3>3$. This proves the leading estimate
without the nine-coordinate correction.

\lead{A rational rule for a fractional start}
For the finite case we prove a slightly more general assertion.
Take any $N\ge1$ matrices of order $d\le6\,000\,000$ and any
initial coefficients in $[-1,1]$. Put
\[
     P_m(x)=\sum_{i=0}^m\frac{x^{2i}}{(2i)!},\qquad
     m=17,\quad r=29,\quad \theta^2=r/N.
\]
At the next matrix $A$ with initial coefficient $v$, let $M$ be
the signed error so far. Take the sign giving the smaller of
$F(-1-v)$ and $F(1-v)$, where
$F(x)=\tr P_m(\theta(M+xA))$.
Only $\theta^2$ occurs in the score.

Since $P_m''=P_{m-1}\le P_m$ and $P_{m-1}$ is convex, the trace
derivative inequality of Section~\ref{sec:finite} gives
$F''\le\theta^2 F$. Thus $\log F(x)-\theta^2x^2/2$ is concave.
Interpolating at zero between the two endpoints gives
\[
 \min\{\log F(-1-v),\log F(1-v)\}
       \le\log F(0)+\theta^2(1-v^2)/2 .
\]
For the final error $M$ we obtain
\[
 P_m(\theta\|M\|_{\op})\le d\,e^{r/2}
   \le d\,(1.648722)^r < P_m(5.77\sqrt r).
\]
The last comparison is rational. Hence $\|M\|_{\op}<5.77\sqrt N$.
The same proof allows any $m\ge1$ and positive integer $r$ that
pass the last comparison. In particular, one can safely lower the
degree on small matrices. Taking $N=d=n$ here and combining with
the large case gives
\begin{equation}\label{eq:lin-discrepancy}
 \forall z^0\in[-1,1]^n\quad
 \exists\varepsilon\in\{-1,1\}^n\quad
 \left\|\sum_i(\varepsilon_i-z_i^0)A_i\right\|_{\op}
               <5.774403\sqrt n .
\end{equation}

Now take $N$ contractions of order $d$ and put
$r=\dim\operatorname{span}\{A_1,\ldots,A_N\}$.
Begin at the prescribed $z=z^0$. While the fractional terms are linearly dependent,
choose a nonzero vector $v$ supported there with $\sum_i v_i A_i=0$.
Move along $v$ until a coefficient reaches a sign and freeze it.
The whole matrix sum remains at its initial value, and after at most $N$ such moves
at most $r$ fractional terms remain.
Pad these matrices with zeros in order and number to
$n=\max\{r,d\}$. Use the current fractional coefficients, padded by
zeros, as the new starting point in \eqref{eq:lin-discrepancy}.
Since $\sum_i z_i A_i=\sum_i z_i^0 A_i$, the signed error relative
to the new starting point is exactly the full error relative to the
original one.

This first phase can be streamed. Keep a linearly independent list
of fractional matrices, append the next item at its assigned coefficient,
and resolve any dependence before reading another item. A dependence
can also be resolved when merging two such lists with their current
coefficients. Both operations preserve the matrix sum, including signs
already output. Storing at most $r+1$ matrices and their indices
suffices apart from linear algebra workspace and the output stream.

\clearpage
\appendix
\section{Parameters for the general bound}\label{app:data}

The parameters in the tables are independent of $n$.
The files \texttt{profile.txt}, \texttt{prices.txt}
and \texttt{bands.txt} give the same data for computation.

\lead{Polynomials}
Each row gives, in increasing order, the
coefficients of a polynomial in $q$, multiplied by $10^{10}$.
Continue to the following line for powers five through eight.
An empty entry is zero. The file uses $10^{12}$ instead.
The names \texttt{amp}, \texttt{m}, \texttt{r0} and \texttt{addi}
stand for $\lambda,m_*,r_0$ and $a_+$ respectively. The four scalar
entries are $d=1.0920442538$, $H=.3182931502$, $a_0=1.2067405881$
and the zero-matrix trial $x=1.644296928$.
\begin{center}
\fontsize{9}{10.25}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
 & $q^0$ & $q^1$ & $q^2$ & $q^3$ & $q^4$\\
 & $q^5$ & $q^6$ & $q^7$ & $q^8$ &\\
\midrule
\texttt{amp}&12382744449&978027632&-7658205744&25915070720&-47350841370\\
&117850498248&-225538785472&204742626360&-67901390814&\\[1.6pt]
\texttt{A}&7702984873&2319621414&-12542603160&26350139460&-24814557045\\
&13334309550&-2349895092&&&\\[1.6pt]
\texttt{mu}&4829550846&109001396465&-409818834050&755637962620&-617318103240\\
&166526279440&&&&\\[1.6pt]
\texttt{apart}&9737382240&-7680210635&-35135556750&109351754350&-113354262710\\
&39445929979&&&&\\[1.6pt]
\texttt{tau}&548333493&19137512056&-63193523904&139754261920&-132205947860\\
&7651281792&84827850128&-81733158552&29251675691&\\[1.6pt]
\texttt{alpha}&612720061905&-1712445797616&3177679775480&-6683194283696&14303446728550\\
&-19890987578560&14737471226520&-4914210740392&436783498175&\\[1.6pt]
\texttt{eta}&6052214384&33359743072&-74738521228&-367997666176&1781214176770\\
&-3231734158240&3072309395064&-1521881589656&310683250711&\\[1.6pt]
\texttt{c}&114871014&3168206304&4055170056&-23414602512&52287536560\\
&-39177326104&-20558483988&51388260352&-22873045996&\\[1.6pt]
\texttt{k}&57616310&127497512&5006349236&-30081954840&80759157080\\
&-81541339544&-4021189984&56124148600&-25317230212&\\[1.6pt]
\texttt{rho}&9862140039&860875960&-2799198304&6425752480&-57058521590\\
&129268559616&-130478871824&72471259792&-20889252371&\\[1.6pt]
\texttt{chi}&230217009&509990072&20025396860&-120321507488&323013690930\\
&-326124112776&-16127368880&224518626344&-101272795439&\\[1.6pt]
\texttt{m}&2164395504&190222727480&-395959698596&-485681299040&3147223989840\\
&-5225336599504&4217054149812&-1709130021136&276658832933&\\[1.6pt]
\texttt{zeta}&4742225032&-28079026296&159807072852&-464964070032&671147385720\\
&-416393206432&-2136314880&109460229032&-31917157075&\\[1.6pt]
\texttt{rDel}&5306971539&-37029681960&174348778072&-352320994480&289481817100\\
&67639243112&-314862110920&242815358008&-71978207375&\\[1.6pt]
\texttt{sDel}&19354390020&-82766203024&241621306052&-414032523632&371802408180\\
&-86068243576&-120377872132&149323324512&-71157640613&\\[1.6pt]
\texttt{upl}&581647131&12282065512&-102232578252&322955854424&-375319915670\\
&-146013641816&825985797784&-787823660600&255752518644&\\[1.6pt]
\texttt{gain}&6979046119&315418600&5313658252&-36288281736&93807699020\\
&-145976386192&137957144416&-66823010504&10851118576&\\[1.6pt]
\texttt{vmult}&9572183485&11032845215&-63752625660&129634700880&-118955101790\\
&39463449208&&&&\\[1.6pt]
\texttt{w2}&50000000&0&32984455532&87854926936&-522916150470\\
&768779241720&-448066026744&92352896184&-7110022089&\\[1.6pt]
\texttt{rPay}&185687268&262024495&-800329270&1519150820&-2035369340\\
&1195622066&&&&\\[1.6pt]
\texttt{r0}&2889221148&1244371808&-3106503064&1680192752&-675147760\\
&13073221672&785340528&-19315269976&10071845736&\\[1.6pt]
\texttt{addi}&4000&12627384&-465084039&5409457340&-21369309080\\
&39813097191&-34490313522&11106771969&&\\[1.6pt]
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\subsection{The coordinate schedule}\label{app:prices}
At $q=i/400$ divide both listed values by $10^9$. Interpolate
linearly on each interval. Both functions vanish at $q=1$.
\begin{center}
\fontsize{9}{11.1}\selectfont
\setlength{\tabcolsep}{1.2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrr@{\quad}rrr@{\quad}rrr@{\quad}rrr@{}}
\toprule
$i$&$\rr$&$\epsilon$&$i$&$\rr$&$\epsilon$&$i$&$\rr$&$\epsilon$&$i$&$\rr$&$\epsilon$\\
\midrule
0&655166678&610622368&50&643283822&598518940&100&588723355&540998067&150&530310243&479724907\\
1&660000000&615229264&51&642241334&597443765&101&587599754&539802654&151&529085556&478469482\\
2&660000000&615323944&52&641195086&596363161&102&586474833&538606024&152&527858540&477213115\\
3&660000000&615411363&53&640145282&595277373&103&585348561&537408179&153&526629211&475955831\\
4&660000000&615491755&54&639092115&594186629&104&584220906&536209121&154&525397590&474697663\\
5&660000000&615565340&55&638035768&593091153&105&583091837&535008851&155&524163698&473438642\\
6&660000000&615632328&56&636976412&591991153&106&581961320&533807370&156&522927559&472178801\\
7&660000000&615692922&57&635914210&590886829&107&580829322&532604677&157&521689201&470918174\\
8&660000000&615747310&58&634849315&589778374&108&579695810&531400771&158&520448651&469656798\\
9&660000000&615795676&59&633781872&588665967&109&578560748&530195650&159&519205940&468394711\\[3.5pt]
10&660000000&615838192&60&632712016&587549782&110&577424103&528989312&160&517961102&467131951\\
11&660000000&615875024&61&631639874&586429983&111&576285840&527781756&161&516714172&465868559\\
12&660000000&615906330&62&630565567&585306727&112&575145923&526572978&162&515465186&464604575\\
13&659984240&615917554&63&629489204&584180160&113&574004318&525362974&163&514214185&463340042\\
14&659948723&615905107&64&628410891&583050423&114&572860989&524151742&164&512961209&462075004\\
15&659915832&615890018&65&627330725&581917651&115&571715902&522939278&165&511706303&460809507\\
16&659899651&615885564&66&626248797&580781970&116&570569023&521725578&166&510449512&459543599\\
17&659885194&615877888&67&625165190&579643499&117&569420316&520510639&167&509190884&458277324\\
18&659881581&615875623&68&624079982&578502351&118&568269748&519294457&168&507930468&457010733\\
19&659873905&615864973&69&622993244&577358636&119&567117284&518077031&169&506668316&455743876\\[3.5pt]
20&659875522&615858515&70&621905043&576212451&120&565962893&516858354&170&505404481&454476802\\
21&659885528&615855515&71&620815438&575063895&121&564806541&515638427&171&504139018&453209565\\
22&659903449&615855631&72&619724485&573913058&122&563648196&514417244&172&502871984&451942217\\
23&659923620&615853677&73&618632233&572760025&123&562487827&513194805&173&501603437&450674810\\
24&659950252&615853677&74&617538728&571604875&124&561325407&511971110&174&500333436&449407401\\
25&659964225&615837880&75&616444009&570447684&125&560160880&510746134&175&499062044&448140042\\
26&659962908&615803923&76&615348112&569288522&126&558994247&509519900&176&497789323&446872791\\
27&659943995&615749742&77&614251069&568127457&127&557825488&508292419&177&496515337&445605703\\
28&659342212&615148039&78&613152906&566964551&128&556654564&507063680&178&495240151&444338835\\
29&659082595&614861980&79&612053648&565799860&129&555481448&505833681&179&493963831&443072243\\[3.5pt]
30&659095629&614826735&80&610953314&564633442&130&554306116&504602426&180&492686444&441805986\\
31&658335272&614066615&81&609851919&563465344&131&553128546&503369916&181&491408058&440540119\\
32&658188905&613875857&82&608749475&562295616&132&551948716&502136157&182&490128741&439274700\\
33&658106232&613741185&83&607645993&561124300&133&550766606&500901152&183&488848563&438009788\\
34&658021919&613601725&84&606541478&559951437&134&549582197&499664906&184&487567594&436745439\\
35&657940857&613462106&85&605435932&558777066&135&548395472&498427427&185&486285902&435481709\\
36&657327656&612823250&86&604329356&557601219&136&547206416&497188720&186&485003558&434218655\\
37&656376181&611866108&87&603221747&556423931&137&546015014&495948796&187&483720632&432956333\\
38&655409877&610892338&88&602113099&555245228&138&544821255&494707663&188&482437192&431694797\\
39&654432611&609905619&89&601003405&554065137&139&543625127&493465333&189&481153308&430434101\\[3.5pt]
40&653448476&608909836&90&599892655&552883685&140&542426622&492221817&190&479869049&429174299\\
41&652457489&607905079&91&598780836&551700892&141&541225732&490977127&191&478584481&427915443\\
42&651460011&606891749&92&597667933&550516778&142&540022454&489731279&192&477299673&426657584\\
43&650456379&605870229&93&596553930&549331361&143&538816783&488484287&193&476014689&425400768\\
44&649446915&604840881&94&595438809&548144656&144&537608718&487236169&194&474729593&424145047\\
45&648431925&603804055&95&594322550&546956679&145&536398260&485986943&195&473444447&422890463\\
46&647411701&602760085&96&593205129&545767440&146&535185412&484736627&196&472159314&421637061\\
47&646386523&601709291&97&592086525&544576951&147&533970178&483485242&197&470874250&420384883\\
48&645356650&600651976&98&590966713&543385221&148&532752566&482232812&198&469589312&419133966\\
49&644322337&599588432&99&589845665&542192257&149&531532584&480979359&199&468304555&417884348\\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\noindent\textbf{Coordinate schedule, continued.}
The columns again give $i,\,10^9\rr(i/400),\,10^9\epsilon(i/400)$.
\begin{center}
\fontsize{9}{11.1}\selectfont
\setlength{\tabcolsep}{1.2pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrr@{\quad}rrr@{\quad}rrr@{\quad}rrr@{}}
\toprule
$i$&$\rr$&$\epsilon$&$i$&$\rr$&$\epsilon$&$i$&$\rr$&$\epsilon$&$i$&$\rr$&$\epsilon$\\
\midrule
200&467020028&416636060&250&402448642&355064574&300&310995358&271665313&350&124693272&108499034\\
201&465735780&415389136&251&401082801&353785322&301&308357804&269315872&351&119171169&103694794\\
202&464451855&414143601&252&399708632&352499311&302&305674985&266928349&352&114348293&99498953\\
203&463168294&412899477&253&398325630&351206097&303&302946251&264502207&353&107906202&93894115\\
204&461885135&411656789&254&396933276&349905225&304&300170976&262036928&354&103592843&90141501\\
205&460602410&410415548&255&395531033&348596225&305&297348561&259532019&355&96711344&84154112\\
206&459320147&409175769&256&394118350&347278617&306&294478435&256987006&356&91220976&79377100\\
207&458038371&407937459&257&392694662&345951909&307&291560057&254401444&357&89198361&77617487\\
208&456757101&406700621&258&391259386&344615591&308&288592917&251774911&358&83947881&73048974\\
209&455476350&405465253&259&389811925&343269146&309&285576539&249107014&359&79420916&69109908\\[3.5pt]
210&454196125&404231349&260&388351668&341912045&310&282510480&246397387&360&76682164&66726770\\
211&452916430&402998896&261&386877987&340543742&311&279394335&243645694&361&73149705&63652845\\
212&451637260&401767875&262&385390242&339163686&312&276227733&240851629&362&66921141&58232731\\
213&450358604&400538263&263&383887777&337771308&313&273010345&238014919&363&59605309&51866428\\
214&449080444&399310033&264&382369923&336366033&314&269741882&235135323&364&56374996&49055128\\
215&447802757&398083145&265&380835996&334947270&315&266421817&232212390&365&52921604&46049637\\
216&446525510&396857559&266&379285302&333514423&316&263061511&229256026&366&50079041&43575593\\
217&445248662&395633223&267&377717129&332066881&317&259449394&226081871&367&46044147&40064020\\
218&443972167&394410083&268&376130755&330604024&318&256740363&223696237&368&43348057&37717349\\
219&442695967&393188071&269&374525447&329125224&319&250468386&218208043&369&37667106&32773576\\[3.5pt]
220&441419998&391967119&270&372900458&327629843&320&248998976&216905518&370&35579929&30956743\\
221&440144184&390747146&271&371255031&326117232&321&244022973&212549891&371&32285854&28089864\\
222&438868443&389528063&272&369588397&324586735&322&240847246&209763994&372&29048965&25272821\\
223&437592680&388309776&273&367899777&323037690&323&236460852&205925238&373&26632295&23169457\\
224&436316793&387092176&274&366188384&321469425&324&233675595&203482354&374&21885917&19039468\\
225&435040666&385875153&275&364453419&319881262&325&229855895&200140110&375&20022075&17417287\\
226&433764177&384658581&276&362694078&318272516&326&225650619&196463618&376&16318348&14194745\\
227&432487188&383442328&277&360909546&316642498&327&221995582&193267617&377&14846567&12913863\\
228&431209553&382226252&278&359099003&314990510&328&217744993&189554513&378&14259748&12402794\\
229&429931113&381010201&279&357261622&313315855&329&213803422&186111764&379&12170620&10585147\\[3.5pt]
230&428651703&379794015&280&355396571&311617827&330&209943972&182741768&380&6400686&5566554\\
231&427371401&378577752&281&353503013&309895719&331&205981905&179283665&381&5465769&4753200\\
232&426090012&377361232&282&351580106&308148823&332&202252951&176029611&382&3740426&3252599\\
233&424806021&376143098&283&349627009&306376428&333&197964494&172289701&383&2537507&2206435\\
234&423521298&374925000&284&347642875&304577821&334&194224709&169028345&384&1575034&1369457\\
235&422233295&373704669&285&345626858&302752291&335&190656599&165917350&385&1126558&979463\\
236&420942009&372482097&286&343578111&300899127&336&185142054&161113427&386&566874&490860\\
237&419648942&371258604&287&341495790&299017620&337&181371327&157827879&387&0&0\\
238&418351947&370032282&288&339379052&297107063&338&176756110&153808246&388&0&0\\
239&417052013&368804000&289&337227058&295166753&339&172419423&150031710&389&0&0\\[3.5pt]
240&415748913&367573548&290&335038973&293195991&340&168268172&146417181&390&0&0\\
241&414442019&366340365&291&332813967&291194087&341&163467404&142238065&391&0&0\\
242&413130988&365104143&292&330551221&289160352&342&159750281&139002379&392&0&0\\
243&411815471&363864570&293&328249920&287094109&343&153968254&133970428&393&0&0\\
244&410495103&362621314&294&325909260&284994689&344&149691034&130248226&394&0&0\\
245&409169504&361374040&295&323528450&282861429&345&145182261&126324873&395&0&0\\
246&407838277&360122393&296&321106709&280693684&346&140664958&122394364&396&0&0\\
247&406501012&358866007&297&318643271&278490816&347&136025142&118357463&397&0&0\\
248&405157282&357604505&298&316137386&276252201&348&133326237&116009540&398&0&0\\
249&403806645&356337496&299&313588320&273977231&349&128657043&111947351&399&0&0\\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\subsection{The reductions and multipliers}\label{app:delaydata}

For $i=30,\ldots,97$ the interval $[i/100,(i+1)/100]$ has
reduction $\varepsilon_0$ and division points $B_1,B_2,B_3$ in
$b'=1-m/t$. Set $B_0=0$, $B_4=1$ and $b_l=B_{l-1}$.
The first three rows use the common value $\sigma$ for $\sigma_l$.
The fourth uses $\sigma_4$ and only the scale inequality.
Every entry except $i$ is in millionths. Outside these intervals
the reduction is zero. Use left limits for derivatives at endpoints.

\begin{center}
\fontsize{9}{11.6}\selectfont
\setlength{\tabcolsep}{1pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrrrr@{}}
\toprule
$i$&$\varepsilon_0$&$B_1$&$B_2$&$B_3$&$\Lambda_1$&$z_1$&$\Lambda_2$&$z_2$&$\Lambda_3$&$z_3$&$\sigma$&$\sigma_4$\\
\midrule
30&2899&1653&3306&4959&187989111&5074201&155660617&2951023&230568260&2405619&3&11\\
31&3064&1747&3494&5241&181555810&4960171&150246709&2883159&222597596&2348889&3&11\\
32&3232&1843&3686&5529&175588714&4860890&145227889&2823946&215207090&2299278&3&11\\
33&4331&1951&3902&5853&169783701&4732511&140452588&2758378&207669571&2244562&3&11\\
34&4578&2062&4124&6186&164348206&4618251&135980116&2700577&200630456&2196235&4&11\\[3pt]
35&4837&2179&4358&6537&159305645&4510486&131875172&2641856&194046657&2150715&4&11\\
36&5110&2302&4604&6906&154635534&4409275&128113814&2582575&187900232&2108053&4&11\\
37&5392&2429&4858&7287&150191437&4318060&124528613&2529149&182076986&2069927&4&11\\
38&5703&2569&5138&7707&146075127&4237093&120918256&2480348&175835344&2034126&6&11\\
39&6025&2714&5428&8142&142121960&4164075&117464259&2436259&169925203&2002010&6&11\\[3pt]
40&7448&2870&5740&8610&138178746&4089647&113991638&2391404&163892102&1966522&6&12\\
41&7881&3037&6074&9111&134286796&4014822&110540994&2346373&157820547&1928320&8&12\\
42&8330&3210&6420&9630&130556075&3946514&107249221&2305207&152097092&1893343&8&14\\
43&8810&3395&6790&10185&127230928&3877136&104042710&2263467&146942464&1857945&8&16\\
44&9293&3581&7162&10743&124214744&3819125&101139347&2228413&142280834&1828078&9&19\\[3pt]
45&9677&3729&7458&11187&122734513&3810139&99740145&2225515&139169661&1824077&9&21\\
46&9954&3836&7672&11508&122664494&3847079&99707508&2252985&137444647&1844425&10&23\\
47&10237&3945&7890&11835&122536122&3884337&99626109&2280712&135744402&1864957&10&25\\
48&10559&4069&8138&12207&122556156&3909101&98937577&2301153&134318915&1879513&10&30\\
49&10886&4195&8390&12585&122516567&3934152&98242908&2321794&132914342&1894221&12&31\\[3pt]
50&11413&4398&8796&13194&117455662&3856375&94002387&2281336&126928680&1864621&12&35\\
51&12137&4677&9354&14031&108300192&3690310&86905602&2188120&117278954&1797140&13&40\\
52&12814&4938&9876&14814&100540705&3554132&80901681&2112361&109111989&1743536&13&42\\
53&13429&5175&10350&15525&94382609&3458823&76389082&2066053&102947568&1711809&15&46\\
54&14042&5411&10822&16233&88780262&3371181&72285067&2024010&97341034&1683421&15&53\\[3pt]
55&14646&5644&11288&16932&84082388&3297577&68736800&1989474&92170683&1660573&16&56\\
56&15243&5874&11748&17622&80174157&3236585&65672710&1961663&87376688&1642668&18&61\\
57&15835&6102&12204&18306&76585546&3180233&62860128&1936478&82971157&1626852&18&67\\
58&16421&6328&12656&18984&73596239&3140309&60426438&1913528&79551306&1608654&20&73\\
59&17000&6551&13102&19653&70845520&3104028&58187223&1892776&76402280&1592286&21&79\\[3pt]
60&17690&6817&13634&20451&67285023&3037934&55216151&1858213&72534839&1566848&21&86\\
61&18484&7123&14246&21369&63096448&2946808&51670715&1812497&68128130&1534421&22&95\\
62&19257&7421&14842&22263&59316804&2864407&48469546&1771798&64153528&1506028&24&102\\
63&20010&7711&15422&23133&56251848&2789420&46027299&1735380&60821078&1481091&25&111\\
\bottomrule
\end{tabular*}
\end{center}
\clearpage
\noindent\textbf{Reductions and multipliers, continued.}
All columns except $i$ are in millionths.

\begin{center}
\fontsize{9}{11.6}\selectfont
\setlength{\tabcolsep}{1pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrrrrrrr@{}}
\toprule
$i$&$\varepsilon_0$&$B_1$&$B_2$&$B_3$&$\Lambda_1$&$z_1$&$\Lambda_2$&$z_2$&$\Lambda_3$&$z_3$&$\sigma$&$\sigma_4$\\
\midrule
64&20747&7995&15990&23985&53449156&2720108&43794934&1702224&57773525&1458775&25&119\\
65&21463&8271&16542&24813&50887922&2667745&41828255&1675162&55019949&1440999&26&130\\
66&22161&8540&17080&25620&48531850&2630986&40091276&1653521&52517955&1427230&29&140\\
67&22841&8802&17604&26406&46356510&2597880&38490968&1634150&50208665&1415333&30&151\\
68&23503&9057&18114&27171&44696257&2568058&36945843&1622369&48142505&1405129&31&161\\[3pt]
69&24146&9305&18610&27915&43159377&2541220&35512037&1612379&46224252&1396477&33&174\\
70&24715&9524&19048&28572&41723751&2522934&34267115&1605004&44492545&1392469&34&186\\
71&25187&9706&19412&29118&40402947&2514585&33214506&1601191&42954633&1393935&35&200\\
72&25620&9873&19746&29619&39190216&2509984&32249570&1599770&41536345&1397500&37&216\\
73&26012&10024&20048&30072&38118615&2520322&31386572&1606359&40399674&1406949&38&230\\[3pt]
74&26513&10217&20434&30651&36926397&2520154&30423608&1606252&39135200&1410547&40&246\\
75&26920&10374&20748&31122&35902474&2402559&29608241&1533941&37985819&1346489&42&263\\
76&27075&10433&20867&31300&35236005&2305551&29096597&1477073&37153066&1292122&43&280\\
77&27186&10476&20953&31429&34630776&2208753&28635144&1419913&36386155&1237873&44&299\\
78&27262&10505&21011&31516&34343539&2120525&28271702&1366509&35922844&1189412&46&320\\[3pt]
79&26765&10314&20629&30943&34785159&2095087&28506262&1381232&36219347&1200329&50&341\\
80&25655&9886&19773&29659&35965968&2139579&29468771&1472337&37442158&1279649&51&362\\
81&25138&9687&19374&29061&36249472&2132970&29828569&1532565&37900696&1334374&52&385\\
82&25256&9732&19465&29197&35625550&2069071&29443674&1555683&37413036&1356901&54&409\\
83&25867&9968&19936&29903&34623087&2012350&28628703&1565643&36081712&1355513&56&435\\[3pt]
84&26468&10200&20399&30599&30041413&1808954&24852126&1440732&34824056&1360743&58&462\\
85&26820&10335&20671&31006&26351155&1731163&21880813&1346707&34633121&1402157&61&490\\
86&26908&10369&20738&31107&23260268&1747749&19448204&1274942&35488174&1482211&63&518\\
87&26969&10393&20785&31178&20016801&1724446&16850746&1188270&36380308&1566568&64&550\\
88&27073&10433&20866&31299&16836645&1652960&14164947&1082460&36711553&1639082&67&581\\[3pt]
89&27905&10753&21507&32260&16814720&1740266&14138194&1112961&35632609&1663821&68&615\\
90&28558&11005&22010&33015&16127244&1740908&13924406&1141185&34530831&1694799&72&650\\
91&28105&10830&21661&32491&15512296&1734582&14160266&1197005&34954666&1776720&75&685\\
92&27244&10499&20998&31496&15118954&1732706&14635883&1261862&35962903&1871962&76&725\\
93&26192&10093&20186&30280&14827820&1747400&15125137&1336481&37110148&1987495&79&765\\[3pt]
94&25375&9778&19556&29335&14377863&1742942&15510320&1403571&37998132&2092344&81&806\\
95&24103&9288&18577&27865&14782339&1794775&16424004&1484567&40206015&2215771&84&850\\
96&22030&8489&16979&25468&16467616&1949559&18296441&1612598&44789744&2406863&86&894\\
97&20050&7726&15453&23179&18417039&2126573&20462359&1759017&50091919&2625398&89&943\\
\bottomrule
\end{tabular*}
\end{center}

\section{Polynomial bit complexity}\label{app:bits}

We show that rational inputs require only polynomially many bit
operations. This also removes the need for an exact eigenvalue
oracle in the arithmetic model. Two difficulties are worth
distinguishing. Eigenvectors need not be stable near a repeated
eigenvalue. Also, repeated exact normalizations on a sphere can
increase the algebraic degree at each step. We use quadratic form
tests for the first difficulty and a rational direction for the second.

\subsection{Approximating functions and finding directions}

All absolute accuracies used below, except for exact rational
linear algebra, are inverse polynomials in $n$. We recall two
elementary procedures.

\lead{Functions of matrices}
Suppose a scalar function on an interval of polynomial length has
polynomial Lipschitz constant and can be evaluated at rational
points to inverse-polynomial error. After rescaling to $[0,1]$,
its degree-$k$ Bernstein polynomial has uniform error at most
$L/(2\sqrt k)$ for the rescaled Lipschitz constant $L$.
Indeed it averages the function over a binomial variable divided by
$k$, of variance at most $1/(4k)$. Rounding all samples to the
same absolute error adds at most that error. Thus a polynomial
degree suffices. Evaluate the polynomial on a rational symmetric
matrix by ordinary matrix products. The spectral theorem gives the
same error in operator norm. The Frobenius estimate of
Section~\ref{sec:inner} covers an error in the input matrix.
Use a slightly larger spectral interval and extend scalar functions
constantly at the ends if necessary.

All scalar functions required here have these properties on the
margin sets of Section~\ref{sec:inner}. Square roots of nonnegative
scalars can be approximated by bisection and logarithms by the
series of Appendix~\ref{app:tests} with the number of terms
increased as needed. Calculate a piecewise function at a rounded
argument, using continuity across every join in its argument.
For moving schedules choose the interval first, as explained below.
At $y=0$ the functions $f,u$ are identically zero nearby. The
maximum defining $\Pi_W$ can also be approximated on a uniform
grid after scaling the interval to $[0,1]$.

The radius and image terms, first derivatives and the computable
upper quadratic form are finite sums and products of these matrix
functions and inverses on the stated margins. In particular use
the form after \eqref{projection} and the bound on the $\alpha$
term, with \eqref{eq:discount} expanded. No inverse of a singular
image or divided difference at a nearly repeated eigenvalue is
needed. Evaluate its entries by polarization in the original
coefficient variables. To see the bit bound, put rational entries
over common denominators. A product of $k$ matrices of polynomial
order with a common denominator has bit length polynomial in $k$,
the order and the initial bit lengths, by expanding each entry
as a sum of products. Round between successive function evaluations.
The displayed derivative and norm bounds give the accuracy needed
at the preceding evaluation by division by a polynomial. The
depth of nested matrix functions in any one test is bounded by an
absolute constant.

\lead{Quadratic form tests}
Given a rational symmetric matrix, a negative direction or a
certificate of positive semidefiniteness can be found by symmetric
elimination. Pivot on a positive diagonal and recurse on the Schur
complement. A negative diagonal gives a direction immediately. A
zero diagonal with a nonzero off-diagonal entry gives a negative
direction on those two coordinates, and an isolated zero can be
removed. Lift a negative direction by completing the square.
This uses polynomially many bits by the ratios of minors formula
for each Schur complement and by solving the final linear system.
On a rational subspace use any exact rational basis, given by
elimination. To test for a direction below a threshold subtract that
multiple of the identity \emph{before} restriction. For a matrix
approximation of operator error $\delta'$ the Rayleigh quotients on
the original space change by at most $\delta'$, independently of
the conditioning of the chosen basis. Scale the resulting vector
by a power of two to length in $[1/2,1]$.

\subsection{An elementary rational convex solver}

The following argument can replace the ellipsoid step in
Section~\ref{sec:inner}. It uses polynomially many operations for
inverse-polynomial accuracy, which suffices here. For clarity we
arrange that all feasibility tests in this solver are rational.

Write $P=D^{1/2}JD^{1/2}$ in \eqref{eq:inner-root}. Then
$Q=PD^{-1}P$ and $Q\preceq I$ is equivalent to
\[
             \begin{pmatrix} I&P\\P&D\end{pmatrix}\succeq0.
\]
For each sign let $\widetilde C_i=\sum_j P_{ji} B_j$.
The image is $\sum_i\widetilde C_i T_s^{-1}\widetilde C_i/D_{ii}$.
The constraint $Y_s\preceq(1-\gamma)I$ is the linear matrix
inequality with upper left block $(1-\gamma)I$, diagonal blocks
$D_{ii}T_s$ below it and top row of off-diagonal blocks
$\widetilde C_i$. The lower bound $J\succeq\gamma I$ is
$P\succeq\gamma D$. Thus the margin set is given by polynomially
many affine matrix inequalities of polynomial order, including
scalar bounds. The auxiliary problem uses $D=I$. The change
between $P$ and $J$ and its inverse have bounded norm.

Use a rational outer cube containing this body and the strict
trial point from Section~\ref{sec:inner}. At the trial all
affine matrix constraints have inverse-polynomial slack. For the
block constraints this follows by triangular factorization from
the Schur complement, since both the factors and their inverses
are polynomially bounded. For any desired inverse-polynomial
objective error $\epsilon$, mix the minimizer with an
inverse-polynomial fraction of this trial. By convexity and the
polynomial value range this gives a point $y$ within $\epsilon/8$
of the minimum and with inverse-polynomial slack. By the bounds
on the affine coefficients, there is a ball of inverse-polynomial
radius about $y$ with half that slack. Approximate all data of the
affine constraints by rationals so the operator error on the outer
cube is less than a quarter of the remaining slack. Subtract this
error bound times the identity in each inequality. The resulting
rational body lies in the true margin set and contains the ball.
The point $y$ is for the proof only.

Let $D_1\ge1$ bound the diameter of the outer cube, $H_1\ge1$
bound the gradient norm plus one there on the margin set, and
$r$ be a lower bound on the ball radius, reduced if necessary to
$\epsilon/(8H_1)$ or one. Start anywhere in the cube. At a point
$x$ outside the rational body a failed constraint gives a
separating vector $a$ by the quadratic form test, oriented so
$\langle a,x-y\rangle\ge r\|a\|$. At a feasible point record the
value to error $\epsilon/8$ and use a gradient approximation $a$
with norm error at most $\min(1,\epsilon/(8D_1))$. Unless the
true value is within $\epsilon/2$ of optimal, convexity gives
$\langle a,x-y\rangle\ge\epsilon/4\ge r\|a\|$. A zero gradient
approximation in this case is impossible.

Move to $x-ra/\|a\|$, round the proposed point to Euclidean error
at most $r^2/(16D_1)$ and clip to the outer cube. Use a fixed
dyadic grid sufficiently fine for the stated error. Unless an
accurate point has been recorded, the squared distance to $y$
decreases by at least $r^2/2$, by expansion and nonexpansiveness
of clipping. Stop after $\lceil 3D_1^2/r^2\rceil$ trials or at a
zero gradient approximation. The best recorded value then gives a
feasible inner pair within $\epsilon$ of optimal. All linear algebra
on the grid uses polynomial bit length. This argument applies also
when the true affine coefficients are supplied by approximation.

\subsection{Descent with bounded precision}

\lead{Uniform bounds}
Fix a polynomial integer bound $B\ge10^{12}(n+K_0+1)^2$
large enough for the following estimates, where $K_0$ counts
the fixed schedule knots. Increase it to a power of two.
On the margin sets of Section~\ref{sec:inner} and on segments of
length at most $1/B$ from optimized points, use $B$ to bound
the following quantities.
\begin{itemize}
\item The value ranges, first derivatives and Lipschitz bounds
for the first derivatives and upper second forms used on a
single schedule piece, including the normalized spherical arcs.
\item The ratio between inner-pair error and the square root of
inner-value error for small errors. Take $1/B$ below the range of
value errors for which this bound holds.
\item The reciprocals of the admissible neighbourhood sizes for
retaining half the spectral margins. Use the same bounds for
changes of the spherical and main objectives under a small
coefficient perturbation with the pair held fixed.
\end{itemize}
Such bounds can be computed from the scalar extrema and the proof
of Section~\ref{sec:inner}. More explicitly, first bound the
minimizer by the zero-penalty trial there. Use stationarity to bound
the inverse spectral margins and the metric fee to bound $J^{-1}$.
Halve the margins and apply the product and inverse rules of
Section~\ref{sec:walk} on the resulting sets. Take the allowable
radius smaller than each original margin divided by twice its
variation bound. For the local modulus in $b$, use the same rule
with the lower bound for $L_g$. Multiplying the bounds to account
for the fixed number of compositions and taking a common upper
bound gives a polynomial. This construction uses the data of the
proof, independent of any gap between successive eigenvalues.

Use step limit $l=B^{-4}$, inner-value error $B^{-40}$ and
operator or Euclidean accuracy $B^{-16}$ in the subsequent form
and derivative calculations. The inner-pair error is at most
$B^{-19}$. Its additional effect on each test is at most $B^{-18}$.
We can suppose the derivative or curvature margin at an exact
pair is at least $10/B$, by \eqref{eq:extra} and the bound in
Section~\ref{sec:find-start}.

\lead{Scale and coefficient steps}
Test for a scale derivative at least $5/B$ when a scale step
is allowed. Otherwise find a direction with computed upper
quadratic form below $-5/B$ times its squared length, by the
quadratic form test. Orient it by the approximate gradient. The
true initial directional derivative at the computed pair is at
most $B^{-16}$ in this orientation. Use the same truncations
as in Section~\ref{sec:walk}. Keep $q$ exact. Between truncations
it is a rational or a number $\sqrt{m'/n}$ plus a rational
multiple of $l$ for some integer $m'$. Comparisons with a knot
or a new lower endpoint are exact by squaring with sign checks.
Thus the left derivative is always taken on the appropriate piece of
the schedule for a decrease in $q$.

Coefficient directions and first-face times are rational.
Round each accepted coefficient vector within $B^{-20}$ in
Euclidean norm on a fixed dyadic grid in the cube, preserving
signs. A newly saturated coordinate may be deleted immediately.
On the whole segment the tested margin is still at least $2/B$
at the computed pair. The curvature step of length $l$ therefore
decreases the optimized objective by at least
\[
            l^2/(4B)-B^{-16}l-B^{-40}-B^{-19}> B^{-10}.
\]
The scale step has a larger decrease. A truncated step increases
the optimized objective by at most $B^{-18}$. The count of such
steps in Section~\ref{sec:walk} bounds the total increase by
$B^{-17}$. This proves a polynomial step count and leaves ample
room in the final estimate.

\lead{The starting sphere}
Before the shifted construction, round $z^0$ towards zero and
leave at least $\iota=10^{-11}/(n+1)^2$ of slack in each coordinate,
with changes at most $2\iota$. This adds at most $2n\iota$ to
the answer. For $z^0=0$ retain zero. If a sphere is needed, store
\[
                 u=\sqrt{D_0}\,v/\|v\|,\qquad v\perp z^0
\]
with $v$ rational. An initial direction is obtained by pairing
indices with $|z_i^0|\le1/4$. There are more than $.84n$ such
indices since $\|z^0\|^2<.01n$. On each pair use a perpendicular
vector of maximum absolute entry one, or $(1,0)$ for a zero
pair, and set other entries to zero. Then $\|v\|^2\ge.4n$,
so the starting coefficients lie in the cube.

The operator test in \eqref{eq:joint-start} is the rational
positive definiteness test
\[
        C_a^2\|v\|^2 I-\Big(\sum_i v_i A_i\Big)^2\succ0 .
\]
The trace test is rational since $G$ is even. The excluded indices
are determined by exact comparisons with one square root. To find
a direction use the full upper quadratic form of the combined
objective on the rational subspace perpendicular to $v,z^0$ and
vanishing on the excluded indices. Include the nonnegative
term $6\cdot10^{16}(T-M')_+(\mathrm dT)^2$ in that form.
The smaller subspace of Section~\ref{sec:angular} witnesses its
negative eigenvalue on this larger space. Thus the two derivative
constraints need never be solved numerically. Apply the preceding
quadratic form and orientation tests, with no truncation.

In a full normalized step along $w$ the new coefficient vector
is a convex combination of $z^0$ and $z+lw$. The weight on $z^0$
is $1-(1+l^2\|w\|^2/D_0)^{-1/2}\ge l^2/(16n)$, so each coordinate
has slack at least $\iota l^2/(16n)$. Approximate the new $u$ by a
dyadic vector, project exactly onto $(z^0)^\perp$ and keep the
result as the next $v$. The projection is rational and nonexpansive,
and normalization changes the approximation error by at most a
factor of two since the target already has the prescribed norm.
An error below $B^{-20}$ in the final $u$ thus preserves feasibility
and costs at most $B^{-19}$. The direction has polynomial bit
length depending only on the grid and $z^0$. This prevents a
growing tower of square roots. At termination make the same
small rounding into the cube to begin the main descent.

\subsection{Exact finite comparisons}\label{app:powers}

For $4\le n\le36$ let $b$ be the largest saving applicable in
Theorem~\ref{thm:main} and set
\[
    T=10^{-6}\lfloor5\,774\,400\sqrt n\rfloor-b,\qquad
    L(f)=f(T)-n\,2^{-n}\sum_{j=0}^n\binom nj f(2j-n).
\]
All $T$ are positive. First try $f=x^4,x^6,x^8$ in that order
and take the first with $L(f)>0$. Exactly eight sizes remain.
For each of them use the indicated $\delta$ and $m$.
\[
\begin{array}{c|rrrrrrrr}
n&4&18&25&29&30&33&34&35\\\hline
\delta&1&0&1&0&0&1&0&0\\
m&2&3&4&7&3&18&6&3
\end{array}
\]
For $0\le i,j<m$ put $\ell_{ij}=4+2(\delta+i+j)$,
$P_{ij}(x)=x^{\ell_{ij}}/\binom{\ell_{ij}}4$, and
$B_{ij}=L(P_{ij})$. Each $B$ has a positive direction. To
reproduce this check, start at the top left, taking Schur
complements of successive negative diagonal pivots. The last
pivot is positive. Back substitution gives a rational vector $v$
with $v^\top Bv>0$. Now
\[
 f(x)=v^\top P(x)v,\qquad
 f^{(4)}(x)=24x^{2\delta}\Big(\sum_{i=0}^{m-1} v_i x^{2i}\Big)^2,
 \qquad L(f)=v^\top Bv>0 .
\]
Thus all three conditions used in Section~\ref{sec:finite-alg}
hold. Any such $v$ works. The companion code uses short integer
vectors and checks the final inequalities directly. For example,
at $n=4$ one can take $v=(10,-1)^\top$.

\lead{Bit lengths}
The degrees in both finite algorithms are bounded. In the square
case the coefficients after $j$ scalar translations are integer
combinations of the initial coefficients, with multipliers bounded
by a constant times $(1+j)^{74}$. This follows by expanding
$\mathbb E f(x+Z_j)$. In the fractional case use the rational
number $\theta^2=r/N$ directly. For either rule clear common
denominators before comparing traces. The bit length of a common
denominator is at most the sum of the bit lengths of the individual
denominators. All matrix powers have bounded degree in the
current sum. Thus all comparisons have polynomial bit cost.
The optional piecewise cubic score is unnecessary for this argument.

\lead{Final choices in large dimensions}
For the final nine signs compare the 512 operator norms
to absolute accuracy $10^{-9}$ by bisection using rational
semidefinite tests. For the last three in the shifted problem
use nearest signs.

\lead{The input}
For real square inputs the same construction can start by
rounding each entry symmetrically to absolute error $\delta_1$
and dividing the matrix by $1+n\delta_1$, with
$\delta_1=10^{-12}/(n+1)^4$. This gives rational contractions
within $2n\delta_1$ of the originals in operator norm. Binary
search on $[-1,1]$ suffices. For the shifted problem round the
starting coordinates into $[-1,1]$ to absolute error $\delta_1$
as well. Since $|\varepsilon_i-z_i^0|\le2$, the extra signed
error is at most $(4n^2+n)\delta_1$. For $n\le3$ one
can simply take arbitrary signs. In large dimensions all these
errors fit since
\[
      5.774402300224+2\cdot10^{-7}+10^{-8}<5.774403 .
\]
This proves Theorem~\ref{thm:main} by arithmetic and comparisons
and gives a polynomial bit bound for rational data.

For Theorem~\ref{thm:long} carry out the linear-dependence reduction
on the original input before any rounding. For rational data
the fractional coefficients in an independent active list solve
a linear system whose right side is the original sum for the
prefix minus the fixed signed terms. It has polynomial bit size
in the input length, as do the coefficients by Cramer's rule.
A dependence update is a single rational elimination and a
first-face step, so its intermediate bit lengths are polynomial
as well. This completes the bit bound for long families.

\clearpage
\section{Scalar verification for the general bound}\label{app:tests}

This appendix gives the intervals, substitutions and rounding rules
for reproducing the scalar inequalities. It suffices to verify the
displayed signs. The choice of subdivision is immaterial. A reference
implementation uses integer arithmetic throughout.

\subsection{Two elementary procedures}
\lead{Bernstein coefficients}
To check a polynomial $P(x)$ of degree at most $d$ on $[l,r]$,
substitute $x=l(1-t)+rt$ and expand in
$\binom dj(1-t)^{d-j}t^j$. Nonnegative coefficients imply
nonnegativity. Equivalently, if the new power coefficients are
$a_i$, test
\[
             \sum_{i\le j}a_i\binom ji/\binom di
                  \qquad(0\le j\le d).
\]
For a box use this operation in each variable. Subdivide at the
midpoint if necessary. For rational functions the same procedure
bounds the quotient by the extreme ratios of corresponding
coefficients when all denominator coefficients are positive.
A zero denominator coefficient is harmless for an upper bound
if its numerator coefficient is nonpositive.

\lead{Intervals with first derivatives}
Use interval endpoints in $10^{-12}\mathbb Z$, rounding products
and quotients outwards by integer floor and ceiling, and square
roots by integer square roots. An uncertain denominator triggers
subdivision. Along with each expression enclose its value at the
box centre and its partial derivatives on the box. Intersect the
direct interval with
\[
 f(x_0,y_0)+(X-x_0)\,\partial_x f(X,Y)
                 +(Y-y_0)\,\partial_y f(X,Y) .
\]
This follows by varying one argument at a time. At a maximum or a
minimum use the hull of the possible branch derivatives. The
piecewise formulas are locally Lipschitz wherever this procedure
is used. Near $q=1$ evaluate polynomials in $1-q$ by the binomial
formula. Bisect a coordinate with the larger derivative bound
times interval length when a sign is undecided. All tests in a
part must hold on every final box.

For a positive argument of a logarithm reduce by powers of two
to $1\le y\le2$, then sum $2\sum_{j=0}^{15}t^{2j+1}/(2j+1)$
with $t=(y-1)/(y+1)$. The tail is at most
$2t^{33}/(33(1-t^2))<10^{-12}$. Use the same formula for
$\log2$. At zero extend $x\log x$ and $x^2\log x$ by zero.
For the first expression split the range at its minimum if needed.
For the second use the continuous derivative $x+2x\log x$.

\subsection{The width, the two maps and the scale}

Use $0\le q\le1$ throughout, taking continuous limits in the
scalar tests at zero. In particular use $\ga,\ g$ in place of
$\ha/q,\ h/q$. The six parts of \texttt{base.cpp} are as follows.
\begin{center}
\begin{tabular}{@{}clrr@{}}
\toprule
Part& Main comparisons & Final boxes & Depth\\
\midrule
0& Parameters, derivative of $W$, \eqref{eq:quadratic} &1,552&14\\
1& Shift, metric, end values, \eqref{eq:tail}, \eqref{eq:linear} &1,510&15\\
2& \eqref{eq:cubic}--\eqref{eq:lift}, \eqref{eq:convex}, minimum of $\psi$ &72,623&25\\
3& Both image inequalities in \eqref{sc} &410,165&30\\
4& Row slopes \eqref{eq:ab}, \eqref{eq:low-r} &81,769&19\\
5& Costs in \eqref{eq:netcubic} and \eqref{eq:netquadratic} &572,800&32\\
\bottomrule
\end{tabular}
\end{center}

\lead{One-variable comparisons}
The first two parts check the strict scalar signs in the definitions,
including $J_0,k',k-\chi/4$, the cutoff ordering, \eqref{eq:gain},
the positivity of $e,\overline C,D_*$, the slope and tail conditions,
and $W'>0$, $W-qW'>0$. To check the derivative of $\psi$ at $h$,
divide by $q$. For \eqref{eq:linear} use each maximum as written.

\lead{Two-variable comparisons}
Take $0\le v\le1$. For \eqref{eq:cubic}, \eqref{eq:line},
\eqref{eq:lift} respectively insert
\[
       r=h+(1-h)v^2,\quad c_-+(c-c_-)v^2,\quad h+(c_--h)v^2 .
\]
Test both choices of $N_b$. In the middle interval for $\psi$
take $x=(B-1)v$ and test $(1+x)(\psi+\epsilon_0)/\ha^2$.
In \eqref{eq:convex} take $v=h/r$. In \eqref{sc} take
$y=1-(1-c)v^2$, multiplying the first inequality by $yv^2$
and the second by $v^2$. Use
\[
 q^2\log(y/h)=q^2\log(y/g)-q^2\log q .
\]

\lead{Testing the slopes}
At fixed $\DD$ both $A_V$ and $A_B$ increase with $r$ and at
fixed $r$ decrease with $\DD$. For $A_V$ this follows from the
two monotonicities after \eqref{eq:Gclip}. Use affine interpolation
in $r$ between the successive cutoffs $\ha,h,h_2,r_0$, with the
exact $\DD$ on the first two intervals. On the last interval
$\DD=\wh+\kappa(1-h/r)$ is concave. Use the lower chord for the
first $1/128$ and the exact function thereafter. For
\eqref{eq:low-r} above $h$, end this subdivision at
$c$ and start the concave part at $\min(c,h_2)$. Where using a
lower chord for $\DD$, use an upper bound for $\DD$ in the
subtracted allowance. Through $\ha$ the constant denominator makes
the upper endpoint sufficient. In \eqref{eq:Gclip} one may replace
$y<.1$ by $.1$, since the positive part then vanishes.

\lead{Testing the cost}
For \eqref{eq:netcubic} take $r=c+(1-c)v^2$ and for
\eqref{eq:netquadratic} take $r=c+(2-c)v$. Evaluate
\eqref{eq:pricey} and \eqref{eq:mix} as specified in
Section~\ref{sec:slope}. The denominator $P_0$ in the choice of
$\gamma_s$ can be replaced by $\max(P_0,.1)$ in the second
candidate. Indeed $S_{\max}\ge b_c/2>.3$, while the first candidate
is less than one. This avoids dividing by zero.

\subsection{The integrated price}\label{app:integral}

The reward checks use 200,000 equal intervals, each contained in a
single linearity interval of the schedules. Check
$\Lambda>1,\ C_\lambda>1/16$ and \eqref{eq:smallx} by multiplying
the latter by $\rr$ and clearing the positive denominator of its
second term. Where both schedules vanish at an endpoint, check
the other endpoint with the same upper bound on the multiplier.
For \eqref{eq:largex}, the ratio $\epsilon/\rr$ lies between the
endpoint ratios, ignoring a common zero. Use the nonnegative
upper bounds from these intervals for the two positive parts.
At $\epsilon=0$ the inverse estimate already holds directly.

For the integral of $W$ use 50,000 right endpoints since $W'>0$.
On each reward interval bound
$\max_{0\le x\le\fa}(c_1x-c_2x^2)$ using the upper endpoints for
$c_1,\fa$ and the lower endpoint for $c_2$. Check the two endpoints
and the vertex when applicable. This gives lower sums for
$(W-\Pi_W)/a_0$. Integrate the scale polynomials by their exact
primitives. The resulting bounds are
\begin{align*}
 \int_0^1 S(K+a_+)&\le .640393488874,&
 \int_0^1 W&\le3.419577657477,\\
 \int_0^1(W-\Pi_W)/a_0&\ge .120898756140,&
 a_0\int_0^1S\varepsilon_0&\ge .007687174230 .
\end{align*}
Combining with the starting price and rounding outwards,
\[
 \begin{aligned}
 2.296468875943+C(1)
 &\le 2.296468875943+.640393488874\,a_0+
      3.419577657477/a_0\\
 &\qquad-.120898756140-.007687174230\\
 &\le5.774402300224 .
 \end{aligned}
\]
The short terminal interval uses only the first two rows of the
coordinate schedule. Bound each power $q^i$ there by the interval
$[0,.00094^i]$ for $i>0$. Use $W(0)$ for a lower bound, and for
an upper bound in \eqref{eq:W} use
$T_1\le\tau+\eta/2+\alpha\,\texttt{rDel}(q)$.

\subsection{The starting sphere}
For \eqref{eq:auxpoly} expand the difference in the Bernstein basis
of bidegree $(6,6)$ in $(y,p)$. On a failed test bisect, alternating
$y$ and $p$ starting with $y$. All coefficients are positive on
the resulting 11 rectangles.
For $W_a(1/s)$ split the grid of step $x_a/100$ on $[0,2x_a]$
at $1/.605,1/c,1/h$. Multiply numerator and denominator by $s^2$
or $s^3$ to clear negative powers and bound their quotient by
Bernstein ratios of common degree, the larger of the two degrees.
On $s\ge2x_a$ only $\chi\tau\omega_1/s^3$ remains. Take successive
maxima from right to left to bound $S_a$. For the angular test
use the variable $y^2$, four Bernstein intervals on $[0,1]$
and positive coefficients after translating by one on the tail.

For \eqref{eq:envelope} let $z=v^2$, $X_0=(T_0/x_*)^2$,
$Y_0=(T_0/(x_*-1))^2$. Throughout the interval $x_*\pm T_0v$
both inverse terms are active. Extend the logarithmic formula for
$f$ to $0<y\le c$. It is nonnegative there by $\log u\le u-1$,
and the extension agrees with the original function at $1/x_*$.
In the resulting upper bound on the left of \eqref{eq:envelope}
the affine terms cancel. Combining the two logarithms gives
\[
 \frac{2(\tau+\alpha)}{x_*}\frac{X_0z}{1-X_0z}
 +(2h\alpha+\eta)\log(1-X_0z)-\eta(1-c)\log(1-Y_0z).
\]
Write $L_k(s)=\sum_{j=1}^k s^j/j$. For $0\le s\le1-2^{-14}$,
\[
             L_4(s)\le-\log(1-s)\le L_{10}(s)+10s^{11}.
\]
Indeed the derivative of $L_{10}(s)+10s^{11}+\log(1-s)$
is $s^{10}(110-1/(1-s))$, so its minimum is at an endpoint.
At the right endpoint the polynomial exceeds $9.9>14\log 2$.
Use the lower bound at $X_0z$ and the upper at $Y_0z$, since
$X_0<Y_0<1-2^{-14}$. Subtract the resulting expression from
$a_0dG(v)$ and multiply by $(1-X_0z)/z$ for $z>0$.
The polynomial has positive degree-11 Bernstein coefficients
on $[0,.19325]$ and $[.19325,1]$. At $z=0$ we have equality.

\section{A scalar test combining scale and curvature}\label{app:bands}

We construct $\Psi$ in \eqref{eq:dual-check} for each row of
Appendix~\ref{app:delaydata}. Subdivide in $q$ when any enclosure
is inconclusive. Each accepted subinterval uses a single function
$\Psi$ valid throughout it.

\lead{The middle interval}
Use zero through $\ha$. From $\ha$ to $h$ the lower bound is
$\sigma_l'+(r-\ha)_+\,H(r)$ with
\[
\begin{aligned}
 H(r)={}&(K_g+f_*)\tau(r+\ha)
       -f_*\big[T_1(r^2+r\ha+\ha^2)+(1-\vartheta_A)s_*r^3\big]\\
 &-\frac{B_0(r-\ha)}{(h-\ha)^2}
       +U_0\left[q d_\tau(r-\ha)/r-2\mu\ha^2\tau/r\right].
\end{aligned}
\]
Here and below the fourth row omits $f_*,B_0,G$ and all
second-map costs. This formula uses the middle-interval cost
from \eqref{eq:low-r} and the shift in \eqref{eq:shift}.
Take 440 equal parts between the lower endpoints of the enclosures
of $\ha$ and $h$, rounded down to the fixed mesh. Put the lower
bound on each part at both endpoints. If $\ha$ lies inside the
cell then use the positive part as written.

\lead{The remaining radii}
Use the grid
\[
 h_{\min}+(2-h_{\min})\frac{j(n_*+9j)}{10n_*^2},
       \qquad n_*=430,\quad 0\le j\le n_*,
\]
rounded down, where $h_{\min}$ is the lower endpoint of $h$.
The first cell must contain the entire enclosure of $h$.
Evaluate $N+Z_1$ at the midpoint using the formulas above $h$.
Enclose the derivative on the cell. Subtract an upper bound on
$Z_1$ throughout. Use the upper derivative to estimate the left
endpoint from the midpoint and the lower derivative for the right
endpoint. Their chord is a lower bound since the minimum of
two affine functions is concave. In the first cell also use the
middle formula on the enclosure of $h$ to cover the other branch.
At each shared endpoint keep the smaller height.

For $Z_1$ use \eqref{eq:pricey}, the zero-cost criterion,
\eqref{eq:local} where applicable, and \eqref{eq:mix} with
fractions $1/3,2/3,.77$ of a lower bound on the slope. Indeed one
may replace the target slope by its lower bound before interpolating,
since $(S_*)_{rr}\ge0$. The fraction multiplying the cost increases
with $A_V$ and can use an upper bound on it.

For $r\ge2$ the shift is zero, the mask is constant and the cost is
constant. Include the right-hand cost at two. The polynomial part
$N+U_0 B_g$ is quadratic with positive leading coefficient. Its
derivative is bounded below by its value at two, including the
term $-2G$. In $-B_g'$ (derivative in $r$), multiply $q d_\tau$
and $q d_\alpha$ by the intervals
$[1-\ha^2/4,1]$ and $[(1-h/2)^2,1]$ respectively.
The rest is bounded below by
$-(\mu\ha^3\tau)_+/2-(\mu_\alpha h^2\alpha)_+$
since $2(r-h)/r^2\le1$. This gives a positive lower derivative
bound for the tail.

\lead{A convex function below the radius bounds}
Check that all heights are nonnegative and include the origin.
Take the lower convex hull of the vertices in their order on the
radius axis. Use the lines of its edges until a slope reaches the
lower derivative bound on the tail. At that edge use the capped slope
through the left vertex and stop. Each line lies below $N$.
Rounding its slope down by less than $10^{-12}$ and lowering its
height at the anchor by $2\cdot10^{-12}$ preserves the assertion
on $[0,2]$ and on the tail. The maximum of zero and these lines is
the required convex nondecreasing function.

\lead{Checking the image argument}
Below $c_-$ use zero. On $[c_-,c]$ use the linear ramp above
$\omega$ and check on each of twelve equal parts that one line at
the left endpoint, evaluated at $T_0$, dominates the ramp cost at
the right endpoint. On $c\le y<1$ it suffices to find one line
$sT+d_0$ dominating $\mathcal I(y,T)$ for all $T\ge T_0$.
Put $p_y=(1-y)yu(y)=\eta(y-c)$. The minimum difference multiplied
by $1-y$ equals
\[
 \begin{aligned}
 &(1-y)\,[sT_0+d_0-\mathcal I(y,T_0)]\\
 &\qquad-\left(\sqrt{U_0 l_1p_y}-
                  \sqrt{T_0(K_Lp_y+s(1-y))}\right)_+^2.
 \end{aligned}
\]
Indeed minimize $A(v-1)+B(1/v-1)$ on $v=T/T_0\ge1$.
Subdivide $x=(1-y)/(1-c)$ on $[0,1]$ and handle the logarithm
using $x\log x$ at zero. A positive lower bound for one line
on each subinterval suffices, regardless of how that line is
found. These tests certify \eqref{eq:dual-check}.

\clearpage
\section{Small sums of squares}\label{app:variance}

We prove Theorem~\ref{thm:variance}. The extra information concerns
the sum of the squares on the \emph{original} set. A subset can have
far higher variance per matrix. We therefore recompute its variance
at every stage. To retain some of the original saving we use a reward
built from $I-A_i^2$, with a coefficient that vanishes exactly at
both signs. This reward does not change when a sign is deleted.

Write $v=Un$, with $U\in\{1/2,11/20,3/5\}$, and $N_0=20\,000\,000\,000$.
First suppose $n\ge N_0$. For $m\ge1$ remaining indices $\I$ use
\begin{equation}\label{eq:v-scale}
 \begin{gathered}
  t=\max\{1,\|\sum_{i\in\I}A_i^2\|_{\op}\},\qquad
  t_0=\min(m,v),\qquad q=\sqrt{t/v},\quad p=\sqrt{t_0/v},\\
  x=m/t_0,\qquad y=t/m,\qquad z=t/t_0=xy .
 \end{gathered}
\end{equation}
Here $1\le t\le t_0$, $1\le x\le2$, and $z$ without a subscript
denotes the ratio in \eqref{eq:v-scale}. The matrix $X$ includes
all frozen contributions. The width uses the new data in
Section~\ref{app:vdata}. We first record precisely which estimates
on that width we use.

\subsection{The spectral estimates}\label{app:vspectral}

Retain $K=1.0005$ and $\delta=.999$. Use the following
specialization of Sections~\ref{sec:potential}--\ref{sec:scale}.
The two radial cutoffs coincide, $h=\ha=qA/\sigma$, and
$0<\mu<K$. In \eqref{eq:shift} take $s_0=1$, $p_*=p_0$ and
$\Delta_0=\Delta$, so $L_0$ is constant up to $h$. Take $\tv=1$.
Use $c_-=c(24+c)/27$ and a linear ramp on $[c_-,c]$.
This preserves \eqref{pair}, since
$27/(3-c)\le(1+\sqrt{2(1+1/(1-c))})^2$ for $0\le c\le1/2$,
so the new ramp dominates the previous one. Indeed
$\sqrt{2(1+1/(1-c))}\ge2+c/2$ by squaring, so the right side
is at least $9+3c+2c^2$, which suffices.

Use the same discount on both $\mathcal E_A,\mathcal E_D$,
namely $\vartheta=\texttt{gain}(q)$, allowed by \eqref{eq:gain}
and concavity of $F_1$. Thus $e=\vartheta\eta/2$ and
\[
 T_1=\wh-e+(1-\vartheta)\Delta,\quad
 R_0=\frac{2T_1q(A/\sigma)^3}{dU},\quad
 W=\frac{2(1+R_0)}{A(1-c)J_0},\quad f_*=\frac{J_0}{d(1+R_0)}.
\]
Indeed $2nT_1h^3=dtR_0$ since $t=Unq^2$. The normalization
$dAW=\ell/f_*$ is unchanged.

\lead{Width and fee}
The compactness, stationarity and deletion proofs use only
$\sum B_i^2\preceq I$, which holds at the actual $t$ and all the
way up to $v$. With $s_i=(Q^{-1})_{ii}-1$ and $u_i=z_i^2$,
\eqref{eq:metriccost} gives
\[
             \overline{(1-u_i)s_i}\le dt/(4m\lambda(q)^2).
\]
Here bars denote averages on $\I$. Decreasing the scale from
$t'$ to $t$ for this set costs at most
$a_0\sqrt v\int_{\sqrt{t/v}}^{\sqrt{t'/v}}KS$. Indeed
\eqref{eq:convex} and \eqref{sc} hold with $B=1$, $a_+=0$,
and $\psi$ has nonnegative derivative at $h$. In the proof of
\eqref{target} use $\alpha_0=1$, since both spectral weight sums
are at most one by covariance. This gives
$F-\xi F'\le Kdt$. The prefactor in \eqref{deriv} now uses $v$
in place of $n$. To pass to the minimized value, use the fixed
inner pair as an upper comparison at the new scale. Equivalently,
the value plus $a_0\sqrt v\int_0^q KS$ is nondecreasing.
To see this last claim on any compact admissible interval, add
$\epsilon q$ and minimize jointly with the inner variables. At a
minimum away from the left endpoint the fixed-pair left derivative
would be strictly positive. Let $\epsilon$ decrease to zero.

\lead{Directions}
Use any orthonormal eigenbasis $w_j$ of $\A^*\A$. Put
\[
 a_j=\|\A w_j\|^2,\quad l_j=\mathcal E(w_j)/a_j,\quad
 b_j=\|\B\A w_j\|^2/(\ell a_j),\quad T_j=1-\vartheta l_j .
\]
Use $l_j=b_j=0$ for $a_j=0$. As in \eqref{eq:corner}--\eqref{dirs},
$0\le l_j<1$, $T_j\ge(1-\rho l_j/3)^3$, and
$\mathcal Y=\rho^2\|\B\|_{\HS}^2/\ell\ge\rho^2\sum_j b_j$.
The upper bound on the spectral second variation along $Jw_j$,
multiplied by $ad\sqrt t$, is $\ell a_j(1+b_j-l_j)$.
We need
\begin{equation}\label{eq:v-maps}
 \ell\mathcal C<dAW(q)(tj_0-\mathcal Y),
                 \qquad \mathcal C=\sum_j T_j a_j .
\end{equation}
This is \eqref{combined} with no row deficit. We give the changes
needed to establish it.

\subsection{A second-map estimate for the variance profiles}

\lead{Changing the scalar inverse}
In this subsection use $w=\texttt{w2}(q)$, $\beta=1/2+w$,
$\sigma_*=(501+292w)/500$ and $b=\beta\lambda^2$. Suppress one
sign and set
\[
 H=R\DD(R),\quad S'=R^{1/2}VR^{1/2},\quad
 F'=R^{1/2}V_BR^{1/2},\quad N=H+S',\quad C=H(H+bI)^{-1}.
\]
Replace the clipped functions in \eqref{eq:exchange} by
\[
 d_b(x)^2=1/x-x/(x+b)^2,\qquad 2a_b(x)=1/x+x/(x+b)^2 .
\]
Indeed $d_b$ decreases since $d_b^2=b/[x(x+b)]+b/(x+b)^2$,
and $xd_b(x)$ increases since its square is $b(t+t^2)$ with
$t=x/(x+b)$. These are precisely the properties used in
\eqref{eq:exchange} in addition to $d_b^2\le1/x$. Before the
normalization in \eqref{bmap} this gives
\[
 \|\mathcal T\|_{\HS}^2\le
 \lambda^2\tr(a_b(N)F')+\tfrac12\tr(d_b(N)S'd_b(N)S').
\]
Put $P=S'^{1/2}N^{-1}S'^{1/2}$ and
$Q'=S'^{1/2}(N+bI)^{-1}S'^{1/2}$. For $t=x/(x+b)$, $u=y/(y+b)$,
\[
 xy\,d_b(x)d_b(y)=b\sqrt{tu(1+t)(1+u)}
                       \le b((t+u)/2+tu),
\]
since the difference of squared sides after division by $b$ is
$(t-u)^2/4$. Multiply by the squared entries of $S'$ divided by
$xy$ in an eigenbasis of $N$ to bound the last trace by
$b\tr(PQ'+Q'^2)$. As $x/(x+b)^2\le1/(x+2b)$, the result is
\begin{equation}\label{eq:v-double}
\begin{aligned}
 \frac{\rho^2}{2\eta}\|\mathcal T\|_{\HS}^2
 \le \zeta_0\Big\{&
 \tr\big[(H^{-1}+(H+2bI)^{-1})(F'-S')\big]\\
 &+\tr\big[P+N(N+bI)^{-2}S'+\beta(PQ'+Q'^2)\big]\Big\}.
\end{aligned}
\end{equation}

\lead{The mixed trace}
Set $A'=H^{-1/2}S'H^{-1/2}$, $B'=A'^{1/2}CA'^{1/2}$,
$\widehat B=C^{1/2}A'C^{1/2}$, $\pi(t)=t/(1+t)$ and
$Q''=\pi(\widehat B)$. We may assume $S'$ invertible in the second
trace by continuity. The polar decomposition
$H^{-1/2}S'^{1/2}=A'^{1/2}O$ gives
$P=O^\top\pi(A')O$ and $Q'=O^\top\pi(B')O$ by
$X^\top(I+XX^\top)^{-1}X=\pi(X^\top X)$.
Also
\[
 \tr(N(N+bI)^{-2}S')=\tr(CQ''+(I-C)Q''^2).
\]
Indeed subtract $b\tr((N+bI)^{-1}S'(N+bI)^{-1})$ from $\tr Q'$,
factor $H+bI$ out of $N+bI$, and use $b(H+bI)^{-1}=I-C$.

Let $a,d'$ run over eigenvalues of $A',B'$, with weights the
squared overlaps of their eigenvectors. Put $p'=\pi(a),v'=\pi(d')$
and $z'=d'/a$. The weighted sum of $z'f(v')$ is
$\tr(A'^{-1}B'f(\pi(B')))=\tr(C f(Q''))$ by cyclicity and
$B'f(\pi(B'))=A'^{1/2}C^{1/2}f(Q'')C^{1/2}A'^{1/2}$.
Thus the second trace in \eqref{eq:v-double} is the weighted sum of
\[
        p'+z'v'+(1-z')v'^2+\beta(p'v'+v'^2).
\]
For $f_k(t)=\sum_{j=1}^k t^j$ this summand is at most
\[
          (1-w)f_3(p')+w f_5(p')+\sigma_* z'v' .
\]
To check the inequality it suffices to take $w=0,1$ in turn, with
$k=3,5$. Multiply the difference by $p'(1-v')$ and use
$z'=v'(1-p')/[p'(1-v')]$. Dropping primes, check nonnegativity of
\[
 \left[\sum_{j=2}^k p^j-(1+\beta)v^2-\beta p v\right]p(1-v)
        +(\sigma_*-1+v)v^2(1-p).
\]
Substitute $(p,v)=(s,st)$ and $(st,s)$ and divide by $s^2$.
Bernstein conversion and bisection in alternating variables
give $1+6$ boxes for $k=3$ and $14+2$ for $k=5$.
The trace is therefore bounded by
\[
  (1-w)\tr f_3(\pi(A'))+w\tr f_5(\pi(A'))
                        +\sigma_*\tr(C Q'') .
\]

\lead{Linear estimates in the two spectra}
For $0\le u\le1$ take $p_k(u)\in[0,1]$ solving
\[
 u^2=(1-p_k)^2\sum_{i=0}^{k-1}(i+1)p_k^i
                 =1-(k+1)p_k^k+kp_k^{k+1}.
\]
The right side decreases from one to zero. It is the derivative
of $f_k(\pi(x))$ with $p_k=\pi(x)$. Its tangent inequality is
$f_k(\pi(x))\le u^2x+L_k(u)$, $L_k(u)=k p_k^{k+1}$.
For $k=1$ use $L_1(u)=(1-u)^2$. At radius $r$ put
\[
 C_r=\frac{r\DD(r)}{r\DD(r)+b},\qquad
 A'_V(r)=\frac{\zeta_0(1+\sigma_* C_r^2)}{\DD(r)},\qquad
 A'_B(r)=\zeta_0\left(\frac1{\DD(r)}+\frac1{\DD(r)+2b/r}\right).
\]
Take $u=1$ through $r_0$, then
$u=\min(1,(1-r/2)_+\sqrt{\chi/A'_V(r)})$. Put
\[
 t'=(1+\tfrac{33}{20}(1-u))^{-1},\quad
 u_B=ut',\quad u_A=\min\{1,u\sqrt{1+\sigma_*C_r^2(1-t'^2)}\}.
\]
Then $u_A^2+\sigma_* C_r^2 u_B^2\le(1+\sigma_* C_r^2)u^2$.
Apply the tangents with slopes $u_A^2,u_B^2$ to $A',\widehat B$
on this unit eigenvector of $R$. Their diagonal entries equal
the diagonal entry of $V$ times $1/\DD(r),C_r/\DD(r)$, respectively.
Thus the coefficient on $V$ is at most $A'_V(r)u^2$.
The coefficient on $V_B-V$ is at most $A'_B(r)$, and the cost is
\[
 \mathcal Z(r)=\zeta_0\big[(1-w)L_3(u_A)+wL_5(u_A)
                              +\sigma_* C_r(1-u_B)^2\big].
\]

\lead{Closing the spectral estimate}
The scalar checks give $A'_V(r)\le\chi(1-r/2)^2$ through $r_0$
and $A'_B(r)\le\chi$ throughout. Up to $r_0$ use the same chord
procedure as in Appendix~\ref{app:tests}. Both coefficients increase
with $r$ at fixed $\DD$ and decrease with $\DD$ at fixed $r$.
For $A'_V$ the latter derivative has sign
$-1+\sigma_* C_r^2(1-2C_r)<0$. Beyond $r_0$ check $A'_B$
at the endpoints in $1/r$ by convexity. The cost vanishes up to
$r_0$ and the coefficient on $V$ is at most $\chi(1-r)+kr^2$.
Use $\tr V_B\le\tr U_s$ by covariance in place of the count
bound. This proves \eqref{eq:second-bound} with $b'_0=0$.

For the first map take \eqref{amap}, drop its last nonpositive
term and omit the loss improvement. Thus use $G=D_*=0$,
$J_z=0$, $p_V=1$, $k'=k$. In \eqref{eq:majorant} the tangent
$L_*$ already dominates $\eta\chi(1-c/y)$ on $y\ge c$.
Use \eqref{eq:quadratic}--\eqref{eq:lift} with $\gamma_m=0$,
$B_0=\overline C=0$ and the common cutoff.
In \eqref{eq:linear} both linear coefficients $l_i$ are positive.
In \eqref{eq:netcubic} and \eqref{eq:netquadratic} start at
$r_0> \max(c,h_2)$, since the cost is zero before it.
Above two replace $2D_*/c$ in \eqref{eq:tail} by
\[
 \mathcal Z'(2)=\frac{\zeta_0\sigma_* b(\wh+\kappa)}
                         {(2(\wh+\kappa)-\kappa h+b)^2},
\]
which dominates the derivative on the whole tail.
This proves \eqref{image}, hence \eqref{eq:v-maps} by the
same summation as in \eqref{combined}.

All signs for these replacements are checked by the six interval
comparisons of Appendix~\ref{app:tests}, with the formulas just
given. In the cost, enclose $p_k(u)$ by bisection using the
factored polynomial. For $0<u<1$ the derivative of $L_k$ is
$-2p_k\sqrt{\sum_{i=0}^{k-1}(i+1)p_k^i}$. Extend $L_k$ by zero
above one. The checker in \texttt{variance/geometry.cpp} obtains
the following numbers of final boxes.
\[
\begin{array}{c|rrrrrr}
 U\backslash\text{part} & 0&1&2&3&4&5\\ \hline
 1/2&534&382&3699&39430&11783&18714\\
 11/20&540&215&3398&27918&5666&11959\\
 3/5&569&268&3380&23646&5912&10256
\end{array}
\]

\subsection{A reward for unused variance}

For $u\in[0,1]$ put $D(u)=(1-u)(1-.27u)$,
$J_D(u)=(1-162u/127)_+$ and $d_0(b)=D(b^2)$. Then
\[
 -d_0''(b)/2\le1.27J_D(b^2),\qquad
            d_0'(b)^2\le9/4,\qquad J_D(u)\le D(u).
\]
Indeed $-d_0''(b)/2=1.27-1.62b^2$, the maximum of
$u(2.54-1.08u)^2$ is below $9/4$ and $162/127>1.27$.
Use $R_i=I-A_i^2$ and put
\[
 H=\sum_{i\in\I}D(u_i)R_i,\quad L_D=20000,\quad R_D=16L_D,
 \qquad C_D=n/125 .
\]
For $a'<\lambda_{\min}(H)$ define
\[
 G(H,a')=a'-\frac{R_D^{16}}{15}\tr(H-a'I)^{-15},
 \quad s(H)=\max_{a'}G(H,a'),\qquad \mathcal D=(s(H)-C_D)_+ .
\]
The reward is unchanged on deleting a sign. We subtract
$\nu\mathcal D$ in the minimization, where
\[
          p_*'=\frac{W(1)}{2a_0\sqrt v},\qquad
          \beta=.42,\qquad \nu=\frac{\beta}{1.27}p_*'.
\]

\lead{Approximation and attainment}
The maximum exists since $G$ tends to minus infinity at each
endpoint. For $\|H'-H\|_{\op}\le b$, shifting $a'$ to $a'-b$
gives $G(H',a'-b)\ge G(H,a')-b$ by eigenvalue monotonicity.
Thus $s$ is 1-Lipschitz. Write $P_D=(9/2)n/N_0$, so
$n\le P_D^{16}$. Taking $a'=\lambda_{\min}(H)-R_D P_D$ gives
\[
  \lambda_{\min}(H)-\tfrac{16}{15}R_DP_D
                \le s(H)\le\lambda_{\min}(H).
\]
Since the error is below $n/10000$, at the initial zero assignment
\begin{equation}\label{eq:v-credit}
               \mathcal D\ge n(1-U-.0081).
\end{equation}

\lead{The weighted deficit}
Call the reward active when $s(H)>C_D$. In that case fix a
maximizing $a'$, put $T=(H-a'I)^{-1}$ and
$\omega_D=R_D^{16}T^{16}$. Stationarity gives $\tr\omega_D=1$,
hence $0\prec T\preceq I/R_D$. For the eigenvalues $t_j$ of $R_DT$,
\[
 \sum_j t_j^{16}=1,\quad
 16t_j^{15}\le15P_D t_j^{16}+P_D^{-15},\quad
 \sum_j t_j^{15}\le P_D
\]
by the arithmetic--geometric mean inequality. Thus
$\tr(\omega_D H)\le\lambda_{\min}(H)+R_DP_D$.
Since $H\preceq\sum_{i\in\I}R_i$, the smallest eigenvalue of $H$
is at most $m-t+1$. Writing $r_i=\tr(\omega_D R_i)\in[0,1]$ and
using $1+R_DP_D<.01(C_D-1)$ gives
\begin{equation}\label{eq:v-deficit}
 m-t>C_D-1,\qquad
 \sum_i D(u_i)r_i=\tr(\omega_D H)\le1.01(m-t).
\end{equation}

\lead{The local second derivative}
At an inactive point use zero, including at equality. At an active
point use $G(H,a')-C_D$ with $a'$ fixed. Each function minorizes
$\mathcal D$ and agrees at the point, so after subtraction we
have a touching upper bound. Write $E(w)=\sum_i d_0'(z_i)w_iR_i$
and $B_D[w]=\tr(\omega_D E(w)^2)$. This nonnegative form has
trace at most $9m/4$. The second derivative of the local reward
satisfies
\begin{equation}\label{eq:v-deriv}
 \tfrac12\mathcal D_{\rm loc}''[w]\ge
        -1.27\sum_i J_D(u_i)r_i w_i^2-\frac{B_D[w]}{2L_D}.
\end{equation}
Indeed $T'=-TET$ and cyclic permutation give
\[
 G''=\tr(\omega_D H'')-
    R_D^{16}\sum_{j=1}^{16}\tr(T^j E T^{17-j}E).
\]
In an eigenbasis of $T$ use
$x^j y^{17-j}\le(jx^{17}+(17-j)y^{17})/17$
and $E_{il}^2=E_{li}^2$ to bound each trace by
$\tr(T^{17}E^2)\le\tr(T^{16}E^2)/R_D$. This proves
\eqref{eq:v-deriv}. When inactive take $r_i=0$ and $B_D=0$.

\subsection{The coefficient price}
Here $h$ and $L$ are local to the reward, distinct from the
spectral cutoff and the derivative sum, respectively.

Use
\[\begin{gathered}
 \beta=.42,\quad \beta_*=.44,\quad h=.60,\quad
 \gamma(p)=.072(1-p^3),\quad
 P=P_m=\frac{\sqrt{t_0}W(p)}{2a_0m},\\
 L(x)=\frac{1+\beta_*x+\sqrt{(1+\beta_*x)^2-4\beta_*}}2 .
\end{gathered}\]
The larger root $L$ satisfies $L(1)=1$, $1\le L(x)\le x$, $L-\beta_*x=1-\beta_*/L$. Indeed, the defining quadratic has opposite weak signs at $1,x$. Differentiating gives $xL'\le L$ since $L-\beta_*x\ge 1/2$. Thus $L(x)/x$ decreases.

At a given free set choose a global minimizer of
\begin{equation}\label{eq:v-7}\begin{gathered}
 V_t-\mathscr R_m-\nu\mathcal D,\\
 \mathscr R_m=P\left[L(x)Z+\gamma(p)\left(3Z^2/m-h\sum_i u_i^2\right)\right],
 \qquad Z=\sum_i u_i.\end{gathered}
\end{equation}
Here the interval $m\le v$ has $L=1$, and $m\ge v$ has $\gamma=0$. The new rewards are continuous on the box and independent of the width and metric variables, so the compactness argument for existence is unchanged.

We show that a minimizer must hit the boundary. In an interior second derivative test with the optimizing metric and width held fixed, move the fee Hessian to the side of the rewards. Before conjugating by $J$, the normalized lower bound from $\mathscr R_m$ and the negative of the fee, divided by $2P$, is diagonal with entries
\[
 g_i=L(x)+\Lambda s_i+6\gamma(p)(\bar u-hu_i),\qquad
 \Lambda=\frac{\delta a\lambda(q)^2}{d\sqrt t P}
 \ \ge\ x\frac{p}{q}\frac{W(q)}{W(p)}\ \ge\ x.
\]
There is also a positive semidefinite term from $Z^2$, which can be dropped. The inequalities follow from $2\delta a_0^2\lambda^2 A\ge dW$ and monotonic decrease of $W(q)/q$.

When the additional reward is active put
\[
 b=\frac{1.27\nu}P=\beta x\frac{p W(1)}{W(p)}\le\beta x,\qquad
 \tilde g_i=g_i-b J_D(u_i)r_i .
\]
When it is inactive set $\tilde g_i=g_i$. Write $\kappa(p)=(W(p)+pW'(p))/(2W(p))\in[1/2,1]$. The key inverse estimate is
\begin{equation}\label{eq:v-8}
\tilde g_i>0,\qquad
 I_*=\frac1m\operatorname{tr}(J\operatorname{diag}(\tilde g_i)J)^{-1}
     =\overline{(1+s_i)/\tilde g_i}
 \le 1+\kappa(p)(1-z)-.015x(1-y).
\end{equation}
For the inactive case omit the last negative term. The trace identity uses cyclicity and $J^{-2}=Q^{-1}$.

\lead{Upper interval} For $m\ge v$, $g_i\ge L(1+s_i)$, $b=\beta x$ and $L-\beta x>0$. The inactive case follows immediately. For the active case, the chord of $a\mapsto 1/(L-\beta x a)$ on $[0,1]$, then the pointwise bounds on $J_D$ and \eqref{eq:v-deficit}, give
\[
 I_*\le \frac1L+\frac{1.01\beta x(1-y)}{L(L-\beta x)}.
\]
In this expression replacing $1.01\beta/[L(L-\beta x)]$ by $\beta_*/[L(L-\beta_*x)]$ increases the coefficient by at least $.015$. Indeed the difference is at least
$(\beta_*-1.01\beta)/[(L-\beta x)(L-\beta_*x)]$, and each denominator factor is at most one since $x,L\le2$ and $4(\beta_*-\beta)<\beta_*$. The root identity now gives
\[
 \frac1L+\frac{\beta_* x(1-y)}{L(L-\beta_*x)}
  =1+\frac{\beta_*}{L-\beta_*}(1-z)
  \le1+\kappa(1)(1-z)
\]
using $\beta_*/(1-\beta_*)\le\kappa(1)$.

\lead{Lower interval} For $m\le v$ put $e=6\gamma(p)$, $X=\bar u$, $c_i=1-eh u_i$, $C=d/(4\lambda(p)^2)$. By the fee estimate and decrease of $\lambda(q)/q$, $\overline{(1-u_i)s_i}\le C$. The scalar check establishes $h(1+C+e)\le1$, so $w=h/(1-eh)\le1/(1+C)$. First,
\begin{equation}\label{eq:v-9}
\overline{(1+s_i)/g_i}\le1.
\end{equation}
In fact $g_i\ge1+s_i+e(X-hu_i)\ge c_i+s_i$. If $e=0$ or $X\ge h$ the conclusion is immediate. Otherwise,
\[
 \frac{X-hu_i}{1+s_i+eX-ehu_i}\ge
 \frac{X-wu_i}{1+s_i+eX},
\]
by $h(1+s_i)/(1+s_i+eX-ehu_i)\le w$. Split the numerator on the right as $X(1-u_i)+(X-w)u_i$. By Cauchy--Schwarz on the first part and $X-w<0$ on the second, the mean is at least
\[
 X\left[\frac{(1-X)^2}{(1-X)(1+eX)+C}+\frac{X-w}{1+eX}\right]\ge0.
\]
Indeed the numerator inside the brackets after clearing denominators is $(1-X)(1-w)(1+eX)+(X-w)C\ge0$, since $1-w\ge Cw$ and $X-w\ge-(1-X)w$. This proves \eqref{eq:v-9}.

If active, $b=\beta p W(1)/W(p)$. The following two scalar inequalities hold uniformly for $u=u_i\in[0,1]$ as checked below.
\begin{equation}\label{eq:v-10}
c_i-bJ_D(u)>0,\qquad
 1.01\,bJ_D(u)\le (\kappa(p)-.015)D(u)c_i(c_i-bJ_D(u)).
\end{equation}
It follows that the increase in \eqref{eq:v-9} at each coordinate is at most
\[
 \frac{b J_D(u_i) r_i(1+s_i)}{g_i\tilde g_i}
 \le \frac{b J_D(u_i) r_i}{c_i(c_i-bJ_D(u_i))}
 \le \frac{\kappa(p)-.015}{1.01} D(u_i)r_i.
\]
The first inequality uses $c_i\le1$. Applying \eqref{eq:v-deficit} gives \eqref{eq:v-8} because $x=1,\ y=z$.

\subsection{Summing the curvature test}

Let $M(q)=qW(q)$, $r=M(q)/M(p)$, $r_0=\max(r,.45)$. The scalar check proves convexity of $a\mapsto1/M(\sqrt a)$ for positive $a\le1$, via
$2(M')^2+MM'/q-MM''\ge0$. Its tangent at $p^2$ and decrease of $W(q)/q$ give
\[
 1/r\ge1+\kappa(p)(1-z),\qquad r\ge z.
\]
With the orthonormal directions used for \eqref{eq:v-maps}, put
\[
 H_*=\frac{J\operatorname{diag}(\tilde g_i)J}{r_0},\quad
 d_j=w_j^\top H_* w_j>0,\qquad
 e_j=\frac{\nu B_D[Jw_j]}{2L_D P r_0}
\]
where $e_j=0$ when inactive. Then
\[
 \frac1m\sum_j\frac1{d_j}\le r_0 I_*,\qquad
 \overline e\le \frac9{8L_D}\frac{2\beta}{1.27 r_0}.
\]
The first estimate follows from $d_j^{-1}\le w_j^\top H_*^{-1}w_j$. The second uses $J^2\preceq I$, the trace bound on $B_D$, and $\nu/P\le2\beta/1.27$.

There is enough room for the error term,
\begin{equation}\label{eq:v-11}
1-r_0 I_*\ \ge\ \tfrac14(3-\rho)^2\overline e .
\end{equation}
For $r\le.45$, \eqref{eq:v-8} gives $I_*\le 2$, hence the left side is at least $.10$. For $r>.45$ the tangent and \eqref{eq:v-8} give a nonnegative bound, which suffices when inactive. When active they give at least $.015r(x-z)$. If $r<.7$ then $x-z\ge1-r>.3$. Otherwise $x-z=(m-t)/t_0>.00799/.6$ by \eqref{eq:v-deficit}. In each case the lower bound dominates $9\overline e/4$. In the last case the respective bounds are $.000139825$ and less than $.000120$.

The interior test using \eqref{eq:v-deriv} and \eqref{eq:v-7} would imply
\[
 2ad\sqrt t\,P r_0(d_j-e_j)\le \ell a_j(1+b_j-l_j).
\]
With $T_j$ as in \eqref{eq:v-maps} this gives
\begin{equation}\label{eq:v-12}
\frac{\ell T_j a_j}{2ad\sqrt t\,P r_0}
 \ \ge\ 3\rho-\rho^2(1+b_j)-\frac{\rho}{d_j}
             -\frac{\rho(3-\rho)^2}4 e_j .
\end{equation}
To verify it first apply the arithmetic--geometric mean inequality to
\[
 \frac{T_j d_j}{1+b_j-l_j}+\rho^2(1+b_j-l_j)+\frac{\rho}{d_j}
 \ge 3\rho T_j^{1/3}\ge 3\rho-\rho^2 l_j .
\]
Multiply the nonnegative lower bound for the first summand, taking the positive part if necessary, by $(1-e_j/d_j)_+$. The loss is at most $\rho e_j(3-\rho-1/d_j)_+/d_j\le \rho e_j(3-\rho)^2/4$. This argument also applies when $a_j=0$, because in that case $d_j\le e_j$.

Summing \eqref{eq:v-12} and using \eqref{eq:v-11} yields
\[
 \ell\mathcal C\ge 2ad\sqrt t\,P r_0 (m j_0-\mathcal Y).
\]
By \eqref{eq:v-maps} we have $\mathcal Y<t j_0$. Since $2ad\sqrt t\,P r=dA W(q)t/m$, $r_0\ge r$ and $t\le m$, the right side is at least $dA W(q)(t j_0-\mathcal Y)$, contradicting \eqref{eq:v-maps}. Thus every minimizer of \eqref{eq:v-7} has a saturated coordinate.

\subsection{Deletion and total cost}

Delete a saturated coordinate. The extra reward $\mathcal D$ stays
unchanged, and the actual scale can only decrease. The scale costs
of Section~\ref{app:vspectral} telescope, including the initial
adjustment from $v$ to the first actual scale. Their sum is at most
$a_0\sqrt v K\int_0^1 S$.

To bound the cost from $\mathscr R_m$, interpolate the multiplicity of the saturated coordinate linearly from zero to one while the total multiplicity $s$ varies from $m-1$ to $m$. This is done only in the scalar reward \eqref{eq:v-7}. Then $Z'=1$ and $(\sum u_i^2)'=1$. For $s\ge v$, the price in front of $Z$ is $p_*'L(s/v)/(s/v)$, a decreasing function, so
\[
 \frac{d\mathscr R_s}{ds}\le p_*'\frac{L(s/v)}{s/v}.
\]
For $s\le v$ put $p=\sqrt{s/v}$, $G=W\gamma$, and $\Gamma f=f-p f'$. Then
\[\begin{aligned}
 &2a_0\sqrt s\,\frac{d\mathscr R_s}{ds}
\\
 &\quad= W-hG+\frac12\left[
 (-\Gamma W+12G)\bar u+h\Gamma G\,\overline{u^2}
             -3(\Gamma G+2G)\bar u^2\right]\le W-hG .\end{aligned}
\]
Indeed $\Gamma G\ge0$, $\overline{u^2}\le\bar u$, and the scalar check proves $\Gamma W\ge12G+h\Gamma G$. The two branches agree at the join, even when a single deletion crosses it. At the last saturated coordinate $m=1$, $\mathcal D=0$, the width already bounds the final norm, and $\mathscr R_s$ has limit zero at $s=0$. Thus the final reward is covered by the same integral on $0<s\le1$. No scale-zero minimization is used.

Take the initial coefficients zero, scale $v$, $Q=I$ and width $a_0 x_*\sqrt v$, where $x_*$ is the profile entry named $x$. At $q=1$ write $H_0$ for the cutoff parameter named $H$. The resolvents equal $I/x_*$ and their images are bounded above by $I/x_*$ by covariance. As $H_0 x_*<c x_*<1<x_*$, the initial width cost divided by $\sqrt v$ is bounded by $a_0 I_0$, where the following profiles are taken at one.
\[
\begin{aligned}
 I_0 &=x_*+\frac{2}{dU}\left[
 \tau\frac{(1-H_0x_*)^2}{x_*}
 +\alpha\left(\frac1{x_*}-H_0^2x_*+2H_0\log(H_0x_*)\right)\right.\\
 &\hspace{36mm}\left.{}+\eta\left(c\log(cx_*)+(1-c)\log\frac{1-c}{1-1/x_*}\right)\right].
\end{aligned}
\]
The metric fee and $\mathscr R_n$ vanish. Subtract the credit from \eqref{eq:v-credit}, and sum the preceding deletion estimates, changing variables $s=vp^2$ below the join and $s=vx$ above. Writing $D_n$ here for the discrepancy of the present instance gives
\begin{equation}\label{eq:v-13}
\begin{aligned}
 \frac{D_n}{\sqrt n}\le\sqrt U\Bigg\{&
 a_0 I_0 + a_0K\int_0^1 S(p)\,dp
 + \frac1{a_0}\int_0^1 W(p)(1-h\gamma(p))\,dp\\
 & +\frac{W(1)}{2a_0}
 \left[\int_1^{1/U}\frac{L(x)}{x}\,dx
       -\frac{\beta}{1.27}\left(\frac{1-.0081}{U}-1\right)\right]
 \Bigg\}.\end{aligned}
\end{equation}
The exact checks give the following upper bounds. The last row uses the internal rational bounds before decimal display.

\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Price & $U=1/2$ & $U=11/20$ & $U=3/5$\\\midrule
 Initial & 3.1659674632069194 & 3.0691322189447748 & 2.9784047432649452 \\
 Scale & .7782685508149998 & .7648687294605579 & .7515764367179439 \\
 Lower interval & 2.4776836623562035 & 2.5174767909515261 & 2.5593094119528365 \\
 Upper interval less credit & .9067353313208284 & .7797841869273817 & .6663451090996499 \\
 Total times $\sqrt U$ & 5.1821416529206784 & 5.2886853908792087 & 5.3878122464791522 \\
\bottomrule
\end{tabular}
\end{center}
For $n\ge N_0$ the gap from the stated $C_U$ times $\sqrt n$ is strictly greater than twelve in each case.

\lead{Finite dimensions}

For a uniform random signing $Y$, the standard trace recurrence gives
\[
 \mathbb E\operatorname{tr}Y^{2k}\le(2k-1)Un\,\mathbb E\operatorname{tr}Y^{2k-2}.
\]
For $k=1$ use the square sum directly. For $k>1$, condition on all signs except $i$ and denote the two possible sums by $Y_+,Y_-$. The conditional mean of the term $\varepsilon_i\operatorname{tr}A_iY^{2k-1}$ is, by telescoping,
\[
 \sum_{j=0}^{2k-2}\operatorname{tr}(A_iY_+^j A_iY_-^{2k-2-j}).
\]
In the two eigenbases each summand has nonnegative weights equal to squared entries of $A_i$. For $b=2k-2$, use $x^j y^{b-j}\le (j/b)x^b+(1-j/b)y^b$. Summing either coefficient over $j$ gives $(2k-1)/2$. Taking means and summing over $i$ gives the recurrence via the covariance bound.

Consequently $D_n\le\sqrt{Un}\,[n(2k-1)!!]^{1/(2k)}$. Its saving from $C_U\sqrt n$ is concave as a function of $\sqrt n$. The strict endpoint comparisons below therefore suffice. For $n\le3$ use $D_n\le n$. In the other ranges a saving of seven already implies the claimed bound $1+C_U(\sqrt n-1)$.

\[
\begin{array}{c|rrrrr}
 n&4\text{--}5&5\text{--}12&12\text{--}60&60\text{--}10^5&10^5\text{--}N_0\\
 k&2&2&3&7&24\\
 \text{saving}&7&8&12&12&12
\end{array}
\]
This completes the proof of Theorem~\ref{thm:variance}, subject to
the scalar checks detailed below.

\subsection{Parameter tables and the remaining checks}\label{app:vdata}

Here are the data for each profile, in the format of
Appendix~\ref{app:data}, again multiplied by $10^{10}$.
The entry \texttt{var} is $U$. In the starting trial use
$x_*=\texttt{x}$ and $H_0=\texttt{H}$.

\lead{Univariate checks}
Use $\sigma=1/H_0+\int_q^1\mu S$ and the formula for $W$ in
Section~\ref{app:vspectral}. Form $W$ as a quotient $N/D$ of
polynomials by multiplying numerator and denominator by
$dU\sigma^4$. For each sign check clear positive denominators
and use Bernstein coefficients with dyadic subdivision. In particular
check that $N,D$ are positive and that $W,\kappa$ increase and
$W(q)/q,\lambda(q)/q$ decrease. Also check
$2\delta a_0^2\lambda^2 A\ge dW$, the convexity inequality for
$1/M$, the fee inequality $h(1+C+6\gamma)\le1$ and the comparison
$\Gamma W\ge 12G+h\Gamma G$ of the deletion calculation.
For \eqref{eq:v-10} use 64 equal subintervals of $[0,1]$ in $p$.
Bound $b$ by its right endpoint, $\kappa$ below and $\gamma$ above
by their left endpoints. Check the resulting polynomials in $u$
with $1-162u/127$ in place of $J_D(u)$. Where this expression
is negative, \eqref{eq:v-10} with $J_D=0$ holds directly.

\lead{The total}
For the initial cost in \eqref{eq:v-13} use the odd series from
Appendix~\ref{app:tests} through degree 59, with an absolute
tail bound. Integrate $S$ by its polynomial primitive.
Use 4,096 right endpoints for the increasing integrand
$W(1-h\gamma)$ and 4,096 left endpoints for the decreasing
integrand $L(x)/x$. Round upper bounds on square roots upwards
using integer square roots on a grid of spacing $10^{-16}$.
The endpoint moment checks clear the roots by positive powers.
This gives the displayed bounds with rational arithmetic.

\clearpage
\begin{center}
\fontsize{9}{11.4}\selectfont
\setlength{\tabcolsep}{3pt}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
$U=1/2$ & $q^0$ & $q^1$ & $q^2$ & $q^3$ & $q^4$\\
\midrule
\texttt{d}&9788420778&&&&\\
\texttt{H}&3652441406&&&&\\
\texttt{x}&19603081792&&&&\\
\texttt{amp}&10697201867&220000&0&0&0\\
\texttt{a0}&14289166653&&&&\\
\texttt{A}&6641747930&842611948&2789079552&-4322767168&4049327738\\
\texttt{mu}&1105308571&-4834852546&5288375360&&\\
\texttt{tau}&800032524&23351656948&-14512538670&-19657862464&17566843767\\
\texttt{alpha}&264014923051&-443227438780&399052189860&-287556315060&124118113704\\
\texttt{eta}&7681248664&1088536024&-31127583678&48575053508&-18591886603\\
\texttt{c}&250264101&2932958976&-3050973138&6826378576&-2467054370\\
\texttt{k}&116896276&232273748&1898832798&-1603397564&373331280\\
\texttt{rho}&9821493289&671928508&-4751792250&6958510668&-3600181304\\
\texttt{chi}&467467337&929704140&7593601356&-6411640224&1492569201\\
\texttt{m}&1138583493&40324990664&-33302995548&-15643381092&20239116318\\
\texttt{zeta}&4781873610&-10146387820&14386142262&-6224695292&-1545863489\\
\texttt{rDel}&3542563665&-7599138676&11891304624&1182564180&-6875668307\\
\texttt{gain}&6861863760&2091096620&-2911373022&2037919796&-677666504\\
\texttt{r0}&4830995434&353580176&-413736378&541558256&-112703007\\
\texttt{w2}&114257028&5931251000&15063180204&-8381141520&-2793091208\\
\texttt{var}&5000000000&&&&\\
\bottomrule
\end{tabular*}

\bigskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
$U=11/20$ & $q^0$ & $q^1$ & $q^2$ & $q^3$ & $q^4$\\
\midrule
\texttt{d}&9642126700&&&&\\
\texttt{H}&3710641879&&&&\\
\texttt{x}&19236098058&&&&\\
\texttt{amp}&10777220596&220000&0&0&0\\
\texttt{a0}&14131787237&&&&\\
\texttt{A}&6630339285&722615104&3022209144&-4383400740&4008237207\\
\texttt{mu}&1493252258&-5971859164&6019711485&&\\
\texttt{tau}&914812225&23391946220&-12988575000&-23344871676&19665035957\\
\texttt{alpha}&268489172872&-455515770520&416345733684&-306242442948&133568781016\\
\texttt{eta}&7422787431&2221851504&-33053189742&48896250120&-17745082913\\
\texttt{c}&253437565&2961780604&-3218649132&7172010512&-2605956000\\
\texttt{k}&136884394&109723440&2170509864&-1646902008&263233344\\
\texttt{rho}&9879184063&237437372&-3347043294&4744354700&-2390405106\\
\texttt{chi}&547455915&439201456&8681169834&-6586622624&1052547112\\
\texttt{m}&1550536913&40300452428&-35007401340&-12327172416&18221661736\\
\texttt{zeta}&4658371192&-10334639664&17105638842&-11804030616&1497564479\\
\texttt{rDel}&3438271528&-6403984836&8128488774&5583996916&-8615294708\\
\texttt{gain}&6906227071&1594893380&-1352215020&32201920&237513702\\
\texttt{r0}&4849792995&249482084&-495519084&527628184&351102491\\
\texttt{w2}&295779124&5503852164&16169123598&-10036920184&-1965106950\\
\texttt{var}&5500000000&&&&\\
\bottomrule
\end{tabular*}

\clearpage
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}
\toprule
$U=3/5$ & $q^0$ & $q^1$ & $q^2$ & $q^3$ & $q^4$\\
\midrule
\texttt{d}&9495832623&&&&\\
\texttt{H}&3768842352&&&&\\
\texttt{x}&18869114323&&&&\\
\texttt{amp}&10857239325&220000&0&0&0\\
\texttt{a0}&13974407820&&&&\\
\texttt{A}&6618930639&602618268&3255338712&-4444034784&3967147165\\
\texttt{mu}&1881195944&-7108865782&6751047612&&\\
\texttt{tau}&1029591927&23432235488&-11464611324&-27031880896&21763228152\\
\texttt{alpha}&272963422693&-467804102260&433639277508&-324928570832&143019448325\\
\texttt{eta}&7164326199&3355166976&-34978795782&49217446700&-16898279208\\
\texttt{c}&256611029&2990602232&-3386325126&7517642448&-2744857631\\
\texttt{k}&156872123&-12825308&2442184584&-1690401264&153131259\\
\texttt{rho}&9936874836&-197053764&-1942294332&2530198720&-1180628902\\
\texttt{chi}&627444494&-51301232&9768738318&-6761605028&612525024\\
\texttt{m}&1962490333&40275914192&-36711807132&-9010963740&16204207154\\
\texttt{zeta}&4534868774&-10522891504&19825135410&-17383365928&4540992444\\
\texttt{rDel}&3333979391&-5208830992&4365672918&9985429656&-10354921112\\
\texttt{gain}&6950590382&1098690144&206942976&-1973515956&1152693909\\
\texttt{r0}&4868590557&145383984&-577301766&513698080&814908003\\
\texttt{w2}&477301219&5076453336&17275066974&-11692698832&-1137122697\\
\texttt{var}&6000000000&&&&\\
\bottomrule
\end{tabular*}

\bigskip
\end{center}

\section{The bound for common blocks}\label{app:blocks}
\lead{The weighted statement}
Let
\begin{equation}\label{eq:block-weight}
 \kappa=\frac{39}{50},\qquad h_b=1+\kappa(d_b-1).
\end{equation}
We prove Theorem~\ref{thm:blocks} under the hypothesis
\begin{equation}\label{eq:block-budget}
                  \sum_b d_b h_b\le 3200n .
\end{equation}
For $d_b=4096$ the weight is $3195.1$. In fact every block
may have order up to $4102$, and larger blocks are allowed when
the weighted average in \eqref{eq:block-budget} permits them.
Section~\ref{app:block-movement} gives a further improvement when the
images of a vector span a small space.

\lead{The idea}
We use a potential on the coefficient cube as in Reis and Song
\cite[\S3]{rs}, with a coordinate weight motivated by Gu \cite{gu10}.
A diagonal entry of a perturbation contributes one square to the
second derivative. The two entries in positions $(j,k)$ and $(k,j)$
also contribute just one square, since the perturbation is symmetric.
Its coefficient involves two eigenvalues. The next two lemmas explain
how to take advantage of both facts.

\begin{lemma}\label{lem:block-cap}
Let $Q_\alpha$ be a finite family of positive semidefinite forms
on $\R^m$. Suppose $\sum_\alpha Q_\alpha(w)\ge L\|w\|^2$ for all
$w$ in a subspace $V$ and some $L>0$. Then
\[
  L\dim V\le\sum_\alpha
       \min\{\tr Q_\alpha,\,L\rank Q_\alpha\}.
\]
\end{lemma}
\begin{proof}
For each form with $\tr Q_\alpha>L\rank Q_\alpha$, intersect $V$
with its kernel. Each intersection loses at most $\rank Q_\alpha$
dimensions. Sum the given inequality over an orthonormal basis of
the remaining space. The forms removed contribute zero and every
other form contributes at most its trace. Adding back $L$ times
the dimensions lost proves the claim.
\end{proof}

\begin{lemma}\label{lem:block-scalar}
There is a positive rational function $f$ on $(0,\infty)$, tending to
infinity at zero, with $f''\ge0$. Write
\[
 \psi(t)=-tf'(t)-2f(t),\qquad
 D(t,v)=
 \begin{cases}
 (f'(t)-f'(v))/(t-v),& t\ne v,\\
 f''(t),&t=v .
 \end{cases}
\]
For all $t,v>0$ we have $\psi(t)>0$ and
\begin{align}
 (1-f(t)) f''(t)&\le \psi(t), \label{eq:block-diag}\\
 2D(t,v)\big[1-\kappa(f(t)+f(v))\big]&\le\psi(t)+\psi(v). \label{eq:block-pair}
\end{align}
Moreover $6400f(t)<0.09299$ for $t\ge5.092$.
\end{lemma}

Section~\ref{app:block-scalar} gives $f$ and verifies the inequalities.
To see how they enter, let $b,L\ge0$. If $c,F,\Psi\ge0$ and
$c(1-F)\le\Psi$, then
\begin{equation}\label{eq:block-cap}
                    \min\{bc,L\}\le b\Psi+LF .
\end{equation}
For $F\le1$, bound the minimum by $(1-F)bc+FL$. For $F>1$ the
term $LF$ suffices. Thus in bounding a rank-one form we may use
\eqref{eq:block-diag} to pay $Lf(t)$ for a diagonal entry and
\eqref{eq:block-pair} to pay $L\kappa(f(t)+f(v))$ for a whole off-diagonal
pair. Each index belongs to one diagonal and $d_b-1$ such pairs.
This gives \eqref{eq:block-weight}.
Counting the two entries separately at full cost would give weight
$d_b$, limiting the uniform order to $3200$ in this argument.

\newpage
\subsection{Proof of the weighted bound}\label{sec:block-proof}

\lead{Small dimensions}
Suppose $n\le980000$. For independent uniform signs let
$X=\sum_i\varepsilon_i A_i$. In the expansion of $\mathbb E\tr X^{28}$,
only words in which every index occurs an even number of times survive.
Each can be obtained by pairing the $28$ positions and assigning an
index to each pair. Every product of contractions has trace at most
$n$ in absolute value. Hence
\[
  \mathbb E\|X\|_{\op}^{28}\le \mathbb E\tr X^{28}
  \le n\cdot27!!\cdot n^{14} < (5.32\sqrt n)^{28},
\]
where $27!!=1\cdot3\cdots27$ and $980000\cdot27!!<5.32^{28}$.
Some signing works, even without a block restriction.

\lead{The minimum}
Now let $n\ge980000$. Set $\Gamma=0.0857$. We use an even polynomial
$\rho$ on $[-1,1]$ with $\rho(0)=0.093$, $\rho(\pm1)=0$ and
\begin{equation}\label{eq:block-rho}
 \Gamma(1-x^2)\le \rho(x)<1,\qquad
          -\rho''(x)(1-\rho(x))\ge2\Gamma .
\end{equation}
Section~\ref{app:block-scalar} verifies these inequalities. For $z\in[-1,1]^n$ set
\[
 \Delta=5.308\sqrt n,\qquad X_b(z)=\sum_i z_i A_i|_{E_b},\qquad
 s=s(z)=\sum_i\rho(z_i)-1.
\]
Choose $0<\eta<s(0)$ so small that
$(1+\eta)/\Gamma<0.012\sqrt n$. This is possible since
$1/\Gamma<0.012\sqrt{980000}$. For each sign $\sigma=\pm1$ let
\[
 T_{b,\sigma}=\sqrt{\Gamma/s}\,(\Delta I+\sigma X_b(z)),\qquad
 \Phi(z)=\frac1s\sum_{b,\sigma}h_b\,\tr f(T_{b,\sigma}).
\]
Minimize $\Phi$ over the cube with $s\ge\eta$ and every $T_{b,\sigma}\succ0$.
The origin is feasible. There $s_0=0.093n-1>0.09299n$, and
$\Delta\sqrt{\Gamma/s_0}\ge5.308\sqrt{\Gamma/0.093}>5.092$.
By \eqref{eq:block-budget} and Lemma~\ref{lem:block-scalar},
\[
 \Phi(0)\le \frac{6400n}{s_0}\, f\big(\Delta\sqrt{\Gamma/s_0}\big)<1 .
\]
A minimum exists because the cube is compact and $\Phi$ diverges
as any eigenvalue of a gap matrix $T_{b,\sigma}$ tends to zero. Fix a minimizer $z$.

\lead{Tangent directions}
We claim that $s=\eta$. Suppose $s>\eta$ and put
\[
 J=\{i:|z_i|<1\},\qquad m=|J|,\qquad
 p_i=1-\rho(z_i),\qquad M=\sum_{i\in J}p_i=m-1-s.
\]
For $i\in J$ perturb $z_i$ to $z_i+\lambda\sqrt{p_i}\,w_i$ and leave
the other coordinates fixed. Let $w$ range over the subspace
\[
 V=\left\{w\in\R^J:\ \sum_{i\in J}\rho'(z_i)\sqrt{p_i}\,w_i=0\right\}.
\]
As $s>\eta$ and all gap matrices are positive definite, the path is
feasible for small $\lambda$ of either sign. At $\lambda=0$ we have
\[
 s'=0,\qquad
 s''=\sum_{i\in J}\rho''(z_i)p_i w_i^2\le-2\Gamma\|w\|^2
\]
by \eqref{eq:block-rho}. Thus the scale decreases to second order in
every nonzero direction of $V$. At a minimum the curvature of the
spectral terms must offset this decrease. We next show that this
is impossible in a space of dimension at least $m-1$.

\newpage
\lead{Second variation}
For each $T=T_{b,\sigma}$ choose an orthonormal eigenbasis $u_j$,
with eigenvalues $t_j$. Suppress $b,\sigma$ on these indices. Define
\[
 a_{jk}=\big(\sqrt{p_i}\,\langle u_j,A_i u_k\rangle\big)_{i\in J},
 \qquad L=\sum_{b,\sigma}h_b\sum_j\psi(t_j)>0.
\]
Symmetry gives $a_{jk}=a_{kj}$, and the contraction hypothesis gives
\begin{equation}\label{eq:block-mass}
  \sum_k\|a_{jk}\|^2
       =\sum_{i\in J}p_i\|A_i u_j\|^2\le M .
\end{equation}
Along a twice differentiable path of positive definite matrices through $T$,
\[
  (\tr f(T))''=\tr(f'(T)T'')+
       \sum_{j,k}D(t_j,t_k)|\langle u_j,T'u_k\rangle|^2.
\]
Indeed the derivative of a rational function $g(T)$ in direction $B$
has $(j,k)$ entry $g[t_j,t_k]B_{jk}$ in this basis, where $g[a,b]$
is the first divided difference with $g[a,a]=g'(a)$. The identity
holds for the identity function and constants, and the product and
inverse rules preserve it. Apply it first to $f$ inside the trace
and then to $f'$ in $\tr(f'(T)T')$. This proof requires no derivative of the eigenbasis and covers repeated eigenvalues.

In our perturbation $s'=0$, so
\[
 T''=-\frac{s''}{2s}T,\qquad
 \langle u_j,T'u_k\rangle=\sigma\sqrt{\Gamma/s}\,\langle a_{jk},w\rangle .
\]
The terms from $T''$ and $(1/s)''$ combine to give the factor
$-t_j f'(t_j)-2f(t_j)=\psi(t_j)$. More precisely,
\begin{align}
 0\le s^2\Phi''&=\tfrac12s''L+\Gamma\,\mathcal Q(w),
 \label{eq:block-second}\\
 \mathcal Q(w)&=\sum_{b,\sigma}h_b\sum_{j,k}
          D(t_j,t_k)\langle a_{jk},w\rangle^2.\notag
\end{align}

\lead{The contradiction}
Since $s''\le-2\Gamma\|w\|^2$, \eqref{eq:block-second} yields
$\mathcal Q(w)\ge L\|w\|^2$ on $V$. Within one block and sign, group $(j,k)$ with
$(k,j)$. This gives positive semidefinite forms of rank at most one
because $D\ge0$. Write $b_{jk}=h_b\|a_{jk}\|^2$, $f_j=f(t_j)$ and
$\psi_j=\psi(t_j)$. Lemma~\ref{lem:block-cap} and \eqref{eq:block-cap} bound the
contribution of each form by
\begin{align*}
 \min\{b_{jj} f''(t_j),L\}&\le b_{jj}\psi_j+Lf_j,\\
 \min\{2b_{jk}D(t_j,t_k),L\}&\le
       b_{jk}(\psi_j+\psi_k)+L\kappa(f_j+f_k) \qquad (j<k).
\end{align*}
On summing, the coefficient of $\psi_j$ is at most $h_b M$ by
\eqref{eq:block-mass}. The coefficient of $Lf_j$ is exactly $h_b$.
Summing over both signs and all blocks now gives
\[
 (m-1)L\le L\dim V\le ML+Ls\Phi(z)
           < (M+s)L=(m-1)L,
\]
a contradiction. Thus $s=\eta$.

\lead{Rounding}
Choose $\varepsilon_i$ to be a nearest sign to $z_i$. Since
$\|X_b(z)\|_{\op}<\Delta$ on every block, the same signs give
\[
 \left\|\sum_i\varepsilon_i A_i\right\|_{\op}
 \le\max_b\|X_b(z)\|_{\op}+\sum_i(1-|z_i|)
 <\Delta+\frac{1+\eta}{\Gamma}<5.32\sqrt n .
\]
Here $1-|z_i|\le1-z_i^2\le\rho(z_i)/\Gamma$. This completes the proof
of Theorem~\ref{thm:blocks} under \eqref{eq:block-budget}.\hfill$\square$

\newpage

\subsection{The scalar estimates}\label{app:block-scalar}

All terminating decimals are exact rationals. The coordinate
inequality in \eqref{eq:block-rho} is motivated by the differential equation
$-\rho''(1-\rho)=2\Gamma$ in Gu's scalar argument \cite{gu10,tao10}.
An inequality suffices here, so we can use a polynomial of degree six.
With $u=x^2$, take
\[
 \rho(x)=(1-u)(0.093-0.00156u+0.00008u^2),\qquad \Gamma=0.0857.
\]
The factor in parentheses lies between $0.09144$ and $0.09308$ on
$[0,1]$. The remaining inequality in \eqref{eq:block-rho} follows from
\begin{align*}
10^{10}\big[-\rho''(x)(1-\rho(x))-2\Gamma\big]
  ={}&1318400+334272u+57024u^2\\
    &+2688384u^3+55104u^3(1-u)+1920u^5.
\end{align*}

\lead{A rational barrier}
Take $f(t)=100/R(t/5)$, where
\begin{align*}
 R(x)={}&1038x^2+12200x^6+54500x^8+713500x^{14}\\
        &+2221900x^{22}+1353900x^{32}+87200x^{44}.
\end{align*}
This function $f$ is positive and decreasing on $(0,\infty)$ and
diverges at zero. Direct substitution gives $R(5.092/5)>6900000$,
so $6400f(5.092)<0.09299$. Define
\[
 S=xR'-2R,\qquad H=2(R')^2-RR'',\qquad
 G=25SR^2-(R-100)H .
\]
With the functions on the right evaluated at $x=t/5$, we obtain
\[
 f'(t)=-\frac{20R'}{R^2},\quad
 f''(t)=\frac{4H}{R^3},\quad
 \psi(t)=\frac{100S}{R^2},\quad
 \psi(t)-(1-f(t))f''(t)=\frac{4G}{R^4}.
\]
All nonzero coefficients of $S$ are positive, so $\psi(t)>0$.

For $0<t<v$ write $x=t/5$, $y=v/5=x+w$, $r=R(x)$ and $q=R(y)$.
Define
\begin{align*}
 B &= R'(x)q^2-R'(y)r^2,\\
 P &= 25w\big(S(x)q^2+S(y)r^2\big)rq-2B\big(rq-78(r+q)\big),\\
 Q &= w\big(H(x)q^3+H(y)r^3\big)-2Brq .
\end{align*}
Since $D(t,v)=4B/(wr^2q^2)$, we have
\begin{align*}
 \psi(t)+\psi(v)-2D(t,v)[1-\kappa(f(t)+f(v))]
     &=\frac{4P}{wr^3q^3},\\
 f''(t)+f''(v)-2D(t,v)&=\frac{4Q}{wr^3q^3}.
\end{align*}
Thus nonnegativity of $H,G,P$ proves Lemma~\ref{lem:block-scalar}.
At equality of the arguments use continuity, and for $v<t$ use
symmetry. The polynomial $Q$ gives the additional inequality
\begin{equation}\label{eq:block-secant}
               2D(t,v)\le f''(t)+f''(v)
\end{equation}
used only in Section~\ref{app:block-movement}.

\newpage
\lead{Checking the four signs}
For a polynomial $F(x,w)$ in the table let $N$ be its total
degree. On the interval with endpoints $a/c$ and $b/d$ substitute
\begin{equation}\label{eq:block-subst}
 x=\frac{a+bU}{c+dU},\qquad w=\frac{V}{c+dU},\qquad
 U,V\ge0.
\end{equation}
Multiply by $(c+dU)^N$. Use $0/1$ and $1/0$ for the extreme endpoints.
Every finite $x\ge0$ is covered by the intervals, and $V$ ranges over $[0,\infty)$.
After expansion, every coefficient is nonnegative. The last column gives
the number of strictly positive coefficients on successive intervals.
\begin{center}
\begin{tabular}{@{}cccl@{}}
\toprule
$F$ & $N$ & Endpoints in order & Positive coefficients\\
\midrule
$H$ & 86  & $0,1,\infty$ & $85,\ 87$\\
$G$ & 132 & $0,\frac13,\frac12,1,\infty$ & $131,\ 133,\ 133,\ 133$\\
$P$ & 221 & $0,1,\infty$ & $20279,\ 20615$\\
$Q$ & 219 & $0,1,\infty$ & $19453,\ 19912$\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the check, start a fresh array of zeros for each interval.
For every monomial $e_{ij}x^i w^j$ of $F$, put $m=N-i-j$.
For $0\le k\le i$ and $0\le l\le m$ add
\[
 e_{ij}\binom{i}{k}a^{i-k}b^k\binom{m}{l}c^{m-l}d^l
\]
to the entry $(k+l,j)$, with $0^0=1$. Test every entry against zero.
This proves the sign on the entire interval, including arbitrarily
small positive $w$.

\subsection{A bound using the span of the images}\label{app:block-movement}

For each $b$ let
\[
 r_b=\max_{u\in E_b}\dim\operatorname{span}\{A_1u,\ldots,A_nu\},
 \qquad g_b=\min\{h_b,\max\{1,r_b\}\}.
\]

\begin{proposition}\label{prop:block-movement}
Under the hypotheses of Theorem~\ref{thm:blocks} with the restriction
$d_b\le4096$ replaced by $\sum_b d_b g_b\le3200n$, the same
discrepancy bound holds.
\end{proposition}

\begin{proof}
Use $g_b$ in place of $h_b$ in the potential and in $L$. The argument
through \eqref{eq:block-second} is unchanged. Where $g_b=h_b$, use the
same pairing. On every other block use symmetry and \eqref{eq:block-secant}
to bound its quadratic form from above, for each sign, by
\[
  \sum_j g_b f''(t_j)\sum_k \langle a_{jk},w\rangle^2.
\]
The inner sum is the squared norm of
$\sum_{i\in J}\sqrt{p_i}\,w_i A_i u_j$.
For each $j$ the resulting form has rank at most $r_b\le g_b$
and trace at most $g_b M f''(t_j)$ by \eqref{eq:block-mass}. Thus its
contribution in Lemma~\ref{lem:block-cap} is at most
\[
 g_b\min\{M f''(t_j),L\}\le g_b\big(M\psi(t_j)+Lf(t_j)\big),
\]
by \eqref{eq:block-diag} and \eqref{eq:block-cap}. Both methods now give the
same sum, so the contradiction and rounding apply as before.
\end{proof}

The hypothesis here differs from bounding the rank of each summand.
For instance, if a family lies in the span of $r$ matrices, then
$r_b\le r$ even when every summand is invertible. In particular,
the proposition applies to a single block of arbitrary order when
$r_b\le3200$.

\section*{Verification and availability}
\phantomsection
\addcontentsline{toc}{section}{Verification and availability}

\lead{Arithmetic}
The tables in the appendices specify the data for the scalar
comparisons. The scalar checkers use integer or rational
arithmetic with outward bounds. Their inputs are the scalar
coefficients in the tables. No random matrix tests enter the proof.

\lead{Formal verification}
The companion development uses Lean~4.37.1 and Mathlib. It verifies
Theorem~\ref{thm:blocks}, including its weighted form, and
Proposition~\ref{prop:block-movement}. It also verifies the signing
bounds of Theorem~\ref{thm:main} through $n=10\,500\,000$
using the polynomial rule, including the eight exceptional orders.
For a fractional start, Lean verifies the polynomial bound
$5.77\sqrt N$ for every $N\ge1$ when $d\le6\,000\,000$.
Lean also verifies the reduction to the square case and all three
bounds of Theorem~\ref{thm:variance} in every dimension.
The variance formalization uses a separate polynomial upper
estimate for the price and a different bound on the second map.

For the unrestricted large case the formalization includes the
joint minimization, local second variation, moving cutoff derivatives,
inverse trace tests, total price, deletion and iteration, and the
final nine-sign estimate. It uses an upper line on each of the
400 price intervals and integrates those lines exactly.
The full starting and descent arguments in large dimensions and
the polynomial running times remain to be verified in Lean.

\lead{Availability}
The scalar checkers, the signing software and the partial Lean
development are available from the author on request at
\href{mailto:gofman@mail.huji.ac.il}{\texttt{gofman@mail.huji.ac.il}}.
The numerical signing software illustrates the method.
The polynomial bit-complexity argument is given in Appendix~\ref{app:bits}.


\begingroup
\small
\begin{thebibliography}{99}
\interlinepenalty=10000
\setlength{\itemsep}{6pt}
\setlength{\parskip}{0pt}
\raggedright
\bibitem{algebra}
E.~Akbas and S.~Sra,
\emph{An algebraic Matrix Spencer theorem},
\arxiv{2606.16005}, 2026.

\bibitem{as}
E.~Akbas and S.~Sra,
\emph{A proof of the Matrix Spencer conjecture},
\arxiv{2608.28816}, 2026.

\bibitem{boolean}
E.~Akbas and S.~Sra,
\emph{Boolean small-ball inequalities for discrepancy theory},
\arxiv{2609.20785}, 2026.

\bibitem{ban}
N.~Bansal,
\emph{Constructive algorithms for discrepancy minimization},
\arxiv{1002.2259}, 2010.

\bibitem{banwalk}
N.~Bansal,
\emph{A simple walk for Matrix Spencer},
\arxiv{2612.50742v1}, 2026.

\bibitem{bjm}
N.~Bansal, H.~Jiang and R.~Meka,
\emph{Resolving Matrix Spencer conjecture up to poly-logarithmic rank},
\arxiv{2208.11286}, 2022.

\bibitem{bk}
N.~Bansal and Y.~Kook,
\emph{A simpler proof of the Matrix Spencer theorem},
\arxiv{2609.16100}, 2026.

\bibitem{belshaw}
A.~Belshaw, \href{https://summit.sfu.ca/item/13657}{\emph{Strong normality, modular normality, and flat polynomials}},
Ph.D. thesis, Simon Fraser University, 2013, Chapter~5.

\bibitem{bubeck}
S.~Bubeck,
\emph{Convex optimization: algorithms and complexity},
\arxiv{1405.4980}, 2015, Theorem~2.4.

\bibitem{djr}
D.~Dadush, H.~Jiang and V.~Reis,
\emph{A new framework for matrix discrepancy: partial coloring bounds via
mirror descent}, \arxiv{2111.03171}, 2021.

\bibitem{du10}
G.~Du, \href{https://github.com/math-optimization-problems/c10c-spencer-discrepancy-constant/tree/af8d1c489abcba19db9866d7e9a878679e2b49cd/upper-bound-lean}{\emph{Unconditional all-$n$ upper bound $C_{10c}\le1157/400$}},
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-12-12-000035&version=1}{PALOMAR-2026-12-12-000035, v1}, 2026.

\bibitem{ercan}
E.~Ercan, \href{https://hexagonmath.org/2612.02167v1}{\emph{Matrix balancing in every norm: positive multipliers and sharp Schatten discrepancy}},
Hexagon 2612.02167v1, 2026.

\bibitem{eriksson10}
L.~Eriksson, \href{https://github.com/lluiseriksson/spencer-c10c-coupled-pde/tree/2ca392be7447cbe9582c32e127a458e37cb6aa1c}{\emph{Breaking the one-sided barrier on Spencer's discrepancy constant}},
research note and certificates, 2026.

\bibitem{gu10}
A.~Gu, \href{https://github.com/teorth/optimizationproblems/pull/843}{\emph{Improved upper bound $2.778$ and asymptotic lower bound $1.00251$ for sign matrices}},
Optimization Constants, contribution \#843, 2026.

\bibitem{hrs}
S.~B.~Hopkins, P.~Raghavendra and A.~Shetty,
\emph{Matrix discrepancy from quantum communication},
\arxiv{2110.10099}, 2021.

\bibitem{iqbal10}
R.~Iqbal, \href{https://github.com/abdulrahimiqbal/verified-world-records/blob/00d4e4acac99c86358b61959a5b7b0019b10a453/examples/spencer_c10c/PROOF.md}{\emph{Breaking Spencer's discrepancy constant below $2.90$ for all $n$ and below $2.83$ asymptotically}},
research note and certificates, 2026.

\bibitem{kathuria}
T.~Kathuria,
\emph{A walk from free probability to matrix discrepancy I: Matrix Spencer},
\arxiv{2609.18914}, 2026.

\bibitem{kl}
E.~C.~K{\i}z{\i}lda\u{g} and S.~Li,
\emph{Stable and online algorithms for random matrix discrepancy},
\arxiv{2610.01591}, 2026.

\bibitem{kz}
D.~Kunisky and P.~Zhang,
\emph{Average-case matrix discrepancy: asymptotics and online algorithms},
\arxiv{2307.10055v2}, 2024.

\bibitem{kls}
R.~Kyng, K.~Luh and Z.~Song,
\emph{Four deviations suffice for rank 1 matrices},
\arxiv{1901.06731}, 2019.

\bibitem{lrr}
A.~Levy, H.~Ramadas and T.~Rothvoss,
\emph{Deterministic discrepancy minimization via the multiplicative
weight update method}, \arxiv{1611.08752}, 2016.

\bibitem{lm}
S.~Lovett and R.~Meka,
\emph{Constructive discrepancy minimization by walking on the edges},
\arxiv{1203.5747}, 2012.

\bibitem{maillard}
A.~Maillard,
\emph{Average-case matrix discrepancy: satisfiability bounds},
\arxiv{2410.17887v3}, 2025.

\bibitem{meka}
R.~Meka, \href{https://windowsontheory.org/2014/02/07/discrepancy-and-beating-the-union-bound/}{\emph{Discrepancy and beating the union bound}},
Windows on Theory, February 7, 2014.

\bibitem{pv}
L.~Pesenti and A.~Vladu,
\emph{Discrepancy minimization via regularization},
\arxiv{2211.05509v2}, 2026, revised version with erratum.

\bibitem{rs}
V.~Reis and Z.~Song,
\emph{Three standard deviations suffice while one does not},
\arxiv{2609.34471}, 2026.

\bibitem{rot}
T.~Rothvoss, \emph{Constructive discrepancy minimization for convex sets},
\arxiv{1404.0339}, 2014.

\bibitem{smith10}
E.~S.~Smith, \href{https://github.com/evnsnclr/spencer-10c-palomar/tree/c4ab46a458135ea1c08948d169cabb946203580a}{\emph{An upper bound for the Spencer discrepancy constant}},
Lean formalization, \texttt{c4ab46a45813}, 2026.

\bibitem{smithlow10}
E.~S.~Smith, \href{https://github.com/evnsnclr/spencer-10c-liminf-palomar/tree/6c8fc1cbee42c0d2312adc730ffb80100d4ee4b2}{\emph{Large sign matrices have discrepancy above $\sqrt{81/50}\,\sqrt n$}},
Lean formalization, \texttt{6c8fc1cbee42}, 2026.

\bibitem{sy}
Z.~Song and S.~Yue,
\emph{The optimal constant for the Kadison--Singer problem},
\arxiv{2612.14795v1}, 2026.

\bibitem{sz}
Z.~Song and L.~Zhang,
\emph{Matrix Spencer: eight standard deviations suffice and an
almost-linear time algorithm for dense input},
\arxiv{2609.15025v2}, 2026.

\bibitem{spencer}
J.~Spencer,
\href{https://doi.org/10.1090/S0002-9947-1985-0784009-0}{\emph{Six standard deviations suffice}},
Trans. Amer. Math. Soc. \textbf{289} (1985), 679--706.

\bibitem{sra}
S.~Sra, \href{https://hexagonmath.org/2610.00718v1}{\emph{Beyond small balls: a determinant inequality for functions of matrix Gaussian series}},
Hexagon 2610.00718v1, 2026.

\bibitem{tao10}
T.~Tao and contributors, \href{https://teorth.github.io/optimizationproblems/}{\emph{Optimization constants in mathematics}},
\href{https://teorth.github.io/optimizationproblems/constants/10c.html}{entry 10c, Spencer discrepancy constant}, accessed January~3, 2027.

\bibitem{tir10}
N.~Tiruviluamala, \href{https://github.com/theslyprofessor/opt-certs-2026-12/tree/d8291b676c5d88e39493396ff1ebd1ff0e217ea7/C_10c_v1}{\emph{Spencer discrepancy constant upper bound $2.698619032$}},
rational certificate, \texttt{d8291b676c}, 2026.

\bibitem{tropp}
J.~A.~Tropp,
\href{https://doi.org/10.1007/s10208-011-9099-z}{\emph{User-friendly tail bounds for sums of random matrices}},
Found. Comput. Math. \textbf{12} (2012), 389--434.

\bibitem{wlz}
R.~Wang, L.~C.~Lau and H.~Zhou,
\emph{Derandomizing matrix concentration inequalities from free probability},
\arxiv{2601.08111}, 2026.

\bibitem{wright10}
D.~Wright, \href{https://github.com/d3lefts/d3lefts/tree/fe1593c631925bd679a265a1186fb0d540ccd3de/research/spencer-discrepancy/2026-12-16}{\emph{Spencer's discrepancy constant $\le2.7776191$}}
and \href{https://github.com/d3lefts/d3lefts/blob/407e13d88002adbac3ef9afd5a8b84ba6199a0ec/research/optimization-constants/2026-12-17/replays-c/10c.zip}{\emph{Spencer discrepancy transition overlay}},
numerical certificates, December~16--17, 2026.

\bibitem{xxz}
J.~Xie, Z.~Xu and Z.~Zhu,
\emph{Upper and lower bounds for matrix discrepancy},
\arxiv{2006.12083v2}, 2021.

\bibitem{zouzias}
A.~Zouzias,
\emph{A matrix hyperbolic cosine algorithm and applications},
\arxiv{1103.2793v2}, 2012.
\end{thebibliography}
\endgroup
\end{document}